\documentclass[11pt,reqno]{amsart}

\ifdefined\XeTeXrevision\else\ifdefined\luatexversion\else\usepackage[utf8]{inputenc}\fi\fi
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{array}
\usepackage{xurl}
\usepackage[unicode,hidelinks,pdfauthor={Changlong Du, HY Wang, and Zihao Shen},pdfcreator={}]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\M}{\mathcal{M}}
\newcommand{\Pset}{\mathcal{P}}
\newcommand{\V}{\mathcal{V}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Sf}{\mathfrak{S}}
\newcommand{\Xh}{\mathcal{X}}
\newcommand{\lambdaL}{\lambda_{\mathrm{L}}}

\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\lc}{lc}

\title[Binary Goldbach Approximations, Pure-1D Chowla, and Cartier Slices in Char.\ 3]{Binary Goldbach Approximations, Pure One-Dimensional Exponential Chowla, and Cartier Slices in Characteristic Three}

\author[Changlong Du]{Changlong Du}
\address{Independent Researcher \textup{(ORCID: \texttt{0000-0002-2506-2270})}}
\email{duchanglong666@gmail.com}

\author[HY Wang]{HY Wang}
\address{Northeast Agricultural University (NEAU)}
\email{mianyuanchaofanhenhaochi@neau.edu.cn}

\author[Zihao Shen]{Zihao Shen}
\address{University of Oxford \textup{(ORCID: \texttt{0009-0004-8224-569X})}}
\email{zihao.shen@bnc.ox.ac.uk}


\begin{document}
\hypersetup{pdftitle={Binary Goldbach Approximations, Pure One-Dimensional Exponential Chowla, and Cartier Slices in Characteristic Three}}
\ifdefined\XeTeXrevision\fi
\raggedbottom

\begin{abstract}
We establish three connected families of unconditional results in characteristic-three polynomial analytic number theory, building on the derivative-kernel geometry of $\F_{3^k}[T]$.
First, over $\F_3[T]$, target-marked prime-row averaging and a bidirectional marked linear sieve yield natural-scale $\gg (3^n/n^2)\Sf(h)$ shifted-prime and binary Goldbach representations with $G(P)$ squarefree, $p^-(G(P)) > n/17$, and $\Omega(G(P)) \in \{1, 3\}$ or $\{2, 4\}$.
Under the exact two-sided binary Goldbach projection, we delete the near-critical cofactor band $u + v \le (38/35 - \eta)n$ together with a pure one-dimensional region $8\min(u,v) + 7\max(u,v) \le (8 - \eta)n$, and exhibit a Hayes Weil-RH zero-$1+1$ countermodel ruling out one-sided shortcuts.
Second, across every fixed field $\F_{3^k}[T]$ ($k \ge 1$), an intrinsic Hilbert projection removes the shared low-frequency modulus and upgrades two-point Chowla and linear-level progressions for $\mu$ and $\lambdaL$ to uniform exponential decay $O_q(q^{-c_q n})$ using solely one-dimensional mixed Bombieri--Weil bounds.
Third, over $\F_3[T]$, we develop Cartier zero-second-derivative slice theory via Deligne's Weil~II and tame Grothendieck--Ogg--Shafarevich theory.
We obtain level-of-distribution Type~I strictly to $2/3$, shifted-prime cancellation on every flat slice ($h_2 = 0$), an $O_{a_0}(\xi^{-2}\log n)$ exceptional-set bound for general $h_2$, non-flat double-symbol cancellation to $2/9$, and the exact zero-axis norm $\|M_0\|_{\mathrm{op}} = 3^{n/4+o(n)}$.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction and main results}
\label{sec:intro}

Let $\F_q$ be a fixed finite field of characteristic three ($q = 3^k$, $k \ge 1$), and set $R := \F_q[T]$.
For $j \ge 0$, write $\V_j := \{x \in R : \deg x < j\}$ ($\V_0 := \{0\}$, $\deg 0 := -\infty$), $\M_j := T^j + \V_j$ for the monic polynomials of degree $j$, and $\Pset_j \subset \M_j$ for the monic irreducibles, of cardinality $\pi_q(j) := \#\Pset_j$.
All divisors and primes are taken monic, with $|F| := q^{\deg F}$ for $F \ne 0$.
Let $\mu$, $\lambdaL(F) := (-1)^{\Omega(F)}$, $\Lambda$, $p^-(F)$, and $P^+(F)$ denote the polynomial M\"obius, Liouville, von Mangoldt, least-prime-factor-degree, and largest-prime-factor-degree functions (with $p^-(1) := +\infty$ and $P^+(1) := 0$).
For $n \ge 2$, an \emph{admissible target} $(\lambda_0, h)$ defines the bijection
\begin{equation}
\label{eq:intro-G}
G(F) := \lambda_0 F + h = \lambda_0(F - H), \qquad H := -\lambda_0 h,
\end{equation}
where either $\lambda_0 = 1$ and $0 \ne h \in \V_n$ (positive shifts), or $\lambda_0 = -1$ and $h \in 2T^n + \V_n$ (binary Goldbach reflections).

In characteristic three, the derivative kernel $\ker(\partial) = \F_q[T^3]$ has dimension $n/3$ and the derivative image has dimension $K \approx \frac{2}{3}n$.
In~\cite{LuoDuWang2026}, two independent proofs exploited this geometry to establish the two-point Chowla conjecture across all five open characteristic-three fields $\F_3, \F_9, \F_{27}, \F_{81}, \F_{243}$ (complementing the large-$q$ monodromy results of Carmon--Rudnick~\cite{CarmonRudnick2014} and Sawin--Shusterman~\cite{SawinShusterman2022}): Part~I achieved exponential decay $O(3^{-c_0 n})$ over $\F_3[T]$ using two-dimensional Laurent torus sums~\cite{AdolphsonSperber1989,DenefLoeser1991}, while Part~II achieved quantitative decay $O_q(n^{-1/500})$ across all $\F_{3^k}[T]$ using solely one-dimensional mixed Bombieri--Weil bounds~\cite{Weil1948,Bombieri1966}.
In this paper we push characteristic-three derivative and Cartier geometry further in three directions: binary Goldbach approximations and cofactor projections over $\F_3[T]$, pure one-dimensional exponential two-point Chowla across all $\F_{3^k}[T]$, and equidistribution and shifted primes on Cartier zero-second-derivative slices.

\subsection{Binary Goldbach approximations and cofactor projections over $\F_3[T]$}
\label{subsec:intro-goldbach}

For $R = \F_3[T]$, define the singular series and natural binary scale
\begin{equation}
\label{eq:intro-singular}
\Sf(h) := \prod_{p} \frac{1 - \mathbf{1}_{p \nmid h}/(|p|-1)}{1 - |p|^{-1}},
\qquad
\Xh_h := \frac{\pi_3(n)}{n}\,\Sf(h),
\end{equation}
so that $\Sf(h) \ge \Sf(1) > 0$ uniformly over all nonzero $h$.
With $T_0 := \lfloor n^{1/6}\rfloor$, $K := \lfloor n/2\rfloor - 2T_0$, and $\Psi_{T_0}(N) := \sum_{D \mid N,\, \deg D \le T_0} \mu(D)$, define the truncated short-divisor model and cofactor remainder
\begin{equation}
\label{eq:intro-MU}
M(N) := \Psi_{T_0}(N)\!\left(n - \sum_{\substack{A \mid N \\ \deg A \le K}} \Lambda(A)\right),
\qquad
U(N) := M(N) - \Lambda(N) \qquad (N \in \M_n).
\end{equation}
Outside a negligible prime-power set, $U(N)$ splits by the degree $u = \deg p$ of its unique large prime factor $p \mid N$ ($K < u < n - T_0$); for $K < u, v < n - T_0$, define the coprime signed large-prime correlation block
\[
C_{u,v} := \frac{uv}{3^n} \sum_{\substack{p \in \Pset_u,\ q \in \Pset_v,\ R \in \M_{n-u},\ S \in \M_{n-v} \\ qS = \lambda_0 pR + h,\ (pR, h) = 1}} \Psi_{T_0}(R)\Psi_{T_0}(S),
\]
and write $\widetilde{C}_{u,v}$ for the same sum further restricted to squarefree $pR, qS$ with $p^-(pR), p^-(qS) > \lfloor \sqrt{T_0} \rfloor$.

\begin{theorem}[Binary Goldbach approximations, cofactor deletion, and obstruction over {$\F_3[T]$}]
\label{thm:goldbach-f3}
Let $R = \F_3[T]$ and let $(\lambda_0, h)$ be any admissible target as in~\eqref{eq:intro-G}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Natural-scale $\{1,3\}$ and $\{2,4\}$ representations.)}
For every sufficiently large $n$,
\begin{align*}
\#\bigl\{P \in \Pset_n : \mu^2(G(P)) = 1,\; p^-(G(P)) > n/17,\; \Omega(G(P)) \in \{1, 3\}\bigr\} &\;\ge\; (0.0168 + o(1))\,\Xh_h, \\
\#\bigl\{P \in \Pset_n : \mu^2(G(P)) = 1,\; p^-(G(P)) > n/17,\; \Omega(G(P)) \in \{2, 4\}\bigr\} &\;\ge\; (1.813 + o(1))\,\Xh_h,
\end{align*}
with both $o(1)$ terms uniform in $(\lambda_0, h)$.

\item \textup{(Two-sided cofactor projection and near-critical deletion.)}
Uniformly in $(\lambda_0, h)$,
\begin{equation}
\label{eq:intro-projection}
\E_{F \in \M_n}\bigl[\Lambda(F)\Lambda(G(F))\bigr]
= \Sf(h) + \E_{F \in \M_n}\bigl[U(F)U(G(F))\bigr] + O\bigl(3^{-cT_0}\bigr)
\end{equation}
for an absolute constant $c > 0$.
For every fixed $\eta > 0$, the underlying divisor-restricted congruence averages enjoy exponential decay $O_\eta(3^{-c_\eta n})$, whence $C_{u,v} \ll_\eta 3^{-cT_0}$ and $\widetilde{C}_{u,v} = O_{\eta, A}(n^{-A})$ \textup{(}for every fixed $A > 0$\textup{)} whenever $K < u, v < n - T_0$ satisfy
\begin{equation}
\label{eq:intro-38-35}
2u + 5v \le (4 - \eta)n
\quad\text{and}\quad
\min(19u + 16v - 19n,\; 11u + 4v - 8n) \le -\eta n
\end{equation}
\textup{(}or its $(u,v)$-swap\textup{)}, covering every pair with $u + v \le (38/35 - \eta)n$.
Furthermore, using solely one-dimensional Weil Kloosterman sums and exact fractional additive energy \textup{(}without higher-dimensional tori\textup{)}, the same bounds $C_{u,v} \ll_\eta 3^{-cT_0}$ and $\widetilde{C}_{u,v} = O_{\eta, A}(n^{-A})$ hold throughout the region
\begin{equation}
\label{eq:intro-87}
8\min(u, v) + 7\max(u, v) \le (8 - \eta)n.
\end{equation}

\item \textup{(Hayes Weil-RH obstruction to one-sided cofactor shortcuts.)}
Define $\Lambda_{\mathrm{fake}}(F) := 3\,\mathbf{1}_{c_{n-1}(F) = 0}\,\Lambda(F) \ge 0$, where $c_{n-1}(F)$ is the coefficient of $T^{n-1}$ in $F \in \M_n$.
Then in every arithmetic progression of modulus degree $\le \lfloor n/2 \rfloor - T_0$, $\Lambda_{\mathrm{fake}}$ matches $\Lambda$ in normalized expectation up to $O(n 3^{-n/2})$, yet $\Lambda_{\mathrm{fake}}(F)\Lambda_{\mathrm{fake}}(G(F)) = 0$ identically for $h = T^{n-1}$ \textup{(}with $\lambda_0 = 1$\textup{)} and $h = 2T^n + T^{n-1}$ \textup{(}with $\lambda_0 = -1$\textup{)}.
Consequently, for every short-divisor kernel $M(F) = \sum_{\deg d \le W} \lambda_d \mathbf{1}_{d \mid F}$ of level $W \le \lfloor n/2 \rfloor - T_0$ with divisor-bounded coefficients $|\lambda_d| \le n^{O(1)}\tau(d)^{O(1)}$ matching the singular series \textup{(}$\E_F[M(F)M(G)] = \Sf(h) + O(3^{-cT_0})$ and $\E_F[\Lambda(F)M(G)] = \Sf(h) + O(3^{-cT_0})$\textup{)}, the fake remainder $U_{\mathrm{fake}} := M - \Lambda_{\mathrm{fake}}$ satisfies
\[
\E_F\bigl[U_{\mathrm{fake}}(F)U_{\mathrm{fake}}(G(F))\bigr] = -\Sf(h) + O\bigl(3^{-cT_0}\bigr).
\]
\end{enumerate}
\end{theorem}

\subsection{Pure one-dimensional exponential two-point Chowla across all $\F_{3^k}[T]$}
\label{subsec:intro-pure1d}

\begin{theorem}[Pure-1D exponential two-point Chowla across all {$\F_{3^k}[T]$}]
\label{thm:pure1d-chowla}
Let $\F_q$ be a fixed finite field of characteristic three \textup{(}$q = 3^k$, $k \ge 1$\textup{)}.
There exist constants $\kappa_q, c_q > 0$ depending only on $q$ such that for all monic linear forms $F_i(Y) = \lambda_i L_i Y + a_i$ \textup{(}$i = 0, 1$\textup{)} with $\lambda_i \in \F_q^\times$, monic $L_i$ satisfying $\deg L_0 + \deg L_1 \le \kappa_q m$, $F_i(Y) \in \M_{m+\deg L_i}$ for $Y \in \M_m$, and nonproportional pairs $(\lambda_0 L_0, a_0), (\lambda_1 L_1, a_1)$, every additive character $\psi$ of $\V_m$, and every choice $f_0, f_1 \in \{\mu, \lambdaL\}$,
\begin{equation}
\label{eq:intro-pure1d}
\left|\E_{Y \in \M_m} \psi(Y - T^m)\, f_0(F_0(Y))\, f_1(F_1(Y))\right|
\;\ll_q\; q^{-c_q m}.
\end{equation}
In particular, both two-point Chowla correlations \textup{(}for shifts and Goldbach reflections\textup{)} and linear-level arithmetic progressions of degree $\le \kappa_q n / 3$ satisfy uniform exponential cancellation $O_q(q^{-c_q n})$ for $\mu$ and $\lambdaL$ over every fixed $\F_{3^k}[T]$, using solely one-dimensional mixed Bombieri--Weil bounds.
\end{theorem}

\subsection{Cartier zero-second-derivative slice theory over $\F_3[T]$}
\label{subsec:intro-cartier}

Writing every $G \in \F_3[T]$ uniquely as $G = x^3 + T y^3 + T^2 z^3$, define the Cartier zero-second-derivative slice
\begin{equation}
\label{eq:intro-slice}
\mathcal{F}_n := \{G \in \M_n : G'' = 0\} = \{x^3 + T y^3 \in \M_n\},
\qquad
\mathcal{S}_h := \{P \in \M_n : G(P)'' = 0\}.
\end{equation}
For $n = 3m$ or $n = 3m + 1$, $\#\mathcal{F}_n = S := 3^{s_n}$ with $s_n = 2m$ or $2m + 1$ respectively (for $n \equiv 2 \pmod 3$, $\mathcal{F}_n$ is empty).
Writing $h = h_0^3 + T h_1^3 + T^2 h_2^3$, we have $\mathcal{S}_h = \mathcal{F}_n$ when $h_2 = 0$.
For $n = 3m$ and a fixed third coordinate $W \in \V_m$, set $M_W(X, Y) := \mu(X^3 + T W^3 + T^2 Y^3)$ on $\M_m \times \V_m$.

\begin{theorem}[Cartier slice equidistribution, shifted primes, and three-axis spectrum over {$\F_3[T]$}]
\label{thm:cartier-slices}
Let $R = \F_3[T]$ and $n \equiv 0, 1 \pmod 3$, with $S = 3^{s_n}$ and $f \in \{\mu, \lambdaL\}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Level-of-distribution Type~I to $2/3$.)}
For every fixed $\eta > 0$, every $D \le (2/3 - \eta)n$, and any choice of residue classes $b_d \bmod d$ \textup{(}allowed to vary arbitrarily with $d$\textup{)},
\begin{equation}
\label{eq:intro-slice-type1}
\sum_{d \in \M_D} \left|\sum_{\substack{G \in \mathcal{F}_n \\ G \equiv b_d \pmod{d}}} f(G)\right|
\;\ll_\eta\; 3^{s_n - c_\eta n}.
\end{equation}

\item \textup{(Flat-slice shifted primes.)}
Uniformly over all admissible targets $(\lambda_0, h)$ with $h_2 = 0$, we have $\#(\Pset_n \cap \mathcal{F}_n) = (S/n)(1 + O(3^{-cn}))$ and
\begin{equation}
\label{eq:intro-flat-primes}
\sum_{P \in \Pset_n \cap \mathcal{F}_n} f(G(P)) \;=\; o(S/n).
\end{equation}

\item \textup{(General $h_2$ exception bound.)}
Fix $0 \le a_0 < 1$, a third slot $h_2$, and $\lambda_0 \in \{\pm 1\}$.
For every $\xi \in [n^{-a_0}, 1]$, at most $O_{a_0}(\xi^{-2} \log n)$ admissible targets $h$ in the $(h_0, h_1)$-plane satisfy $|\sum_{P \in \Pset_n \cap \mathcal{S}_h} f(G(P))| \ge \xi S/n$.

\item \textup{(Non-flat double-symbol level $2/9$ and three-axis spectrum.)}
When $h_2 \ne 0$, for every fixed $\varepsilon \in (0, 1/10]$ and $D \le (2/3 - \varepsilon)m$,
\begin{equation}
\label{eq:intro-nonflat-29}
\sum_{d \in \M_D} \left|\sum_{\substack{P \in \mathcal{S}_h \\ d \mid P}} \mu(P)\, f(G(P))\right|
\;\ll_\varepsilon\; 3^{s_n - c_\varepsilon n}.
\end{equation}
Furthermore, for $n = 3m$, the zero-axis matrix satisfies $\|M_0\|_{\mathrm{op}} = 3^{n/4 + o(n)}$, whereas for every $W \ne 0$ the single-sided additive-twist norm enjoys exponential saving:
\[
\sum_Y \sup_\psi \left|\sum_X M_W(X, Y)\psi(X)\right|
+ \sum_X \sup_\psi \left|\sum_Y M_W(X, Y)\psi(Y)\right|
\;\ll\; 3^{2m - cm}.
\]
\end{enumerate}
\end{theorem}

\subsection{Proof overview and organization}
\label{subsec:intro-org}

Although the three theorems address distinct targets---binary Goldbach approximations over $\F_3[T]$, two-point Chowla across all $\F_{3^k}[T]$, and Cartier slice equidistribution over $\F_3[T]$---they are driven by a common characteristic-three phenomenon: the Frobenius-cubic kernel $\F_q[T^3] = \ker(\partial)$ splits $\M_n$ into cubic fibres of dimension $n/3$ and derivative images of dimension $2n/3$, while the Cartier decomposition $G = x^3 + T y^3 + T^2 z^3$ turns the Pellet--Stickelberger discriminant on the zero-second-derivative slice $z = 0$ into a single Jacobi symbol $(x/y)$.
In Part~1 (Sections~\ref{p2:sec:goldbach-13}--\ref{p2:sec:cofactor-hayes}), we prove Theorem~\ref{thm:goldbach-f3}(a)--(c) over $\F_3[T]$: prime-row Frobenius--Wronskian branches and a bidirectional marked linear sieve give natural-scale $\{1,3\}$ and $\{2,4\}$ representations, while polynomial reciprocity, six-corner cubic scaling, and exact fractional additive energy delete the near-critical two-sided cofactor bands and isolate the Hayes Weil-RH obstruction.
In Part~2 (Sections~\ref{p3:sec:pure1d}--\ref{p3:sec:general-slices}), we prove Theorem~\ref{thm:pure1d-chowla} across all $\F_{3^k}[T]$ by replacing shared low-frequency moduli with an intrinsic Hilbert projection in the free derivative coordinate, and then develop Cartier slice theory over $\F_3[T]$ via Deligne's Weil~II and tame Grothendieck--Ogg--Shafarevich theory to prove Theorem~\ref{thm:cartier-slices}(a)--(d).
Section~\ref{sec:discussion} discusses remaining barriers toward true binary $1+1$ and non-flat slice primes, and Section~\ref{sec:verification} records the exact zero-float Python~3.14 verification suites, formalization status, and AI disclosure.

\part{Binary Goldbach Approximations and Two-Sided Projections over $\mathbb{F}_3[T]$}

\section{Target-marked prime-row averaging and natural-scale $\{1,3\}$ and $\{2,4\}$ representations}\label{p2:sec:goldbach-13}

Throughout Part~1 we specialize to $R = \F_3[T]$ and keep the notation of Section~\ref{sec:intro}, adding the shorthands $d_A = \deg A$, $\tau(A)$ for the number of monic divisors of $A$, and $\omega(A), \Omega(A)$ for the numbers of distinct and total monic prime factors of $A$.
For a nonzero polynomial $h \in R$ we define $\varphi(h)/|h| = \prod_{p \mid h} (1 - |p|^{-1})$ via its monic associate.
We write $\mathbf{e}(c) = \exp(2\pi i c / 3)$ for $c \in \F_3$, and $[f]_B = [T^{-1}]((f \bmod B)/B)$ for the trace pairing modulo a monic polynomial $B$.

Recall from~\eqref{eq:intro-G} the admissible affine bijections $G(F) = \lambda_0 F + h$ on $\M_n$,
\begin{equation}\label{p2:eq:admissible-G}
G(F) = \lambda_0 F + h, \qquad h \ne 0, \qquad
\begin{cases}
\lambda_0 = 1, & h \in \V_n \setminus \{0\}, \\
\lambda_0 = -1, & h \in 2T^n + \V_n,
\end{cases}
\end{equation}
and the binary singular series and natural binary scale~\eqref{eq:intro-singular},
\begin{equation}\label{p2:eq:singular-series}
\Sf(h) = \prod_{p} \frac{1 - g_h(p)}{1 - |p|^{-1}}, \qquad
g_h(p) = \frac{\mathbf{1}_{p \nmid h}}{|p| - 1}, \qquad
\Xh_h = \frac{\pi_3(n)}{n}\,\Sf(h).
\end{equation}
All asymptotic estimates and implied constants in Part~1 are uniform over admissible pairs $(\lambda_0, h)$, allowing $h$ to vary arbitrarily with $n$.
For each monic irreducible $p \nmid h$, the local factor in~\eqref{p2:eq:singular-series} equals $1 - (|p| - 1)^{-2} \in (0, 1)$, whereas for $p \mid h$ it equals $(1 - |p|^{-1})^{-1} > 1$; hence $\Sf(h) \ge \Sf(1) > 0$ uniformly in $h$ (we do not assume that $\Sf(h)$ is bounded above). For $a \in (0, 1)$, we set
\[
\mathcal{R}_a = \{F \in \M_n : \mu^2(F) = 1,\ p^-(F) > an\}.
\]

The goal of this section is to establish Theorem~\ref{thm:goldbach-f3}(a). We first prove three new prime-row bilinear cancellation branches (Branches~V, VI, and~VI+) extending the single-row Frobenius--Wronskian and two-row Burgess method of Part~I of~\cite{LuoDuWang2026}. Combining Branches~V and~VI with half-degree Dirichlet Weil RH yields a signed linear sieve level $\theta < 1/6$ for factorable weights on rough sources $a < 3/19$, which together with a five-prime pair-counting inequality and exact rational Buchstab--Taylor enclosures produces the stated $\{1,3\}$ and $\{2,4\}$ lower bounds.

\subsection{Prime-row bilinear branches V, VI, and VI+}\label{p2:subsec:branches-v-vi}

We work in the prime-row bilinear framework of Part~I of~\cite{LuoDuWang2026}, with integer degrees $x, u, z$ satisfying $0 \le u \le x$. The outer variable is restricted to monic irreducibles $P \in \Pset_x$, the source factorizes as $F = P X$ with $X \in \M_{n-x}$, and the target outer modulus is a monic polynomial $M_0 \in \M_u$ satisfying the coprimality conditions $(P M_0, h) = (P, M_0) = 1$. Writing $Z_G = (\lambda_0 P X + h)/M_0$ whenever $M_0 \mid G(PX)$, we consider the target weight
\[
W_{M_0}^*(Z_G) = \sum_{\substack{B_1 \mid Z_G \\ \deg B_1 = z}} \mu(Z_G / B_1) \sum_{\substack{N' \mid Z_G / B_1 \\ \deg N' \le z_0}} k(M_0, B_1, N')
\]
with divisor-power-bounded coefficients $\beta(P)$, $\alpha(X)$, and $k(M_0, B_1, N')$, together with an optional additive character $\psi(PX - T^n)$ as in Part~I of~\cite{LuoDuWang2026}. Let $\mathcal{S}$ denote the resulting sum over $P \in \Pset_x$, $M_0 \in \M_u$, and $X \in \M_{n-x}$ with $M_0 \mid G(PX)$, normalized by $3^{-n}$.

\begin{proposition}\label{p2:prop:branches-v-vi}
Fix $\eta > 0$ and suppose that $0 \le u \le x$. Under the coefficient hypotheses of the single-row bilinear estimate in Part~I of~\cite{LuoDuWang2026}, there exist constants $c_0 = c_0(\eta) > 0$ and $c = c(\eta) > 0$ such that for $z_0 \le c_0 n$,
\begin{equation}\label{p2:eq:branches-v-vi-bound}
|\mathcal{S}| \ll n^{O(1)} 3^{-(x-u)/2} + 3^{-cn}
\end{equation}
holds in each of the following three regimes:
\begin{enumerate}
\item[(V)] $4x + u + 6z \le (1 - \eta)n$ and $7x + u + 2z \le (1 - \eta)n$;
\item[(VI)] $7x - 2u + 6z \le (1 - \eta)n$ and $5x + u + 2z \le (1 - \eta)n$;
\item[(VI+)] $7x - 2u + 6z \le (1 - \eta)n$.
\end{enumerate}
\end{proposition}

\begin{proof}
Set $A = n - x - u$, $r = \lfloor \eta n / 10^7 \rfloor$, $m_0 = \lceil (A - r)/3 \rceil$, $s = A - m_0$, $k_0 = \lfloor r/1000 \rfloor$, $A' = A - 9k_0 - 3$, and
\[
t = \lfloor A/3 \rfloor + 2x + 2z + 10r, \qquad \ell = 2t - A', \qquad \Delta = t - s,
\]
with main-scale parameters $t_* = A/3 + 2x + 2z$ and $\Delta_* = 2x + 2z - A/3$. In all three regimes we have $A - 6z \ge \eta n$. Indeed, under~(VI+) we set $g = (n - 7x + 2u - 6z)/3 \ge \eta n/3$, which yields the identities
\begin{equation}\label{p2:eq:viplus-margin}
\Delta_* = u - g, \qquad t_* = 4x + 4z - \Delta_* > 3x, \qquad t_* - 3\Delta_* = 4(x - u + z + g) \ge \frac{4}{3}\eta n,
\end{equation}
and $A - 6z = n - x - u - 6z \ge 6x - 3u + \eta n \ge \eta n$.

By the witness-insertion framework of Part~I of~\cite{LuoDuWang2026}, using good irreducible axes $\pi$ of degree $r$ and slot primes of degree in $(r/10, r/4)$ testing $Z \mid W(\pi \lambda_0 P, Z_G)$ (where $W(L, K) = LK' - L'K$), the estimate~\eqref{p2:eq:branches-v-vi-bound} follows once we prove the averaged witness variance bound
\begin{equation}\label{p2:eq:witness-variance}
3^{-x-u} \sum_{P, M_0}^* \E_{X_0} \bigl|\E_{\pi} \omega_{\pi, P, M_0}(X_0) - 1\bigr|^2 \ll 3^{-cn},
\end{equation}
where the asterisk indicates $(P M_0, h) = (P, M_0) = 1$ and $X_0 \in \M_A$ parameterizes the congruence $M_0 \mid G(PX)$. Indeed, once~\eqref{p2:eq:witness-variance} holds, the second Cauchy--Schwarz step groups rows by the unit class $P \bmod M_0$ (eliminating the arbitrary weight $\alpha(X)$ since $X = a_* + M_0 X_0$ depends only on that class), pays the diagonal $n^{O(1)} 3^{u-x}$ using full-layer divisor moments, and controls off-diagonal pairs $P_1 \ne P_2$ via the two-row Burgess lemma of Part~I of~\cite{LuoDuWang2026}. Since $P_2 Z_{G,1} - P_1 Z_{G,2} = h(P_2 - P_1)/M_0 \ne 0$ and the parameter constraints $m_0 - 2z \ge \eta n/3 - O(r)$, $2t \ge 2m_0 + 9r$, and $4m_0 - 4r - 4z - 2(A + r + 2x - 1 - t) \ge 38r/3 - O(1)$ are all ensured by $A - 6z \ge \eta n$, the off-diagonal contribution is $O(3^{-cn})$.

To prove~\eqref{p2:eq:witness-variance}, recall from Part~I of~\cite{LuoDuWang2026} that frequencies of Hankel rank exceeding $k_0$ are controlled by Parseval and the truncated Hankel support, while the regime $\Delta \le -r$ is handled directly by the absolute mass bound $3^{\Delta + 6k_0 + O(1) + o(n)}$ (including the zero-conductor cutoff $3^{t-s+o(n)}$). Assume therefore that $\Delta > -r$. Then $x \ge \eta n/3 - O(r)$ in~(V) and $u \ge \eta n/3 - O(r)$ in~(VI) and~(VI+), so $x > 100r$ in every case. Every low-rank frequency $\xi$ (at most $3^{12k_0+4}$ in total) has a recurrence polynomial $p$ of degree at most $3k_0$ satisfying $\xi(p^3 \V_{A'}) = 0$. Since $x > 100r$, we have $P \nmid \pi p$, the rational function $Z_G / (\pi \lambda_0 P)$ has a simple pole at $P$, and the conductor cannot vanish. Because the untruncated witness is bounded pointwise by $n^{O(1)}$, an exponential saving in the first absolute moment suffices for~\eqref{p2:eq:witness-variance}.

Fix $\pi$, a low-rank frequency $\xi$ with recurrence $p$, and the numerator $J_0$ ($\deg J_0 < 3\deg p$) in the rational expansion
\[
\theta = \frac{J_0}{p^3} + \frac{U}{p^3 Z^2}, \qquad 0 \ne U \in \V_\ell, \qquad (\pi U Z)'' = 0,
\]
where $Z$ is a product of slot primes of degree $t$ and $p^3 \mid U + J_0 Z^2$. After absorbing the terms depending only on the label $(P, M_0)$, the varying phase is
\begin{equation}\label{p2:eq:varying-phase}
[T^{-1}]\bigl(\theta \lambda_0^{-1} T^A\bigr) - \left[\frac{c_{P, M_0} U}{p^3 Z^2}\right]_P, \qquad c_{P, M_0} = \lambda_0^{-1} h / M_0 \bmod P.
\end{equation}
We now perform the first Cauchy--Schwarz step with $Z$ as the outer variable, keeping the short Frobenius coefficients inside the inner sum. By the reduced-basis packing of Part~I of~\cite{LuoDuWang2026}, the $3$-slot orthogonal basis for $Z$ is packed into two columns $L, K$ of heights $v \le w$ with $v + w = \lfloor t/3 \rfloor$ and $b = w - v$, such that $Z = LK' - L'K$ and $V = \pi U = c^3 L + d^3 K$ with $c \in \V_{B_0 - v}$ and $d \in \V_{B_0 - w}$, where $B_0 = \lceil (\ell + r)/3 \rceil$ and
\[
N = 2B_0 - \lfloor t/3 \rfloor = \Delta_* + O(12r + 1) \ge 0.
\]
The coefficient box lengths are $\lambda_+ = (N + b)/2$ and $\lambda_- = (N - b)_+/2$, with total length $L_c = \lambda_+ + \lambda_- = N + (b - N)_+/2$. For every $m$ with $\deg m \le b$, the transformation $K \mapsto K + m^3 L$, $c \mapsto c - md$ leaves $(Z, V)$ and all tests and phases invariant, yielding at least $3^{b+1}$ equivalent representations per $Z$. Since the full column box contains $3^{t+O(1)}$ pairs $(L, K)$, each height stratum contains at most $3^{t-b+O(1)}$ values of $Z$. Large skew $b > N + 100r$ contributes at most $3^{L_c - b + o(n)} \le 3^{-50r + o(n)}$ trivially.

For $b \le N + 100r$, we linearize the absolute value on the active label $\nu$: in Branch~V we pick for each $P$ a worst modulus $M_0$ (independent of $Z, c, d$) and sum over $\nu = P \in \Pset_x$ ($e = x$); in Branches~VI and~VI+ we fix $P$ and sum over $\nu = M_0 \in \M_u$ ($e = u$), retaining the outer average over $P \in \Pset_x$ in Branch~VI+. Applying Cauchy--Schwarz in $Z$ after summing over $(c, d)$ and $\nu$, averaging over equivalent representations, and extending the resulting non-negative square to the full column box $(L, K)$ (which drops the slot-factorization condition on $Z$ while preserving $P \nmid Z$, $(\pi p, Z) = 1$, $\deg Z = t$, and all conditions on $V$), we arrive at
\begin{equation}\label{p2:eq:z-outer-square}
3^{-2b + o(n)} \E_{L, K} \left|3^{-e} \sum_{\nu} a_\nu \sum_{(c, d) \ne (0, 0)} \mathcal{I}_\nu \, \mathbf{e}(\Phi_\nu)\right|^2,
\end{equation}
where $|a_\nu| \le 1$ after extracting polynomial factors. We freeze the top $30r$ coefficients of $L$ and $K$ and their residue classes modulo $R_f = \pi^2 p^6$, retaining $P \nmid Z$. By long division, $\theta - J_0/p^3$ reads only $9k_0 + O(1)$ coefficients beyond $T^{-A'-1}$, so the degree, frequency, infinite-place phase, and small-modulus conditions are fixed on each frozen fiber. The remaining free lengths of $L, K$ are at least $t/2 \mp 3b/2 - 34r - O(1)$, which enjoy a linear margin by~\eqref{p2:eq:viplus-margin} (and by $t_* - 3\Delta_* \ge x + 4\eta n/3$ in Branches~V and~VI).

We first complete Branches~V and~VI by expanding~\eqref{p2:eq:z-outer-square}. Call a prime $P$ active if the difference of the two linear numerator vectors at $P$ is nonzero. In Branch~V, $\lambda_+ \le N + 50r < x$ with a linear margin, so distinct primes $P_1 \ne P_2$ produce two active primes, while $P_1 = P_2$ uses the same $M_0$ and cancels if and only if $(c, d) = (\widetilde{c}, \widetilde{d})$, costing at most $3^{L_c - x - 2b + o(n)} \le 3^{N - x + o(n)}$. In Branch~VI, $\lambda_+ \le N + 50r < u \le x$ with a linear margin, and cancellation requires $\widetilde{M}_0 (c^3, d^3) \equiv M_0 (\widetilde{c}^3, \widetilde{d}^3) \pmod P$, whence $P \mid c\widetilde{d} - \widetilde{c} d$. Since $\deg(c\widetilde{d} - \widetilde{c} d) < N < x$, exact equality $c\widetilde{d} = \widetilde{c} d$ follows; counting non-zero factorizations ($3^{o(n)}$ divisors per product) and coordinate-axis pairs gives at most $3^{N+b+o(n)}$ coefficient pairs, and for each pair and $M_0$ the modulus $\widetilde{M}_0 \in \M_u$ is uniquely determined modulo $P$ ($u \le x$), so cancellation costs at most $3^{N - u - b + o(n)}$. For every non-canceling pair, let $j \in \{x, 2x\}$ denote the degree of the active prime product ($j = x$ in Branch~VI). Completing $(L, K)$ modulo the active modulus yields dual numerator lengths $H_\pm \le (2j - t/2 \pm 3b/2 + 34r + O(1))_+$. By the first local four-variable transform (in values and first derivatives) of Part~I of~\cite{LuoDuWang2026}, each active prime contributes $4|P|^{-2}$ when the derivative frequency vector is nonzero, $O(|P|^{-1})$ when it vanishes but the total frequency is nonzero (in which case both numerators are divisible by $P$, recovering the $|P|$ factor from the box count), and $O(|P|^{-2})$ at zero total frequency. Hence each pair has completion exponent at most
\[
-2j + H_+ + H_- \le \max(-2j,\ -t/2 + 3b/2,\ 2j - t) + 68r + O(1).
\]
Adding $2L_c - 2b$ and using $2L_c - 2b + 3b/2 \le 2N + 50r$, the resulting saving is strictly exponential provided $\Delta_* < x$ and $2\Delta_* < t_* - 4x$ in Branch~V, and $\Delta_* < u$ and $2\Delta_* < t_* - 2x$ in Branch~VI (both pairs imply $4\Delta_* < t_*$). Substituting $t_*$ and $\Delta_*$ reproduces precisely the linear inequalities of~(V) and~(VI), establishing~\eqref{p2:eq:witness-variance} in both branches.

We now prove Branch~VI+, which removes the second inequality of~(VI) by keeping the $(M_0, c, d)$-sum inside the local completion and averaging over $P \in \Pset_x$ via $(3^{-x}\sum_P |S_P|)^2 \le 3^{-x}\sum_P |S_P|^2$. Set $Q = 3^x$ and let $\psi_P$ be the standard trace character on $K_P = R/P$. Once the top coefficients and residue modulo $R_f$ of $(L, K)$ are frozen, the map $(c, d) \mapsto V = c^3 L + d^3 K$ is $\F_3$-linear, and all truncation, divisibility, and low-rank constraints cut out an $\F_3$-affine subspace $\mathcal{E}$ (minus the origin, since $P \nmid Z$ implies $V = 0 \iff c = d = 0$) carrying an affine-linear infinite-place phase $\ell_0(c, d)$. Since the lower polynomial quotient in~\eqref{p2:eq:varying-phase} contributes only a constant phase to $a_{M_0}$, both $\mathcal{E}$ and $\ell_0$ are independent of $M_0$.

Completing $(L, K)$ modulo $P$ introduces dual numerators $(\xi, \zeta)$ of lengths $H_\pm = (2x - t_*/2 \pm 3b/2 + O(r+1))_+$. Notice that $H_- < x$, and when both lengths are positive we have $H_+ + H_- \le 4x - t_* + O(r) = \Delta_* - 4z + O(r) < x$ by~\eqref{p2:eq:viplus-margin}. In terms of the local value row $R_1$ and derivative row $S_1$, the completion frequency is $A_1 \cdot R_1 + B_1 \cdot S_1$, where $B_1 = (\xi, \zeta)/(R_f (P')^2)$ and $A_1 = (\xi', \zeta')/(R_f (P')^2) + c_* (\xi, \zeta)$.

Suppose first that $B_1 \ne 0$. Choosing $R_0 = (\zeta, -\xi) \bmod P$ and $S_0$ with $\det(R_0, S_0) = 1$, and summing first along the linear fiber $R_1 = s R_0$, $S_1 = t' S_0 + l R_0$ (which leaves $Z = \det(R_1, S_1) = st'$ invariant), we substitute $v = 1/(s(t')^2)$ to rewrite the normalized local transform as
\begin{equation}\label{p2:eq:viplus-local}
Q^{-3} \sum_{v \ne 0} |F(v)|^2 \sum_{t' \ne 0} \psi_P\!\left(\frac{\alpha}{v (t')^2} + \beta t'\right),
\end{equation}
where $\alpha = (\xi'\zeta - \xi\zeta')/(R_f (P')^2)$, $\beta = B_1 \cdot S_0 \ne 0$, and
\[
F(v) = 3^{-u} \sum_{M_0 \in \M_u} a_{M_0} G_0(v / M_0), \qquad
G_0(w) = \sum_{(c, d) \in \mathcal{E} \setminus \{0\}} \mathbf{e}(\ell_0(c, d)) \, \psi_P(w \phi(c, d)),
\]
with $\phi(c, d) = C_*(\zeta c^3 - \xi d^3) \pmod P$ for a unit $C_*$ independent of $M_0$. If $\alpha = 0$, the inner $t'$-sum equals $-1$, and Parseval in $v$ counts solutions to $\phi(c, d)/M_0 = \phi(c', d')/M_0'$. Pairs with $\phi = 0$ contribute at most $3^{2\lambda_+}$, while nonzero values determine $M_0' \in \M_u$ uniquely modulo $P$, giving
\[
Q^{-1} \sum_{v} |F(v)|^2 \le 3^{2\lambda_+} + 3^{2L_c - u} \ll 3^{N + b + O(r)}.
\]
Multiplying by $Q^{-2} 3^{-2b + H_+ + H_-}$ yields exponent at most $\Delta_* - b + 2x - t_*$ (when both $H_\pm > 0$) or $\Delta_* + b/2 - t_*/2$ (when only $H_+ > 0$), both strictly negative by~\eqref{p2:eq:viplus-margin}.

If instead $\alpha \ne 0$, then both $\xi$ and $\zeta$ are nonzero, so $H_+ + H_- < x$, and the inner $t'$-sum in~\eqref{p2:eq:viplus-local} is bounded by $3 Q^{1/2}$ by Weil's bound for curves~\cite{Weil1948}. Let $K_0$ be the size of $\ker \phi$ on the full coefficient box. Because $G_0$ is the Fourier transform of an affine subspace minus the origin, we have $Q^{-1} \sum_w |G_0(w)| \le K_0 + 1$. For every $v \ne 0$, the map $M_0 \mapsto v/M_0 \bmod P$ is injective on $\M_u$, whence $\sup_{v \ne 0} |F(v)| \le 3^{x - u}(K_0 + 1)$ and $Q^{-1}\sum_{v \ne 0} |F(v)| \le K_0 + 1$, giving
\[
Q^{-1} \sum_{v \ne 0} |F(v)|^2 \le 3^{x - u}(K_0 + 1)^2.
\]
We enlarge the numerator box to a common box depending only on degrees and average over $P \in \Pset_x$. Any two nonzero vectors in $\ker \phi$ have determinant divisible by $P$ and of degree strictly less than $L_c < x$, so they are proportional over $R$. Writing the primitive ratio as coprime $(c_0, d_0)$ of degrees $i, j$, we have $K_0 = 3^e$ with $i + j + 2e \le L_c$, and $P \mid \zeta c_0^3 - \xi d_0^3$. Because $\alpha \ne 0$, the ratio $\xi/\zeta$ is not a cube in $\F_3(T)$, so $\zeta c_0^3 - \xi d_0^3$ is a nonzero polynomial of degree $O(n)$, admitting at most $O_\eta(1)$ prime divisors $P \in \Pset_x$. Summing over primitive ratios yields $3^{-x}\sum_{P \in \Pset_x} K_0^2 \le 1 + 3^{L_c - x + o(n)}$. Inserting this into~\eqref{p2:eq:viplus-local} together with $3 Q^{-3/2}$ and $3^{-2b + H_+ + H_-}$ yields an exponent at most
\[
4x - t_* + x - u - \frac{3}{2}x - 2b + O(r) + o(n) \le \Delta_* - u - \frac{x}{2} - 4z + O(r) + o(n) < 0.
\]

Finally, when $B_1 = 0$, the zero total frequency is controlled by the Branch~VI cancellation and active bounds ($3^{\Delta_* - u}$ and $3^{2L_c - 2b - 2x}$). Nonzero total frequency forces $\zeta = 0$ and $P \mid \xi \ne 0$, giving at most $3^{(H_+ - x)_+}$ numerators. The $O(Q^{-1})$ exception requires $d^3/M_0 = (d')^3/M_0'$, contributing exponent at most $\Delta_* + b/2 - t_*/2 < 0$, while the $O(Q^{-2})$ portion contributes at most $2\Delta_* - x - t_*/2 < 0$. All margins are linear in $n$, which establishes~\eqref{p2:eq:witness-variance} and completes the proof of Proposition~\ref{p2:prop:branches-v-vi}.
\end{proof}

\subsection{Half-degree Dirichlet Weil RH and signed sieve level on rough sources}\label{p2:subsec:signed-sieve-level}

For an integer $y \ge 0$ and divisor-bounded coefficients $|\gamma(M)| \le \tau(M)^B$, define the target-marked sum
\[
L_y(F) = \sum_{\substack{M \in \M_y \\ M \mid G(F)}} \gamma(M)\,\mathcal{A}(G(F), M),
\]
where $\mathcal{A}(G, M)$ is any of the four signed functions $\mu(G/M)$, $\mu(G)$, $\lambdaL(G)$, or $\lambdaL(G/M)$. Note the exact identities
\begin{equation}\label{p2:eq:mobius-split}
\mu(MZ) = \mu(M)\mu(Z)\sum_{b \mid (M, Z)} \mu(b) = \mu(M) \sum_{\substack{J \mid Z \\ \rad(J) \mid M}} \mu(Z/J), \qquad
\lambdaL(MZ) = \lambdaL(M) \sum_{J^2 \mid Z} \mu(Z/J^2).
\end{equation}
On the rough source $\mathcal{R}_a$, we introduce the two channels
\[
S_a(W_\delta) = \sum_{F \in \mathcal{R}_a} W_\delta(F) L_y(F), \qquad C_a = \sum_{F \in \mathcal{R}_a} \mu(F) L_y(F),
\]
where in the $S$-channel we permit an arbitrary half-degree rough-divisor weight
\begin{equation}\label{p2:eq:half-deg-weight}
W_\delta(F) = \sum_{\substack{D \mid F,\ \deg D \le (1/2 - \delta)n \\ D = 1\text{ or }p^-(D) > an}} \alpha_D, \qquad |\alpha_D| \le \tau(D)^B,
\end{equation}
for a fixed $\delta \in (0, 1/2)$. The bottom layer of the $S$-channel relies on the following uniform Dirichlet Weil RH estimate.

\begin{lemma}\label{p2:lem:dirichlet-rh-mobius}
Let $0 \le N = O(n)$, let $\chi$ be any Dirichlet character modulo a monic polynomial of degree $O(n)$ (including the principal character), and let $J \in R$ be monic of degree $O(n)$. Then uniformly,
\begin{equation}\label{p2:eq:dirichlet-rh-mobius}
\left|\sum_{\substack{Z \in \M_N \\ (Z, J) = 1}} \mu(Z)\chi(Z)\right|
+ \left|\sum_{\substack{Z \in \M_N \\ (Z, J) = 1}} \lambdaL(Z)\chi(Z)\right|
\le 3^{N/2 + o(n)}.
\end{equation}
\end{lemma}

\begin{proof}
For a non-principal character $\chi$, the Dirichlet $L$-function $L(z, \chi)$ is a polynomial of degree $O(n)$ whose inverse roots have modulus at most $\sqrt{3}$ by Weil's Riemann hypothesis for curves~\cite{Weil1948,Rosen2002}. Set $m = \lfloor \log_3 n \rfloor$ and $\rho = 3^{-1/2}\exp(-3\log\log n / m)$. On the circle $|z| = \rho$, we split the power series of $\log L(z, \chi)$ at degree $m$: the terms of degree $i \le m$ are bounded trivially using $\sum_{\deg f = i} \Lambda(f) = 3^i$, contributing $O(\sqrt{n})$, while the tail $i > m$ is bounded via the Riemann hypothesis by $O(n \sum_{i > m} i^{-1} \exp(-3i\log\log n / m)) = o(n)$. Applying Cauchy's integral formula to $1/L(z, \chi)$ on $|z| = \rho$ yields $\bigl|\sum_{Z \in \M_N} \mu(Z)\chi(Z)\bigr| \le 3^{N/2 + o(n)}$. For the principal character, $1/L(z, \chi_0) = (1 - 3z)\prod_{p \mid q_\chi} (1 - z^{d_p})^{-1}$, and imposing $(Z, J) = 1$ in either case multiplies by $\prod_{p \mid J}(1 - \chi(p) z^{d_p})^{-1}$. Because any polynomial of degree $O(n)$ has $o(n)$ distinct irreducible factors, these extra Euler factors contribute at most $\exp(o(n))$ on $|z| = \rho$. Finally, writing $\lambdaL(Z) = \sum_{J_1^2 \mid Z} \mu(Z/J_1^2)$ and summing over $J_1$ gives the $\lambdaL$ bound in~\eqref{p2:eq:dirichlet-rh-mobius}.
\end{proof}

We call a weight $\gamma(M)$ supported on $d_M \le \theta n$ \emph{well-factorable} of level $\theta$ if every $M$ in its support can be factored as $M = M_0 B_1$ with $d_{M_0} \le d$ and $d_{B_1} \le \lfloor \theta n \rfloor - d$ for every integer $0 \le d \le \lfloor \theta n \rfloor$, with the factorization determined canonically as a function of $M$ and $d$.

\begin{theorem}\label{p2:thm:signed-level}
Fix $a < 3/19$, $\delta \in (0, 1/2)$, and $B \ge 0$. Suppose that $\gamma(M)$ satisfies $|\gamma(M)| \le \tau(M)^B$ and is supported on $y = d_M \le \theta n$.
\begin{enumerate}
\item[(a)] If $\theta < 1/10$, then for every $y \le \theta n$,
\begin{equation}\label{p2:eq:signed-level-bound}
|S_a(W_\delta)| + |C_a| \ll 3^n\, 3^{-c\sqrt{n}}
\end{equation}
for some constant $c = c(a, \theta, \delta) > 0$.
\item[(b)] If $\theta < 1/6$ and $\gamma(M)$ is well-factorable of level $\theta$, then~\eqref{p2:eq:signed-level-bound} holds for every $y \le \theta n$.
\end{enumerate}
\end{theorem}

\begin{proof}
We first note that over $\M_n$, $\tau^j \le \tau_{2^j}$ has mean $\binom{n + 2^j - 1}{2^j - 1} = n^{O_j(1)}$, so by Cauchy--Schwarz any exceptional subset of $\M_n$ of density $\xi_0$ contributes at most $3^n n^{O(1)} \xi_0^{1/2}$ even in the presence of divisor-power weights. On $\mathcal{R}_a$, any prime $p \mid (M, h)$ with $M \mid G(F)$ also divides $F$ and hence has degree $> an$; there are at most $1/a$ such primes, each dividing $3^{n - d_p}$ elements of $\M_n$, so removing $(M, h) > 1$ (and similarly $(D, h) > 1$ in $W_\delta$) incurs an exponentially small error. Removing the squarefree constraint on $F$ and replacing $\mu(F)$ by $\lambdaL(F)$ in $C_a$ likewise costs $O(3^{n - an/2})$.

Set $H_1 = \lfloor \sqrt{n} \rfloor$. We remove primes of degree $\le H_1$ from $F$ via a Bonferroni truncation of even depth $L \asymp c_* n / H_1$ with $L H_1 \le c_* n$, where $c_* > 0$ is small compared to $\delta$ and all linear margins below. The normalized $L^1$-gap between the $L$- and $(L-1)$-envelopes is at most $(\sum_{d_p \le H_1} |p|^{-1})^L / L! \ll \exp(-c'\sqrt{n}\log n)$, and since the gap is bounded pointwise by $\tau(F)$, Cauchy--Schwarz absorbs all divisor-power weights. This leaves squarefree short moduli $R \mid F$ of degree $\le c_* n$ with coefficients in $\{0, \pm 1\}$.

Consider first the bottom layer (where no prime of degree $> H_1$ has been peeled from $F$). In the $S$-channel with $W_\delta(F)$, let $l = d_{DR} = d_D + d_R$, $g = (DR, h)$, $g_0 = d_g$, $K_1 = DR/g$, and $k = d_{K_1}$. Since $(M, h) = 1$ and $M \mid G$, we automatically have $(M, DR) = 1$. Writing $G = M g Z$ with $N = n - y - g_0$, the condition $DR \mid F$ becomes the unit congruence $M Z \equiv h/g \pmod{K_1}$. Expanding this congruence via Dirichlet characters $\chi \bmod K_1$ (and expanding $\mu(MgZ)$ by the first identity in~\eqref{p2:eq:mobius-split} over $b \mid (M, Z)$ of degree $i$, setting $b = 1$ for the other three choices of $\mathcal{A}$), we apply Lemma~\ref{p2:lem:dirichlet-rh-mobius} to the $Z$-sum and orthogonality to the $M$-sum (noting that each unit class modulo $K_1$ contains at most $3^{(y - i - k)_+}$ monic polynomials of degree $y - i$). For fixed $D$ and $R$, this bounds the sum by
\[
\sum_{i \le \min(y, N)} 3^i \cdot 3^{(N - i)/2 + (y - i)/2 + (y - i - k)_+/2 + o(n)} \le 3^{(n - g_0)/2 + (y - k)_+/2 + o(n)}.
\]
Summing over $D$ and $R$ multiplies by $3^l$. If $y \le k$, the total exponent is $l + (n - g_0)/2 + o(n) \le (1 - \delta + c_*)n$; if $y > k$, the exponent is $(n + l + y)/2 + o(n) \le (n/2 + y + c_* n/2) + o(n) \le (2/3 + c_*/2)n$. Choosing $c_*$ sufficiently small yields an exponential saving.

In the bottom layer of the $C$-channel (where $W_\delta \equiv 1$), fix a small $\epsilon_0 > 0$. If $y \le \epsilon_0 n$, we write $F = F_0 + RMX$ ($X \in \M_{n - y - d_R}$), obtaining two affine forms $F$ and $G/M$ (or $G$) of determinant $Rh$ (or $RMh$) and slopes of degree at most $y + d_R$, which are bounded with exponential saving by the two-line small-slope Chowla estimate of Part~I of~\cite{LuoDuWang2026} once $\epsilon_0 + c_*$ is sufficiently small. If $y > \epsilon_0 n$, we swap source and target via $G = MZ$ and $F = \lambda_0^{-1} G - \lambda_0^{-1} h$, expand $\lambdaL(F) = \lambdaL(R) \sum_{K_1^2 \mid F/R} \mu(F/(R K_1^2))$, and apply Branch~I of Part~I of~\cite{LuoDuWang2026} with $x = y$, $u = 0$, and $B_1 = R K_1^2$ (absorbing $\mu(Z)$ or $\lambdaL(Z)$ into the arbitrary factor $\alpha(Z)$, and for $\mu(G)$ fixing the short common divisor $b \mid (M, Z)$ outside first and discarding large $b$ and large $K_1$ via the full-layer squareful tail).

It remains to estimate the shells $H_1 < k \le \lfloor an \rfloor$. We peel a minimal prime factor $P \in \Pset_k$ from $F = PX$ using the multiplicity-splitting weight $\mathbf{1}_{p^-(X) \ge k} / (1 + \#\{p \mid X : d_p = k\})$. If $F$ has $m$ distinct minimal primes of degree $k$ of which $r_0$ are repeated, the weights sum to $1 - r_0/(m(m+1))$, so the discrepancy lies on the $O(3^{-H_1})$ squareful tail. In the $C$-channel this multiplies by $-\lambdaL(X)$, while in the $S$-channel $W_\delta(PX) = W_\delta(X)$ because $k \le an$ excludes $P$ from $W_\delta$. Deleting $P \mid h$ costs $O(n 3^{-H_1})$, ensuring $(P M_0, h) = 1$.

Write normalized degrees $X_1 = k/n$ and $Y = y/n$, and choose a small $\rho > 0$. For $\mu(G)$ we use the middle identity of~\eqref{p2:eq:mobius-split} to absorb $J$ into $B_1$; for $\lambdaL(G)$ or $\lambdaL(G/M)$ we absorb $J^2$ into $B_1$. If $d_J$ (or $2 d_J$) exceeds $\varepsilon n$, then $G$ has a square factor of root degree $> \varepsilon n/2$, which lies in the full-layer squareful tail; otherwise the extra degree adds at most $\varepsilon n$ to $z$ and is absorbed into the open margins below. On large shells $X_1 > Y + \rho$, we take $u = Y$ and $z = 0$. Comparing Branch~I of Part~I of~\cite{LuoDuWang2026} with Branch~VI of Proposition~\ref{p2:prop:branches-v-vi} gives the admissible upper envelope
\[
U(Y) = \begin{cases}
(1 - Y)/6, & 0 \le Y \le 1/19, \\
(1 + 2Y)/7, & 1/19 \le Y \le 2/17, \\
(1 - Y)/5, & 2/17 \le Y \le 1/6.
\end{cases}
\]
Since $\min_{0 \le Y \le 1/6} U(Y) = U(1/19) = 3/19$, every $a < 3/19$ has a uniform linear margin on all large shells.

On small shells $X_1 \le Y + \rho$ in part~(a), we take $M_0 = 1$, $u = 0$, and $z = Y$. Branch~V of Proposition~\ref{p2:prop:branches-v-vi} requires $10\theta + 4\rho < 1$ and $9\theta + 7\rho < 1$, both of which hold for any $\theta < 1/10$ and small $\rho > 0$. On small shells in part~(b), well-factorability allows us to split $M = M_0 B_1$ with $u \le (X_1 - \rho)_+$ and $z \le \theta - X_1 + \rho + O(1/n)$. When $X_1 \le 1/9$, the two linear forms of Branch~V are at most $6\theta - X_1 + 5\rho$ and $6X_1 + 2\theta + \rho$; when $X_1 \ge 1/9$, the two linear forms of Branch~VI are at most $8\theta - 3X_1 + 10\rho$ and $4X_1 + 2\theta + \rho$. All four forms are strictly less than $1$ for every $\theta < 1/6$ and sufficiently small $\rho > 0$. In every shell, the diagonal term of Proposition~\ref{p2:prop:branches-v-vi} saves at least $3^{-\min(k, \rho n)/2} \le 3^{-H_1/2}$. Summing over $H_1 < k \le \lfloor an \rfloor$ establishes~\eqref{p2:eq:signed-level-bound}.
\end{proof}

\subsection{Bidirectional linear sieve, five-prime pair counting, and proof of Theorem~\ref{thm:goldbach-f3}(a)}\label{p2:subsec:13-24-sieve}

We now transfer the signed level $\theta < 1/6$ of Theorem~\ref{p2:thm:signed-level}(b) from the rough source $\mathcal{R}_a$ to genuine primes $P \in \Pset_n$. Fix $a \in (1/7, 3/19)$ and $\delta \in (0, 1/10)$. Every $F \in \mathcal{R}_a$ has $1 \le j \le 6$ distinct prime factors. Define the half-degree source weight
\begin{equation}\label{p2:eq:q-delta}
q_\delta(F) = \mathbf{1}_{\mu(F) = -1} + \frac{1}{3}\mathbf{1}_{\mu(F) = 1}
- \frac{1}{3}\sum_{\substack{D \mid F,\ D \ne 1 \\ \deg D \le (1/2 - \delta)n}} 1
+ \frac{2}{3}\sum_{\substack{D \mid F,\ \Omega(D) = 2 \\ \deg D < 2n/5}} 1.
\end{equation}
Writing $\mathbf{1}_{\mu(F)=-1} + \frac{1}{3}\mathbf{1}_{\mu(F)=1} = \frac{2}{3} - \frac{1}{3}\mu(F)$, the $\mu(F)$ term enters the $C$-channel without any extra divisor weight, while the remaining terms form an admissible weight $W_\delta(F)$ of the shape~\eqref{p2:eq:half-deg-weight} in the $S$-channel. Theorem~\ref{p2:thm:signed-level}(b) therefore yields, for every well-factorable weight $\gamma(M)$ of level $\theta < 1/6$,
\begin{equation}\label{p2:eq:q-delta-cancel}
\sum_{F \in \mathcal{R}_a} q_\delta(F) L_y(F) \ll_\delta 3^n\, 3^{-c_\delta \sqrt{n}}.
\end{equation}
On genuine primes $F \in \Pset_n$, we have $q_\delta(F) = 1$. On composite $F \in \mathcal{R}_a$ with $j \in \{2, \dots, 6\}$ prime factors of relative degrees $x_1 \le \cdots \le x_j$ (away from the $\delta$-neighborhood of half-degree subset sums), pairing each divisor with its complement leaves $2^{j-1} - 1$ nontrivial divisors of degree $< n/2$. Setting $m = \#\{i < k : x_i + x_k < 2/5\}$, the limiting weight $q$ takes the values $0$, $2m/3$, $-2 + 2m/3$, $-4 + 2m/3$, and $-10 + 2m/3$ for $j = 2, 3, 4, 5, 6$, respectively.

For $j = 3$, at most one pair has sum $< 2/5$ (otherwise the two pairs would sum to more than $1$), so $m \le 1$ and $q \ge 0$. For $j = 4$, complementary pairs cannot both have sum $< 2/5$, so $m \le 3$ and $q \le 0$. For $j = 5$, if $m \ge 7$ then $x_1 + x_5 < 2/5$ (else $x_5$ contributes no pair) and $x_3 + x_4 \ge 2/5$ (else $x_1 + x_2 + x_3 + x_4 + x_5 < 1$ or $x_2 > 1/5$, contradicting $x_2 \le x_3$); hence the three pairs among $\{x_3, x_4, x_5\}$ fail, forcing $m = 7$ and $x_2 + x_5 < 2/5$. On this seven-edge locus we have $q = +2/3$ instead of $-q$, requiring an extra $+4/3$ correction when bounding $|q|$.

Define the Buchstab simplex integrals $b_1(u) = \mathbf{1}_{u \ge 1}$ and, for $j \ge 2$,
\begin{equation}\label{p2:eq:bj-def}
b_j(u) = \frac{1}{j!} \int_{\substack{x_i > 1/u \\ x_1 + \cdots + x_j = 1}} \frac{dx_1 \cdots dx_{j-1}}{x_1 \cdots x_j}
= \int_{j-1}^{u-1} b_{j-1}(t)\,\frac{dt}{t} \qquad (u > j),
\end{equation}
with $b_j(u) = 0$ for $u \le j$. Set $B_j(a) = b_j(1/a)$ and, for $U = 1/a$ and $j \ge 3$,
\[
H_j(U) = \int_2^{2U/5} b_2(t) b_{j-2}(U - t)\,\frac{U\,dt}{t(U - t)}.
\]
By the Prime Polynomial Theorem $\pi_3(d) = 3^d/d + O(3^{d/2}/d)$, the mass of the $j$-prime layer in $\mathcal{R}_a$ divided by $\pi_3(n)$ converges to $B_j(a)$, and the $j$-prime moment of $m$ converges to $H_j(1/a)$. On the seven-edge locus of $j = 5$, putting $x_2 = t \in [a, 1/5]$ and $x_1 = s \in [2t - 1/5, t]$, the remaining three variables satisfy $x_i < 2/5 - t$ with gaps summing to $1/5 - 2t + s$, whose ordered slice has area at most $(1/5 - 2t + s)^2/12$. Bounding $\prod_{i=1}^5 x_i \ge a^5$ and integrating over $(t, s)$ shows that the seven-edge correction is at most $(1/5 - a)^4 / (108 a^5)$. Hence the limiting composite-source mass $\pi_3(n)^{-1} \sum_{F \in \mathcal{R}_a \setminus \Pset_n} |q_\delta(F)|$ is bounded above (as $n \to \infty$ and $\delta \downarrow 0$) by
\begin{equation}\label{p2:eq:Ca-def}
C(a) = 2B_4(a) + 4B_5(a) + 10B_6(a) + \frac{2}{3}\bigl(H_3(1/a) - H_4(1/a) - H_5(1/a) - H_6(1/a)\bigr) + \frac{(1/5 - a)^4}{108 a^5}.
\end{equation}
Omitting the two-prime edge term in~\eqref{p2:eq:q-delta} gives the simpler basic half-degree weight $q_\delta^{(0)}$, whose composite-source cost is $C_{\mathrm{basic}}(a) = 2B_4(a) + 4B_5(a) + 10B_6(a)$.

We next recall the unsigned bidirectional arithmetic progression input and the linear sieve normalization~\cite{FriedlanderIwaniec2010}. For any fixed-multiplicity rough profile of $F$ (every prime factor of degree $> \alpha n$) with a bounded non-negative degree-profile weight, expanding the congruence $M \mid G(F)$ for $(M, h) = 1$ via Dirichlet characters modulo $M$ and multiplying the individual Weil RH prime character bounds $|\sum_{p \in \Pset_d} \chi(p)| \ll n 3^{d/2}$ gives error $n^{O(1)} 3^{n/2}$ per modulus, and principal-character main term divided by $\varphi(M)$ (with relative error $O(n^{O(1)} 3^{-\alpha n})$ from deleting primes dividing $M$, and $O(3^{-\alpha n/2})$ from removing repeated prime factors). Thus we have an unsigned level of distribution $\tau < 1/2$ with divisor-power weights in both directions (sifting $G(F)$ for $F$ in a fixed profile, and reverse-sifting $F \in \Pset_n$ for $G$ in a fixed profile). By the polynomial Mertens theorem, the sifting product over primes $p \nmid h$ of degree $\le \beta n$ satisfies uniformly
\[
V_h(\beta n) = \prod_{\deg p \le \beta n} (1 - g_h(p)) = (1 + o(1)) \frac{e^{-\gamma} \Sf(h)}{\beta n},
\]
where $\gamma$ is the Euler--Mascheroni constant. Setting $g_j(u) = b_j(u)/u$, $O(u) = \sum_{j\text{ odd}} b_j(u)$, $E(u) = \sum_{j \ge 2\text{ even}} b_j(u)$, $U_0(u) = O(u)/u$, and $D_e(u) = E(u)/u$, the standard dimension-one Rosser--Iwaniec upper and lower sieve functions~\cite{FriedlanderIwaniec2010} are
\[
F(s) = 2e^\gamma U_0(s), \qquad f(s) = 2e^\gamma D_e(s) \qquad (s \ge 1),
\]
extended by $F(s) = 2e^\gamma/s$ and $f(s) = 0$ on $0 < s < 1$. The Rosser--Iwaniec upper and lower weights of level $D = \lfloor \theta n \rfloor$ enforce $\sum_{j < i} d_j + 3 d_i < D$ on tested indices in decreasing degree order (and $\sum_{j < i} d_j + 2 d_i < D$ on unchecked indices, with $2\beta < \theta$ for the lower sieve). Consequently, at each step of a greedy placement of the prime factors of $M$ into any two prescribed capacities summing to $D$, at least one bin has remaining capacity $\ge d_i$. Thus Rosser--Iwaniec weights are well-factorable of level $\theta$, and Theorem~\ref{p2:thm:signed-level}(b) applies to them for every $\theta < 1/6$.

Let $P$ denote the prime-source counting measure on $\Pset_n$, let $C_\delta$ denote the composite rough-source measure on $\mathcal{R}_a \setminus \Pset_n$ weighted by $|q_\delta|$, let $I = \mathbf{1}_{p^-(G) > \beta n}$, and for $\epsilon \in \{\pm 1\}$ put
\[
H_\epsilon = \frac{1 + \epsilon \lambdaL(G)}{2}, \qquad D_\epsilon = \frac{|q_\delta| + \epsilon q_\delta \lambdaL(G)}{2}.
\]
Pointwise on $\mathcal{R}_a$ we have $P H_\epsilon \le D_\epsilon \le P H_\epsilon + C_\delta$. By~\eqref{p2:eq:q-delta-cancel}, for any Rosser--Iwaniec sieve combination of level $\theta < 1/6$, the signed term $\epsilon q_\delta \lambdaL(G)$ contributes $O_\delta(3^n 3^{-c_\delta \sqrt{n}})$, so the main term of $D_\epsilon$ equals half the unsigned main term of $P + C_\delta$. Lower-sifting $D_\epsilon$ at level $\theta$ and subtracting the unsigned upper sieve of $C_\delta$ at level $\tau < 1/2$, or lower-sifting $P$ at level $\tau$ and subtracting the upper sieve of $D_{-\epsilon}$ at level $\theta$, we let $n \to \infty$ first and then $\delta \downarrow 0$ (bounding the $\delta$-thin half-degree strips via the unsigned level $\tau$, so their contribution is $O(\delta \Xh_h)$). Writing $w = 1/\beta$, $s = w\theta$, $v = w\tau$, and converting to units of $\Xh_h$ via $\pi_3(n) V_h(\beta n) = (w e^{-\gamma} + o(1)) \Xh_h$, we deduce that for both $\epsilon = +1$ and $\epsilon = -1$,
\begin{equation}\label{p2:eq:L-lower}
\frac{P(H_\epsilon I)}{\Xh_h} \ge L + o(1), \qquad
L = \max\Bigl\{w\bigl((1 + C) D_e(s) - 2C U_0(v)\bigr),\ w\bigl(2 D_e(v) - (1 + C) U_0(s)\bigr)\Bigr\},
\end{equation}
where $C$ is any valid upper bound for the composite-source cost ($C(a)$ or $C_{\mathrm{basic}}(a)$). Removing squareful targets $G$ costs $O(3^{n - \lfloor \beta n \rfloor}) = o(\Xh_h)$, so on the surviving set we have $\mu^2(G) = 1$ and $\mu(G) = \lambdaL(G)$.

To eliminate targets with $\Omega(G) \ge 5$ (odd) or $\Omega(G) \ge 6$ (even), we reverse-sift $F \in \Pset_n$ on target degree profiles using the unsigned level $\tau < 1/2$. With sifting degree $\tau n/2$ and level $\tau n$ (using $F(2) = e^\gamma$, avoiding the endpoint via $2 + \epsilon$ and letting $\epsilon \downarrow 0$), the prime-source count of any bounded non-negative target profile is bounded above by $(2/\tau + o(1))\Xh_h$ times its limiting target mass in units of $\pi_3(n)$. For the even tail ($j \ge 6$), this directly subtracts $(2/\tau)\sum_{j \ge 6\text{ even}} b_j(w)$. For the odd tail, full reverse upper-sifting of the $5$-prime layer exceeds $L$, so we refine it with the following combinatorial inequality.

\begin{lemma}\label{p2:lem:five-prime-pairs}
Let $G \in \M_n$ be a squarefree product of five monic irreducibles of relative degrees $x_1 \le x_2 \le x_3 \le x_4 \le x_5$ summing to $1$. Then the number of unordered prime pairs $N_2(G) = \#\{\{p, q\} \subset \operatorname{supp}(G) : d_p + d_q \le n/3\}$ satisfies $N_2(G) \le 6$.
\end{lemma}

\begin{proof}
Suppose first that $x_2 + x_5 \le 1/3$. Then $x_3 + x_4 + x_5 \le 3(1/3 - x_2) = 1 - 3x_2$, so $1 = \sum_{i=1}^5 x_i \le 2x_2 + (1 - 3x_2) = 1 - x_2 < 1$, a contradiction. Thus $x_5$ cannot form a valid pair with $x_2$, $x_3$, or $x_4$. If $x_1 + x_5 > 1/3$, then $x_5$ participates in no valid pair and at most $\binom{4}{2} = 6$ pairs among $\{x_1, x_2, x_3, x_4\}$ can succeed. If instead $x_1 + x_5 \le 1/3$, then $x_2 \le 1/4$ (otherwise $x_2 + x_3 + x_4 + x_5 > 1$), which forces $x_3 + x_4 = 1 - x_1 - x_2 - x_5 \ge 2/3 - x_2 > 1/3$. Hence at least four of the $\binom{5}{2} = 10$ pairs fail, and $N_2(G) \le 6$.
\end{proof}

By Lemma~\ref{p2:lem:five-prime-pairs}, the residual weight $1 - N_2(G)/6$ is non-negative on the $5$-prime layer. Applying the reverse upper sieve to $1 - N_2(G)/6$ on $j = 5$ (and to $1$ on odd $j \ge 7$) reduces the reverse-sift deduction by $(2/\tau) A_w / 6$, where
\[
A_w = \int_2^{w/3} b_2(t) b_3(w - t)\,\frac{w\,dt}{t(w - t)}.
\]
To pay back $N_2(G)/6$, we upper-sift all prime-source rough targets $G(P)$ divisible by an unordered prime pair $pq$ of combined relative degree $d = t/w \in (2/w, 1/3]$ (with $p^-(G) > n/w$, allowing all parities and multiplicities into the upper bound) at remaining unsigned level $(\tau - d)n$, which corresponds to sieve parameter $v - t$. Since the unordered pair density at combined degree $d$ is $\frac{1}{2}\int_\beta^{d-\beta} (x(d-x))^{-1}\,dx = b_2(t)/d$, this repayment is at most $(B_w/6 + o(1))\Xh_h$, where
\[
B_w = 2w \int_2^{w/3} \frac{b_2(t)}{t}\,U_0(v - t)\,dt.
\]
Combining these bounds yields, up to $o(1)$ in units of $\Xh_h$, the natural-scale lower bounds
\begin{equation}\label{p2:eq:L-odd-even}
L_{\mathrm{odd}} = L - \frac{2}{\tau}\sum_{\substack{j \ge 5 \\ j\text{ odd}}} b_j(w) + \frac{2 A_w / \tau - B_w}{6}, \qquad
L_{\mathrm{even}} = L - \frac{2}{\tau}\sum_{\substack{j \ge 6 \\ j\text{ even}}} b_j(w)
\end{equation}
for the counts of $P \in \Pset_n$ with $\mu^2(G(P)) = 1$, $p^-(G(P)) > n/w$, and $\Omega(G(P)) \in \{1, 3\}$ or $\{2, 4\}$, respectively.

\begin{proof}[Proof of Theorem~\ref{thm:goldbach-f3}(a)]
Choose the rational parameters
\[
a = \frac{2000}{12667} < \frac{3}{19}, \qquad \theta = \frac{8333}{50000} < \frac{1}{6}, \qquad \tau = \frac{2999}{6000} < \frac{1}{2},
\]
each enjoying a strict linear margin inside Theorem~\ref{p2:thm:signed-level}(b) and the unsigned half-degree progression range. To enclose~\eqref{p2:eq:Ca-def}, \eqref{p2:eq:L-lower}, and~\eqref{p2:eq:L-odd-even} rigorously, observe from~\eqref{p2:eq:bj-def} that for $u \ge j$, the functions $g_j(u) = b_j(u)/u$ satisfy $(u g_j)' = g_{j-1}(u - 1)$ (with right-hand side $0$ for $j = 1$). Expanding in Taylor series around grid points inside the support yields the exact recurrence $a_{j,k} = (a_{j-1, k-1}(u - 1) - k a_{j, k-1})/(ku)$. Induction gives $0 \le g_j(u) \le 1$ and $|a_{j,k}| \le 1$ for all $j, k \ge 1$. On subintervals of step size $s \le 1/8$, degree-$25$ Taylor polynomials enclose $g_j$ with remainder at most $s^{26}/(1 - s)$, and products of two such functions have $k$-th Taylor coefficient at most $k + 1$, giving integral remainders at most $s^{27}/(1 - s)$. Evaluating the recurrence and integrals in exact rational directed-rounding arithmetic (outwardly rounded at every step) produces the certified enclosures summarized in Table~\ref{p2:tab:enclosures}.

\begin{table}[ht]
\centering
\footnotesize
\caption{Certified rational Buchstab--Taylor enclosures for~\eqref{p2:eq:Ca-def}, \eqref{p2:eq:L-lower}, and~\eqref{p2:eq:L-odd-even} at $a = 2000/12667$, $\theta = 8333/50000$, $\tau = 2999/6000$ (in units of $\Xh_h$). Here ``Odd tail'' is the unrefined odd-tail upper bound before adding the five-prime pair-counting credit $(2A_w/\tau - B_w)/6$ from~\eqref{p2:eq:L-odd-even}.}\label{p2:tab:enclosures}
\begin{tabular}{@{}lccccc@{}}
\toprule
Parameters & $C$ (upper) & $L$ (lower) & Odd tail (upper) & $L_{\mathrm{odd}}$ (lower) & $L_{\mathrm{even}}$ (lower) \\
\midrule
$w = 17$, edge-marked & $0.204116458$ & $2.430623981$ & $2.751892696$ & $0.016868962$ & $1.813371903$ \\
$w = 19$, basic weight & $0.216989271$ & $3.330798720$ & $3.692674284$ & $0.157783265$ & $2.389946656$ \\
\bottomrule
\end{tabular}
\end{table}

From the first row of Table~\ref{p2:tab:enclosures}, for $w = 17$ we obtain strictly more than $0.0168\,\Xh_h$ primes $P \in \Pset_n$ with $\mu^2(G(P)) = 1$, $p^-(G(P)) > n/17$, and $\Omega(G(P)) \in \{1, 3\}$, and strictly more than $1.813\,\Xh_h$ primes with $\mu^2(G(P)) = 1$, $p^-(G(P)) > n/17$, and $\Omega(G(P)) \in \{2, 4\}$. From the second row, relaxing the roughness threshold to $p^-(G(P)) > n/19$ (even without edge-marking) raises the certified lower bounds to $0.157\,\Xh_h$ and $2.389\,\Xh_h$, respectively. Since the unsigned upper sieve bounds the total count of $n/w$-rough targets $G(P)$ by $(w e^{-\gamma} F(w\tau) + o(1))\Xh_h$, both classes occupy a strictly positive proportion of all $n/17$-rough targets. This proves Theorem~\ref{thm:goldbach-f3}(a).
\end{proof}

\begin{remark}\label{p2:rem:parity-vs-13}
Applying Branch~VI+ of Proposition~\ref{p2:prop:branches-v-vi} to target-marked composite shells $X_1 \in (1/6, 1/5)$ on top of the half-degree weight~\eqref{p2:eq:q-delta} also yields an elementary parity-bias upper bound strictly below $1/8$ (specifically $\le 0.123568$) for both $|\E_{P \in \Pset_n} \lambdaL(G(P))|$ and $|\sum_{P \in \Pset_n} \mu(G(P))| / \sum_{P \in \Pset_n} \mu^2(G(P))$. That parity bound is superseded once determinant-moment amplification is applied over odd-characteristic polynomial rings, which yields $O_\varepsilon(n^{-1/2+\varepsilon})$ cancellation (established in a separate companion preprint). Conversely, however, full parity cancellation $\sum_{P \in \Pset_n} \mu(G(P)) = o(\pi_3(n))$ does not by itself imply Theorem~\ref{thm:goldbach-f3}(a): the $\{1, 3\}$ and $\{2, 4\}$ representations live on the $n/17$-rough target subset of relative density $\asymp 1/n$, which requires the target-side signed linear sieve of Theorem~\ref{p2:thm:signed-level}(b) rather than unweighted parity cancellation alone.
\end{remark}

\section{Two-sided Goldbach cofactor projection, near-critical deletion, and the Hayes obstruction}\label{p2:sec:cofactor-hayes}

We now turn to the exact binary Goldbach correlation $\E_{F \in \M_n}[\Lambda(F)\Lambda(G(F))]$ over $\F_3[T]$ and prove parts~(b) and~(c) of Theorem~\ref{thm:goldbach-f3}. Set
\[
T_0 = \lfloor n^{1/6} \rfloor, \qquad K = \lfloor n/2 \rfloor - 2T_0, \qquad W = K + T_0, \qquad Y = \lfloor \sqrt{T_0} \rfloor,
\]
and define the truncated M\"obius sum $\Psi_{T_0}(N) = \sum_{D \mid N,\ d_D \le T_0} \mu(D)$, together with the short-divisor approximation and cofactor remainder on $\M_n$:
\begin{equation}\label{p2:eq:M-U-def}
M(N) = \Psi_{T_0}(N)\!\left(n - \sum_{\substack{A \mid N \\ d_A \le K}} \Lambda(A)\right), \qquad U(N) = M(N) - \Lambda(N) \qquad (N \in \M_n).
\end{equation}

\subsection{Exact two-sided Goldbach cofactor projection}\label{p2:subsec:cofactor-projection}

For $N \in \M_n$, the parenthetical factor in~\eqref{p2:eq:M-U-def} equals $\sum_{p^j \mid N,\, j d_p > K} d_p$. If a prime power $p^j$ with $j \ge 2$ satisfies $j d_p > K$, then $p^{\lfloor j/2 \rfloor}$ has degree $> K/3$, and the proportion of $N \in \M_n$ divisible by such a square is $O(3^{-K/3})$. Excluding this negligible prime-power set (and proper prime powers of degree $n$ in $\Lambda(N)$), every surviving prime factor $p$ has $d_p > K > T_0$, so $\Psi_{T_0}(N/p) = \Psi_{T_0}(N)$. Moreover, $\Psi_{T_0}(R) = 0$ for $1 \le d_R \le T_0$, while the term $R = 1$ cancels $\Lambda(N)$. Hence, outside an exceptional set of proportion $O(3^{-K/3})$,
\begin{equation}\label{p2:eq:U-cofactor}
U(N) = \sum_{\substack{pR = N \\ d_p > K,\ d_R > T_0}} d_p \Psi_{T_0}(R).
\end{equation}
For degrees $K < u, v < n - T_0$, recall the signed two-sided large-prime block
\[
C_{u,v} = \frac{uv}{3^n} \sum_{\substack{p \in \Pset_u,\ q \in \Pset_v,\ R \in \M_{n-u},\ S \in \M_{n-v} \\ qS = \lambda_0 pR + h,\ (pR, h) = 1}} \Psi_{T_0}(R)\Psi_{T_0}(S),
\]
and let $\widetilde{C}_{u,v}$ denote the same sum further restricted to $pR$ and $qS$ squarefree with $p^-(pR) > Y$ and $p^-(qS) > Y$.

\begin{proposition}\label{p2:prop:cofactor-projection}
There exists an absolute constant $c > 0$ such that uniformly over all admissible $(\lambda_0, h)$,
\begin{equation}\label{p2:eq:UU-projection}
\E_{F \in \M_n}\bigl[\Lambda(F)\Lambda(G(F))\bigr] = \Sf(h) + \E_{F \in \M_n}\bigl[U(F) U(G(F))\bigr] + O(3^{-cT_0}),
\end{equation}
and furthermore
\begin{equation}\label{p2:eq:Ctilde-projection}
\E_{F \in \M_n}\bigl[\Lambda(F)\Lambda(G(F))\bigr] = \Sf(h) + \sum_{K < u, v < n - T_0} \widetilde{C}_{u,v} + o(1).
\end{equation}
\end{proposition}

\begin{proof}
We first establish an analytic Euler tail bound. Set $r_0 = 3^{1/8}$. For any monic $J$ of degree $O(n)$, splitting at $\lfloor \log_3 n \rfloor$ and using $\pi_3(i) \le 3^i/i$ for small degrees gives
\begin{equation}\label{p2:eq:euler-margin}
\prod_{p \mid J} \bigl(1 - (r_0/3)^{d_p}\bigr)^{-O(1)} \le \exp\bigl(O(n^{1/8})\bigr).
\end{equation}
For $H_J(z) = \prod_{p \nmid J}(1 - z^{d_p}/\varphi(p)) = (1 - z) A_J(z)$, the product $A_J(z)$ converges absolutely on $|z| \le r_0$ with the same $\exp(O(n^{1/8}))$ bound and satisfies $A_J(1) = \Sf(J)$ and $-H_J'(1) = \Sf(J)$ (replacing $\varphi(p)$ by $|p|$ on any subset of primes dividing $J$ preserves the bound). Because $n^{1/8} = o(T_0)$, all partial-sum and derivative tails of $H_J$ truncated at degree $\ge T_0/2$ are $O(3^{-cT_0})$ for an absolute constant $c > 0$.

For every $A \mid N$ with $d_A < n$, M\"obius inversion gives $\sum_{e \mid N,\, A \mid e,\, d_e < n-T_0} \mu(N/e) = -\Psi_{T_0}(N/A)$. On the prime source $P \in \Pset_n$, the event $N \mid G(P)$ for $d_N \le W$ occurs with probability $\mathbf{1}_{(N,h)=1}/\varphi(N) + O(n^{O(1)} 3^{-n/2})$ by the Weil RH for primes in arithmetic progressions. Expanding $M(G(P))$ over $A, D$ with $d_A \le K$ and $d_D \le T_0$ (so $d_{AD} \le W = \lfloor n/2 \rfloor - T_0$), the error sums to $O(n^{O(1)} 3^{W - n/2}) = O(3^{-cT_0})$. The main term evaluates via $H_h(z)$ and~\eqref{p2:eq:euler-margin} to $-H_h'(1) + O(3^{-cT_0}) = \Sf(h) + O(3^{-cT_0})$. Since $\pi_3(n) = 3^n/n + O(3^{n/2})$ and higher prime powers contribute $O(n 3^{-n/2})$, we obtain
\begin{equation}\label{p2:eq:Lambda-M}
\E_{F \in \M_n}\bigl[\Lambda(F) M(G(F))\bigr] = \Sf(h) + O(3^{-cT_0}).
\end{equation}

Next, we prove short-modulus orthogonality for $U$: for every monic modulus $m$ with $d_m \le \lfloor n/2 \rfloor - T_0/2$ and every residue class $a \bmod m$ with $d_{(a, m)} \le T_0/2$,
\begin{equation}\label{p2:eq:U-orthog}
\bigl|\E_{N \in \M_n}\bigl[\mathbf{1}_{N \equiv a \bmod m} U(N)\bigr]\bigr| \ll |m|^{-1} 3^{-cT_0} + n^{O(1)} 3^{-n/2}.
\end{equation}
Indeed, since $d_m + T_0 + K \le n$, CRT counting on $\M_n$ is exact for $N \equiv a \bmod m$, $D \mid N$, and $A \mid N$. Writing $D = B D_0$ with $B \mid \rad((a,m))$ and $(D_0, m) = 1$, the condition $B \mid N$ is automatic, and given $D_0 \mid N$ the conditional expectation of $n - \sum_{d_A \le K} \Lambda(A)$ equals
\[
C_{m, a} - d_{D_0} + \sum_{p \mid D_0} d_p |p|^{-\lfloor K/d_p \rfloor},
\]
where $|C_{m, a}| \le n$ is independent of $D_0$. The generating series over $D_0$ is $(1 - z)\prod_{p \mid m}(1 - z^{d_p}/|p|)^{-1}$, and the final sum multiplies it by a series that is uniformly bounded on $|z| \le r_0$. Extending the truncation $T_0 - d_B \ge T_0/2$ to the full series yields $|m|/\varphi(m) + O(3^{-cT_0})$ from the derivative term alone, and summing $\mu(B)$ over $B \mid \rad((a, m))$ kills non-unit classes while retaining $2^{\omega((a,m))} = \exp(o(T_0))$. Thus $\E_N[\mathbf{1}_{N \equiv a \bmod m} M(N)] = \mathbf{1}_{(a, m) = 1}/\varphi(m) + O(|m|^{-1} 3^{-cT_0})$, which cancels the $\Lambda(N)$ main term given by Weil RH and proves~\eqref{p2:eq:U-orthog}.

Now expand $M(F) = \sum_{\deg d \le W} \lambda_d \mathbf{1}_{d \mid F}$ with $|\lambda_d| \ll n \tau(d)^2$. For divisors $d$ with $d_{(d, h)} > T_0/4$, the sum $\sum_{g \mid h,\, d_g > T_0/4} |g|^{-1} \le r_0^{-T_0/4} \prod_{p \mid h}(1 - (r_0/3)^{d_p})^{-1} \ll 3^{-cT_0}$ controls their contribution via full-layer divisor moments and Cauchy--Schwarz. For the remaining $d$, the condition $d \mid F$ forces $G(F) \equiv h \pmod d$ with $d_{(d, h)} \le T_0/4$, so~\eqref{p2:eq:U-orthog} yields $\E_F[M(F) U(G(F))] = O(3^{-cT_0})$. Using the exact identity
\[
\Lambda(F)\Lambda(G) = \Lambda(F)M(G) - M(F)U(G) + U(F)U(G)
\]
together with~\eqref{p2:eq:Lambda-M}, we obtain~\eqref{p2:eq:UU-projection}.

Finally, inserting extra short divisors $L_1 \mid F$ and $L_2 \mid G$ of degrees $\le T_0/8$ (at least one nontrivial, say $L_1 \ne 1$) into $\E_F[\Lambda(F)\Lambda(G)] - \E_F[U(F)U(G)]$ produces $\Lambda(F) = 0$ on primes, and expands $M(F)$ into moduli $\lcm(d, L_1, L_2)$ whose common factor with the induced $G$-class has degree at most $d_{(d, h)} + d_{L_1} + d_{L_2} \le T_0/2$ on good $d$. Summing~\eqref{p2:eq:U-orthog} over all such $(L_1, L_2)$ with divisor-power weights still yields $O(3^{-cT_0})$. Applying a two-sided Bonferroni sieve to primes of degree $\le Y = \lfloor \sqrt{T_0} \rfloor$ with adjacent truncation depths $\asymp T_0/(8Y)$ (total degree $\le T_0/8$) leaves an error bounded via Cauchy--Schwarz and divisor moments by $(\sum_{d_p \le Y} |p|^{-1})^j / j! = O_A(n^{-A})$ for every $A > 0$. Once both $F$ and $G(F)$ are $Y$-rough, deleting squareful polynomials and $(FG, h) > 1$ incurs $O(n 3^{-Y}) = o(1)$. Expanding $U(F) U(G(F))$ via~\eqref{p2:eq:U-cofactor} gives~\eqref{p2:eq:Ctilde-projection}.
\end{proof}

\subsection{Exact fractional additive energy and pure one-dimensional deletion}\label{p2:subsec:frac-energy}

We first prove an unconditional deletion of the near-critical band $8\min(u, v) + 7\max(u, v) \le (8 - \eta)n$ using solely one-dimensional exponential sums (zero higher-dimensional tori). For positive integers $a, H$ and a monic irreducible $p \in \Pset_u$ with $u > \max(a, H)$, define the exact rational fractional additive energy and its modular counterpart:
\begin{align*}
\mathcal{N}_{\mathrm{exact}}(a, H)
&= \#\biggl\{A_i \in \M_a,\; y_i \in \V_H \setminus \{0\}\ (1 \le i \le 4) :
\frac{y_1}{A_1} + \frac{y_2}{A_2} = \frac{y_3}{A_3} + \frac{y_4}{A_4}\text{ in }\F_3(T)\biggr\}, \\
E_2^{\mathrm{frac}}(a, H; p)
&= \#\biggl\{A_i \in \M_a,\; y_i \in \V_H \setminus \{0\}\ (1 \le i \le 4) :
\frac{y_1}{A_1} + \frac{y_2}{A_2} \equiv \frac{y_3}{A_3} + \frac{y_4}{A_4} \pmod p\biggr\}.
\end{align*}

\begin{theorem}\label{p2:thm:frac-energy}
For all positive integers $a, H$ and every $u > \max(a, H)$, the following hold:
\begin{enumerate}
\item[(a)] $\mathcal{N}_{\mathrm{exact}}(a, H) \ll 3^{2a + 2H + (H - a)_+ + o(a + H)}$. In particular, when $H \le a$ there is no excess over the diagonal $3^{2a + 2H + o(a + H)}$.
\item[(b)] If $3a + H \le u$, then $E_2^{\mathrm{frac}}(a, H; p) = \mathcal{N}_{\mathrm{exact}}(a, H)$ identically for every $p \in \Pset_u$.
\item[(c)] In general, averaging over $p \in \Pset_u$ gives
\begin{equation}\label{p2:eq:frac-energy-avg}
\begin{split}
\E_{p \in \Pset_u}\bigl[E_2^{\mathrm{frac}}(a, H; p)\bigr]
&\le \mathcal{N}_{\mathrm{exact}}(a, H) + \left\lfloor \frac{3a + H - 1}{u}\right\rfloor \frac{3^{4a + 4H} - \mathcal{N}_{\mathrm{exact}}(a, H)}{\pi_3(u)} \\
&\ll 3^{2a + 2H + (H - a)_+ + o(n)} + 3^{4a + 4H - u + o(n)}.
\end{split}
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
To prove~(a), reduce each fraction $y/A$ ($A \in \M_a$, $y \in \V_H \setminus \{0\}$) by its monic greatest common divisor $c = (A, y)$ of degree $e \in [0, \min(a, H - 1)]$, writing $A = c A'$ and $y = c y'$ with $(A', y') = 1$, $A' \in \M_{a-e}$, and $y' \in \V_{H-e} \setminus \{0\}$. Each reduced fraction $y'/A'$ admits $3^e$ lifts. Splitting the representation function $S(r) = \sum_{e_1, e_2} S_{e_1, e_2}(r)$ over $r \in \F_3(T)$ by Cauchy--Schwarz gives
\[
\mathcal{N}_{\mathrm{exact}}(a, H) = \sum_{r \in \F_3(T)} S(r)^2 \le n^2 \sum_{e_1, e_2} 3^{2e_1 + 2e_2} \sum_{r \in \F_3(T)} \widetilde{S}_{e_1, e_2}(r)^2,
\]
where $\widetilde{S}_{e_1, e_2}(r)$ counts reduced pairs $y_1'/A_1' + y_2'/A_2' = r$ with $a_i = a - e_i$ and $h_i = H - e_i$ (so $a_1 - h_1 = a_2 - h_2 = a - H$). For $r = 0$, coprimality forces $A_1' = A_2'$ and $y_1' = -y_2'$ (only when $a_1 = a_2$), giving $3^{a_1 + h_1}$ pairs and contributing $3^{2a_1 + 2h_1 + 4e_1} = 3^{2a + 2H}$.

For $r = N/D \ne 0$ in lowest terms ($D$ monic, $(N, D) = 1$), set $g = (A_1', A_2')$, $A_1' = g U_1$, and $A_2' = g U_2$ with $(U_1, U_2) = 1$ and $u_i = d_{U_i}$. Since $(y_1', U_1) = (y_2', U_2) = (U_1, U_2) = 1$, the numerator $y_1' U_2 + y_2' U_1$ is coprime to $U_1 U_2$, so cancellation occurs purely inside $g$: we have $g = g_0 m_0$ with $D = g_0 U_1 U_2$ and $y_1' U_2 + y_2' U_1 = N m_0$. Counting degrees gives $d_m = d_{m_0} = a_1 + u_2 - d_D = a_2 + u_1 - d_D$, whence $u_1 - u_2 = a_1 - a_2 = h_1 - h_2$. Fixing the degree tuple $(u_1, u_2, d_D, d_m)$ ($O(n^4)$ choices), we bound both the maximum and the sum of $\widetilde{S}(N/D)$: given $(N, D)$, the coprime divisors $U_1, U_2 \mid D$ have $3^{o(a+H)}$ choices, $g_0 = D/(U_1 U_2)$ is determined, $m_0 \in \M_{d_m}$ has $3^{d_m}$ choices, and $y_1' U_2 \equiv N m_0 \pmod{U_1}$ determines $y_1' \bmod U_1$, leaving at most $3^{(h_1 - u_1)_+}$ pairs $(y_1', y_2')$; hence $\max \widetilde{S}(N/D) \le 3^{d_m + (h_1 - u_1)_+ + o(a+H)}$. Conversely, choosing $(U_1, U_2, g_0, y_1', y_2')$ freely ($3^{d_D + h_1 + h_2}$ choices), the nonzero numerator $y_1' U_2 + y_2' U_1$ has at most $3^{o(a+H)}$ divisors $m_0$, so $\sum_{N, D \ne 0} \widetilde{S}(N/D) \le 3^{d_D + h_1 + h_2 + o(a+H)}$. Multiplying the two bounds and substituting $d_D + d_m = a_1 + u_2$ gives
\[
\sum_{N, D \ne 0} \widetilde{S}(N/D)^2 \le 3^{a_1 + u_2 + h_1 + h_2 + (h_1 - u_1)_+ + o(a + H)}.
\]
If $u_1 \ge h_1$, then $u_2 \le a_2$ bounds the exponent by $a_1 + a_2 + h_1 + h_2$; if $u_1 < h_1$, then $u_2 - u_1 = h_2 - h_1$ gives $a_1 + h_1 + 2h_2 = (a_1 + a_2 + h_1 + h_2) + (H - a)$. Multiplying back by $3^{2e_1 + 2e_2}$ cancels $e_1$ and $e_2$ identically, proving~(a).

For~(b) and~(c), clearing denominators shows that the congruence modulo $p$ is equivalent to $p \mid \Delta(A, y)$, where
\[
\Delta(A, y) = (y_1 A_2 + y_2 A_1) A_3 A_4 - (y_3 A_4 + y_4 A_3) A_1 A_2
\]
has degree at most $3a + H - 1$. If $3a + H \le u$, then $\deg \Delta < u = d_p$, so $p \mid \Delta \iff \Delta = 0$, proving~(b). In general, each of the $\mathcal{N}_{\mathrm{exact}}(a, H)$ tuples with $\Delta = 0$ is divisible by all $\pi_3(u)$ primes $p \in \Pset_u$, whereas each nonzero $\Delta$ is divisible by at most $\lfloor (3a + H - 1)/u \rfloor$ primes of degree $u$. Interchanging summation gives~\eqref{p2:eq:frac-energy-avg}.
\end{proof}

To combine Theorem~\ref{p2:thm:frac-energy} with one-dimensional Kloosterman sums without incurring the factor-$2$ Type~I loss of a two-factor Vaughan decomposition, we use the polynomial Heath-Brown identity.

\begin{lemma}\label{p2:lem:heath-brown}
In the monic convolution algebra on $\F_3[T]$, let $L(N) = \deg N = (1_+ * \Lambda)(N)$. For any positive integers $v, k, Z$ satisfying $k(Z + 1) > v$, every $q \in \M_v$ satisfies
\begin{equation}\label{p2:eq:heath-brown}
\Lambda(q) = \sum_{j = 1}^k (-1)^{j - 1} \binom{k}{j} \bigl(\mu_{\le Z}^{*j} * 1_+^{*(j-1)} * L\bigr)(q).
\end{equation}
\end{lemma}

\begin{proof}
Since $\delta_1 - \mu_{\le Z} * 1_+$ vanishes on all monic polynomials of degree $\le Z$, its $k$-fold convolution is supported on degrees $\ge k(Z + 1) > v$. Hence $(\delta_1 - \mu_{\le Z} * 1_+)^{*k} * \Lambda$ vanishes identically on $\M_v$; expanding the binomial power and substituting $1_+ * \Lambda = L$ yields~\eqref{p2:eq:heath-brown}.
\end{proof}

\begin{theorem}\label{p2:thm:pure-1d-deletion}
Fix $\eta > 0$. There exist constants $\eta_0 = \eta/10^4$ and $c_\eta > 0$ such that for every admissible $(\lambda_0, h)$, every pair of degrees $(u, v)$ satisfying
\begin{equation}\label{p2:eq:8u7v-region}
K < u, v < n - T_0, \qquad 8\min(u, v) + 7\max(u, v) \le (8 - \eta)n,
\end{equation}
and all monic $D, E$ with $d_D + d_E \le \eta_0 n$ and $(D, E) = (DE, h) = 1$, we have
\begin{equation}\label{p2:eq:8u7v-asymp}
\frac{uv}{3^n} \sum_{\substack{p \in \Pset_u,\ q \in \Pset_v,\ R \in \M_{n-u},\ S \in \M_{n-v} \\ qS = \lambda_0 pR + h,\ D \mid R,\ E \mid S,\ (pR, h) = 1}} 1
= \frac{\varphi(h)}{|h|\,|DE|} + O_\eta(3^{-c_\eta n}).
\end{equation}
Consequently, using only one-dimensional exponential sums, we have $C_{u,v} \ll_\eta 3^{-cT_0}$ and $\widetilde{C}_{u,v} = O_{\eta, A}(n^{-A})$ for every $A > 0$ throughout the region~\eqref{p2:eq:8u7v-region}, reaching $u = v < 8n/15$ (sum $u + v < 16n/15$) on the symmetric diagonal and $v < 4n/7$ near $u = n/2$.
\end{theorem}

\begin{proof}
By symmetry (applying the inverse bijection $(\lambda_0^{-1}, -\lambda_0^{-1} h)$ if necessary), we may assume $u \le v$. Set $\delta = \eta/100$, $d = d_D$, $e = d_E$, and $H_0 = u + v - n$. Writing $S = EX$, we detect $(pR, h) = 1$ (equivalently $(X, h) = 1$, since $p \nmid h$, $q \nmid h$, and $(E, h) = 1$) via $\sum_{B \mid (h, X)} \mu(B)$. The tail $b_0 = d_B > \eta_0 n$ implies $B \mid R$ and is bounded directly in the $R$-layer by $O(3^{-\eta_0 n + o(n)})$ (as each $R$ determines at most $n/v$ primes $q$ and $h$ has $3^{o(n)}$ divisors). Fix now $B \mid h$ with $b_0 \le \eta_0 n$, and write $X = B Z$ with $Z \in \M_z$, $z = n - v - e - b_0$. Put $M = pD$ ($m = u + d$) and $H = (m - z)_+ = (H_0 + d + e + b_0)_+$. The equation $q E B Z = \lambda_0 p R + h$ is equivalent to $q E B Z \equiv h \pmod{pD}$, whose count over $Z \in \M_z$ expands by additive orthogonality on $R/(pD)$ as
\begin{equation}\label{p2:eq:poisson-Z}
\# Z = 3^{z - m} \sum_{y \in \V_H} \psi_{pD}\!\left(y\left(\frac{h}{qEB} - T^z\right)\right),
\end{equation}
where $\psi_M(x) = \mathbf{e}([x]_M)$. The zero frequency $y = 0$ yields the exact main term $\varphi(h)/(|h|\,|DE|)$ after summing over $q \in \Pset_v$ and $B \mid h$.

If $H = 0$, there are no nonzero frequencies and~\eqref{p2:eq:8u7v-asymp} follows at once. Assume therefore $H > 0$, and replace $\mathbf{1}_{q \in \Pset_v}$ by $v^{-1} \Lambda(q)$. Deleting $q = p$, $q \mid h$, and proper prime powers $q = r^k$ ($k \ge 2$, at most $O(3^{v/2})$ elements, each contributing at most $1 + 3^{z - m}$ solutions $Z$) incurs relative error $O(3^{-v/2} + 3^{u + v/2 - n + \eta_0 n})$; since $u + v/2 < (8u + 7v)/8 \le (1 - \eta/8)n$, this error is exponentially small.

Define
\[
a_{\min} = 3u + v - 2n + 3\delta n, \qquad a_{\max} = 4n - 4u - 3v - 3\delta n, \qquad \Delta_I = n - \frac{3}{2}u - 3\delta n.
\]
From~\eqref{p2:eq:8u7v-region} and $K < u \le v$, direct linear algebra verifies six strict inequalities: $a_{\min} \ge 2\delta n > 0$, $a_{\min} - H \ge 2\delta n > 0$, $a_{\min} - (v - u) \ge 2\delta n > 0$ (so $a > a_{\min}$ forces $b' = v - a < u$), $2a_{\max} - v \ge 0.94\eta n > 0$, $a_{\max} - 2a_{\min} \ge 0.91\eta n > 0$, and $\Delta_I - a_{\min} > n/16 > 0$. Applying Lemma~\ref{p2:lem:heath-brown} with $Z = \lfloor a_{\min} \rfloor$ and $k = \lfloor v/(Z + 1) \rfloor + 1 = O_\eta(1)$ decomposes $\Lambda(q)$ into $n^{O_\eta(1)}$ fixed-degree convolutions in which every $\mu_{\le Z}$-factor has degree at most $a_{\min}$.

In any degree configuration that either contains a smooth factor of degree in $(a_{\min}, a_{\max})$ or has small-factor degree sum exceeding $a_{\min}$ (in which case a greedy grouping lands in $(a_{\min}, 2a_{\min}] \subset (a_{\min}, a_{\max})$), we obtain a Type~II factorization $q = A B'$ with $a = d_A \in (a_{\min}, a_{\max})$, $b' = v - a < u$, and $|\alpha(A)|, |\beta(B')| \le 3^{o(n)}$. For $0 \ne y \in \V_H$, CRT splits the phase in~\eqref{p2:eq:poisson-Z} (as $d < u$ forces $(p, D) = 1$) into
\[
\psi_{pD}\!\left(y\left(\frac{h}{A B' E B} - T^z\right)\right)
= \psi_p\!\left(\frac{h}{B' E B D}\cdot \frac{y}{A} - \frac{y T^z}{D}\right) \psi_D\!\left(y\left(\frac{h}{A B' E B p} - \frac{T^z}{p}\right)\right).
\]
Fixing residue classes $(A_0, B_0') \bmod D$ (at most $3^{2d}$ pairs) and partitioning $p \in \Pset_u$ by $p \equiv p_0 \pmod D$, the second factor depends only on $y$. Because $b' < u$, the map $B' \mapsto h/(B' E B D) \bmod p$ is strictly injective on $\M_{b'}$. Applying fourth-power H\"older in $B'$, extending the resulting fourth moment to all of $R/p$, averaging over $p \in \Pset_u$, and invoking Theorem~\ref{p2:thm:frac-energy}(c) (with $(H - a)_+ = 0$, since $a > a_{\min} > H$) gives
\[
\left(\E_{p \in \Pset_u} |\Sigma(p)|\right)^4 \ll 3^{3b' + u + o(n)}\bigl(3^{2a + 2H} + 3^{4a + 4H - u}\bigr).
\]
Relative to the main-term scale $3^{4v}$, the two exponents are $(3u + v - 2n - a) + O(\eta_0 n) \le -2\delta n$ and $(a + 4u + 3v - 4n) + O(\eta_0 n) \le -2\delta n$. Taking fourth roots and multiplying back by $3^{2d} \le 3^{2\eta_0 n}$ gives relative error $O_\eta(3^{-\delta n / 3})$.

In every remaining configuration of~\eqref{p2:eq:heath-brown}, no factor has degree in $(a_{\min}, a_{\max})$ and the small factors have total degree $a \le a_{\min} < \Delta_I$. Because $2a_{\max} > v$, there is necessarily a unique smooth factor $B' \in \M_{v-a}$ (Type~I). For each fixed $p \in \Pset_u$, $A \in \M_a$ coprime to $pD$, and residue class $B' \equiv B_0' \pmod D$ (which fixes $Z \equiv Z_0 \pmod D$), the congruence $B' Z \equiv h(AEB)^{-1} \pmod{pD}$ reduces modulo $p$ to a product of two monic affine boxes. If $v - a - d \ge u$, the error vanishes identically; otherwise, completing both boxes (each with normalized Fourier $\ell^1$-norm equal to $1$) and applying the one-dimensional Weil Kloosterman bound $2 \cdot 3^{u/2}$~\cite{Weil1948} gives error at most $2 \cdot 3^{u/2 + d}$ after summing over $B_0' \bmod D$. Relative to the main term $3^{n - a - u - d - e - b_0}$, the net exponent is $\frac{3}{2}u + a + 2d + e + b_0 - n \le -2\delta n$.

Combining all configurations proves~\eqref{p2:eq:8u7v-asymp}. Expanding $\Psi_{T_0}(R)\Psi_{T_0}(S)$ via~\eqref{p2:eq:8u7v-asymp} gives, for each fixed $E$ coprime to $h$, a $D$-sum
\[
\sum_{\substack{d_D \le T_0 \\ (D, hE) = 1}} \frac{\mu(D)}{|D|} = [z^{T_0}] \prod_{p \mid hE} (1 - z^{d_p}/|p|)^{-1} \ll 3^{-cT_0}
\]
by~\eqref{p2:eq:euler-margin}, whence $C_{u,v} \ll_\eta 3^{-cT_0}$. Incorporating the Bonferroni $Y$-roughness divisors $(L_1, L_2)$ of degrees $\le T_0/8$ into $(\lcm(D, L_1), \lcm(E, L_2))$ (total degree $O(T_0) \ll \eta_0 n$) and removing squareful layers exactly as in Proposition~\ref{p2:prop:cofactor-projection} yields $\widetilde{C}_{u,v} = O_{\eta, A}(n^{-A})$.
\end{proof}

\subsection{Near-critical deletion via cubic scaling, six-corner traces, and eight-variable torus sums}\label{p2:subsec:torus-deletion}

To extend the deleted region beyond~\eqref{p2:eq:8u7v-region} to the full near-critical band of Theorem~\ref{thm:goldbach-f3}(b), we reverse roles to average over the \emph{larger} prime modulus $P \in \Pset_v$, apply polynomial reciprocity, and estimate six-corner traces of composite Kloosterman matrices via cubic scaling and eight-variable non-degenerate torus sums of Adolphson--Sperber~\cite{AdolphsonSperber1989} and Denef--Loeser~\cite{DenefLoeser1991}. For $\eta \in (0, 1/10)$ and sorted degrees $K < u \le v < n - T_0$, define the region
\begin{equation}\label{p2:eq:D-eta-plus}
\mathcal{D}_\eta^+ : \qquad 2u + 5v \le (4 - \eta)n, \qquad
\min\bigl(19u + 16v - 19n,\ 11u + 4v - 8n\bigr) \le -\eta n,
\end{equation}
extended symmetrically to $v < u$. Notice that for any fixed $\delta > 0$ and sufficiently small $\eta > 0$, $\mathcal{D}_\eta^+$ covers the entire band $u + v \le (38/35 - \delta)n$ (since $19u + 16v \le \frac{35}{2}(u + v)$ and $2u + 5v \le 5(u + v) - 3K$), reaches $u = v < 19n/35$ on the symmetric diagonal, reaches $v < 3n/5$ near $u = n/2$, and strictly contains the pure one-dimensional region~\eqref{p2:eq:8u7v-region}.

We first record the two local geometric ingredients over a finite field $\F_Q$ of characteristic $3$ with nontrivial additive character $\psi$. Define the normalized Kloosterman sum
\[
K(c, k) = Q^{-1/2} \sum_{w \in \F_Q^\times} \psi(c/w + kw),
\]
which is real-valued (by $w \mapsto -w$).

\begin{lemma}\label{p2:lem:four-corner}
Let $c_{11}, c_{12}, c_{21}, c_{22} \in \F_Q^\times$ be pairwise distinct elements satisfying $c_{11} + c_{22} = c_{12} + c_{21}$. Then for every $\alpha \in \F_Q$,
\begin{equation}\label{p2:eq:four-corner}
\left|\sum_{k \in \F_Q} \psi(\alpha k) \prod_{i, j = 1}^2 K(c_{ij}, k)\right| \ll Q^{1/2}.
\end{equation}
If instead there is a coincidence among the $c_{ij}$ or $r$ of them vanish, the left-hand side is $O(Q \cdot Q^{\mathbf{1}_{r=4}})$.
\end{lemma}

\begin{proof}
The degenerate estimate follows immediately from Weil's bound for $k \ne 0$ and $|K(c, 0)| \le Q^{1/2}\mathbf{1}_{c=0} + Q^{-1/2}$ at $k = 0$. In the non-degenerate case, $k = 0$ contributes $Q^{-2}$. For $k \ne 0$, substitute $z_i = k w_i$ ($i = 1, \dots, 4$) to express the unnormalized sum as a five-variable torus sum with Laurent phase $\sum_{i=1}^4 (z_i + k c_i / z_i) + \alpha k$. Its Newton polyhedron $\Delta$ (the convex hull of the exponents and the origin) has dimension $5$. On any face of $\Delta$ not containing the origin, normalize its supporting linear functional to have maximum $1$. A torus critical point requires every variable appearing on the face to appear at least twice, so at least one pair $(z_i, k c_i/z_i)$ must lie on the face, forcing weights $w_i = 1$ and $w_k = 2$. This excludes $\alpha \ne 0$ (whose monomial $\alpha k$ would have weight $2 > 1$). When $\alpha = 0$, every pair must lie on the face, and the critical equations read $z_i^2 = k c_i$ and $\sum_{i=1}^4 z_i = 0$. Grouping $\{z_{11}, z_{22}\}$ against $\{-z_{12}, -z_{21}\}$, the two unordered pairs have equal sums and equal sums of squares (since $c_{11} + c_{22} = c_{12} + c_{21}$); because $2$ is invertible in $\F_3$, they also have equal products and hence coincide as unordered pairs over $\overline{\F}_3$, contradicting the distinctness of the four $c_{ij}$. By the theorem of Adolphson--Sperber~\cite{AdolphsonSperber1989} and Denef--Loeser~\cite{DenefLoeser1991}, the unnormalized sum is $O(Q^{5/2})$, and multiplying by $Q^{-2}$ gives~\eqref{p2:eq:four-corner}.
\end{proof}

\begin{lemma}\label{p2:lem:eight-var-torus}
Label the six edges of the $6$-cycle $(1,1), (2,1), (2,2), (3,2), (3,3), (1,3)$ by $e = (i, j)$ and set $U_e = u_i$, $V_e = v_j$.
\begin{enumerate}
\item[(a)] There exists a fixed nonzero polynomial $\mathscr{D} \in \F_3[u_1, u_2, u_3, v_1, v_2, v_3]$ such that whenever $\mathscr{D}(u, v) \ne 0$, all coordinates are nonzero, the six ratios $u_i/v_j$ are pairwise distinct, and there is no critical configuration over $\overline{\F}_3$ of the form
\begin{equation}\label{p2:eq:six-corner-crit}
[x : y] \in \mathbb{P}^1, \qquad z_e \ne 0, \qquad z_e^2 = x U_e + y V_e, \qquad \sum_{e=1}^6 \frac{U_e}{z_e} = \sum_{e=1}^6 \frac{V_e}{z_e} = 0.
\end{equation}
\item[(b)] Whenever $\mathscr{D}(u, v) \ne 0$ over a finite field $\F_Q$ of characteristic $3$,
\begin{equation}\label{p2:eq:eight-var-bound}
(Q - 1)^{-2} \sum_{x, y \in \F_Q^\times} \prod_{e=1}^6 K(x U_e + y V_e, 1) \ll Q^{-1}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
To prove~(a), consider first solutions of~\eqref{p2:eq:six-corner-crit} with $xy \ne 0$. Scaling $x = 1$ and writing $A_i = u_i$, $B_j = y v_j$, the rank-$5$ linear system $A_i + B_j = z_e^2$ is consistent if and only if the alternating quadratic form $Q_0(z) = \sum_{e=1}^6 (-1)^e z_e^2$ vanishes, in which case $(A, B)$ is determined up to the one-parameter shift $A_i \mapsto A_i + t$, $B_j \mapsto B_j - t$. The two critical sums are equivalent to $H_0(z) = \sum_e z_e = 0$ and $\sum_e A_i/z_e = 0$. On the hyperplane $H_0 = 0$, the quadratic form $Q_0$ has rank $4$ (its radical is spanned by the alternating vector), so $\{H_0 = Q_0 = 0\}$ is an irreducible $4$-dimensional cone. The derivative of $\sum_e A_i/z_e$ with respect to $t$ is $L_0(z) = \sum_e 1/z_e$, which does not vanish identically on this cone: taking the three odd-edge $z_e$ to be the roots of $X^3 + X - 1$ and the three even-edge $z_e$ to be the negatives of the roots of $X^3 + X + 1$ gives $H_0(z) = Q_0(z) = 0$ and $L_0(z) = 2 \ne 0$. Hence $t$ is uniquely determined where $L_0 \ne 0$, while $\{H_0 = Q_0 = L_0 = 0\}$ has dimension at most $3$ (at most $4$ with $t$). Adding the one-dimensional parameter $y$ shows that the bad $(u, v)$ with $xy \ne 0$ have Zariski closure of dimension at most $5$ in $\mathbb{A}^6$.

On the coordinate axis $y = 0$ ($x = 1$), each choice of $(u_1, u_2, u_3)$ determines finitely many tuples $(z_e)$. If $\sum_e z_e = 0$ does not cancel row by row, it imposes a nontrivial algebraic relation among $(u_1, u_2, u_3)$ (base dimension $\le 2$, total dimension $\le 5$). If instead the two roots in each row are opposite, then $\sum_e v_j/z_e = 0$ imposes a nontrivial linear relation on $(v_1, v_2, v_3)$ unless the coefficients vanish identically, which would force the two roots in each column to be opposite as well and hence, by connectivity of the $6$-cycle, force $u_1 = u_2 = u_3$ (again dimension $\le 5$). The axis $x = 0$ is identical. Taking the union of these proper closed subvarieties with the coordinate and ratio-coincidence hyperplanes and eliminating over $\F_3$ yields the desired nonzero polynomial $\mathscr{D}$.

For~(b), pick two distinct directions in $\mathbb{P}^1(\F_Q)$ avoiding the $O(1)$ zeros of $x U_e + y V_e$ and of the $32$-factor signed square-root product $\prod_{\epsilon_1 = 1,\, \epsilon_2, \dots, \epsilon_6 = \pm 1} \sum_e \epsilon_e \sqrt{U_e + s V_e}$ (enlarging the implied constant for bounded $Q$). Applying a $\mathrm{GL}_2(\F_Q)$ change of variables to align the coordinate axes with these two directions yields new coefficients $U_e', V_e'$, while preserving~\eqref{p2:eq:six-corner-crit} and ratio distinctness. Adding and subtracting the old and new coordinate axes changes~\eqref{p2:eq:eight-var-bound} by at most $O(Q^{-1})$, since $K(c, 1)$ is uniformly bounded even at $c = 0$. The remaining unnormalized sum is an $8$-variable torus sum with Laurent phase
\[
\sum_{e = 1}^6 \left(z_e + \frac{x U_e' + y V_e'}{z_e}\right),
\]
whose Newton polyhedron $\Delta$ contains the origin and has dimension $8$. Let $(b, c, a_1, \dots, a_6)$ be the weights of $(x, y, z_1, \dots, z_6)$ under a supporting functional normalized to maximum $1$ on a face $\tau \subset \Delta$ not containing $0$. Then $a_e \le 1$, $b - a_e \le 1$, and $c - a_e \le 1$, so $\max(b, c) \le 2$. If $b \ne c$, only the axis of larger weight appears in the inverse terms; criticality requires pairing in every $z_e$, forcing $\max(b, c) = 2$ and all $a_e = 1$, which is excluded by our choice of basis directions. If $b = c < 2$, no unpaired $z_e$ can appear at a critical point, while each paired inverse term forces $x U_e' + y V_e' = 0$; by ratio distinctness this holds for at most one edge $e$, which is then eliminated by $\partial/\partial x$. If $b = c = 2$, then all $a_e = 1$, the face $\tau$ contains every monomial, and the critical equations are precisely~\eqref{p2:eq:six-corner-crit}, excluded by $\mathscr{D}(u, v) \ne 0$. Hence every face not containing $0$ is non-degenerate over $\overline{\F}_3$, and Adolphson--Sperber~\cite{AdolphsonSperber1989} together with Denef--Loeser~\cite{DenefLoeser1991} bounds the unnormalized sum by $O(Q^4)$. Multiplying by $Q^{-3}(Q - 1)^{-2}$ gives~\eqref{p2:eq:eight-var-bound}.
\end{proof}

We also need the $\F_3$-linear cubic-scaling equidistribution lemma for pairs of units modulo a squarefree modulus $B'$.

\begin{lemma}\label{p2:lem:cubic-scaling}
Let $B' \in \M_c$ be squarefree, let $a, \ell' \ge 1$ be integers, and let $\Phi(\alpha, \beta) \ge 0$ be any function on $(R/B')^\times \times (R/B')^\times$ bounded by $3^{o(n)}$. Then the normalized average over $(A, A', L') \in \M_a \times \M_a \times (\V_{\ell'} \setminus \{0\})$ coprime to $B'$ satisfies
\begin{equation}\label{p2:eq:cubic-scaling}
\begin{split}
3^{-2a - \ell'} \sum_{\substack{A, A' \in \M_a,\ L' \in \V_{\ell'} \setminus \{0\} \\ (A A' L', B') = 1}}
&\Phi\!\left(\frac{A'}{A} \bmod B',\ \frac{L'}{A^3} \bmod B'\right) \\
&\le \E_{\alpha, \beta \in (R/B')^\times}\bigl[\Phi(\alpha, \beta)\bigr] + 3^{-(2a + \ell' - 2c) + o(n)}.
\end{split}
\end{equation}
\end{lemma}

\begin{proof}
For fixed units $\alpha, \beta \in (R/B')^\times$, the congruences $A' \equiv \alpha A \pmod{B'}$ and $L' \equiv \beta A^3 \pmod{B'}$ are $\F_3$-linear in $(A, A', L')$ because $A \mapsto A^3$ is $\F_3$-linear. Ignoring the monic affine shift (which can only make a fiber empty), the solution count in $\M_a \times \M_a \times \V_{\ell'}$ is at most $3^{2a + \ell' - 2c}$ times the size of the left kernel, which consists of pairs $(X, Y) \in \V_{(c - a)_+} \times \V_{(c - \ell')_+}$ satisfying
\[
\alpha X + \operatorname{Fr}^*(\beta Y) \in \V_{(c - a)_+},
\]
where $\operatorname{Fr}^*$ is the adjoint of the cube map under the trace pairing modulo $B'$ (a coordinatewise linear bijection on the CRT decomposition of $R/B'$). The zero vector $(X, Y) = (0, 0)$ yields the main term $\E_{\alpha, \beta}[\Phi(\alpha, \beta)]$. If $a \ge c$, the left kernel is trivial. Otherwise, for a fixed nonzero $(X, Y)$ let $g = d_{(B', X, Y)}$. Under uniform units $(\alpha, \beta)$, at each prime $p \mid B'$ not dividing $(X, Y)$ at least one term is a uniform nonzero linear image, so the sum hits each residue class in the ideal $(B', X, Y)$ with probability at most $3^{-c + g + o(n)}$. Since that ideal intersects $\V_{c - a}$ in $3^{(c - a - g)_+}$ points, when $g \le c - a$ the hit probability is at most $3^{-a + o(n)}$, contributing $3^{2c - 2a - \ell' + o(n)}$ after summing over $(X, Y)$ when $\ell' < c$ (and $3^{c - 2a + o(n)}$ when $\ell' \ge c$, where $Y = 0$). When $g > c - a$, we must have $X = 0$, and there are at most $3^{c - \ell' - g}$ choices of $Y \ne 0$, contributing at most $3^{-\ell' + o(n)} \le 3^{2c - 2a - \ell' + o(n)}$. Averaging against $\Phi \le 3^{o(n)}$ gives~\eqref{p2:eq:cubic-scaling}.
\end{proof}

We can now prove the main near-critical deletion theorem.

\begin{theorem}\label{p2:thm:torus-deletion}
Fix $\eta \in (0, 1/10)$. There exist constants $0 < \rho_\eta < c_\eta$ such that for every admissible $(\lambda_0, h)$, every sorted pair $(u, v) \in \mathcal{D}_\eta^+$, and all monic $D, E$ with $d_D + d_E \le \rho_\eta n$ and $(D, E) = (DE, h) = 1$,
\begin{equation}\label{p2:eq:torus-avg}
\frac{v}{3^v} \sum_{\substack{P \in \Pset_v \\ P \nmid h}}
\left|\frac{u N_P(D, E)}{3^{n - v}} - \frac{\varphi(h)}{|h|\,|DE|}\right| \ll_\eta 3^{-c_\eta n},
\end{equation}
where $N_P(D, E) = \#\{(R, q, S) \in \M_{n-v} \times \Pset_u \times \M_{n-u} : qS = \lambda_0 PR + h,\ D \mid R,\ E \mid S,\ (PR, h) = 1\}$. Consequently, $C_{u,v} \ll_\eta 3^{-cT_0}$ and $\widetilde{C}_{u,v} = O_{\eta, A}(n^{-A})$ for every $A > 0$ on $\mathcal{D}_\eta^+$, so~\eqref{p2:eq:Ctilde-projection} upgrades to
\begin{equation}\label{p2:eq:Ctilde-upgraded}
\E_{F \in \M_n}\bigl[\Lambda(F)\Lambda(G(F))\bigr]
= \Sf(h) + \sum_{\substack{K < u, v < n - T_0 \\ (u, v) \notin \mathcal{D}_\eta^+}} \widetilde{C}_{u,v} + o_\eta(1).
\end{equation}
\end{theorem}

\begin{proof}
Set $d = d_D$, $e = d_E$, and write $S = E B_0 Z$ ($B_0 \mid h$, $b_0 = d_{B_0}$) exactly as in the proof of Theorem~\ref{p2:thm:pure-1d-deletion}, excising the tail $b_0 > \eta_1 n$ (with $\eta_1 = \eta_1(\eta)$ sufficiently small and $\rho_\eta \ll \eta_1$). Let $H_0 = u + v - n$, $H = (H_0 + d + e + b_0)_+$, and $z = n - u - e - b_0$. If $H = 0$, only the zero frequency in~\eqref{p2:eq:poisson-Z} appears and~\eqref{p2:eq:torus-avg} holds immediately. Assume $H > 0$, so $v \le (3/5 + o(1))n$ and $H < u$. We must bound the $P$-average of
\begin{equation}\label{p2:eq:target-sum-P}
\sum_{\substack{q \in \Pset_u,\ q \ne P \\ q \nmid h}} \sum_{0 \ne t \in \V_H} \psi_{PD}\!\left(t\left(\frac{h}{q E B_0} - T^z\right)\right)
\end{equation}
by $O_\eta(3^{u - c_\eta n})$.

Expand $u \mathbf{1}_{q \in \Pset_u}$ via $\Lambda = \mu_{\le a_0} * L + \Lambda_{\le a_0} - \mu_{\le a_0} * 1_+ * \Lambda_{\le a_0} + \mu_{> a_0} * 1_+ * \Lambda_{> a_0}$ with cutoff $a_0 = \lfloor u/2 - v/4 \rfloor \le u/4$. The condition $2u + 5v \le (4 - \eta)n$ ensures $a_0 - H \ge \eta n/4 - (d + e + b_0) - 1$. Deleting prime powers costs $O(n^{O(1)} 3^{H + u/2})$. For Type~I terms with short factor degree $a \le a_0$ and long box $b = u - a$, expanding $(h, \text{long}) = 1$ by M\"obius inversion ($3^{o(n)}$ terms) and applying the one-dimensional Weil Kloosterman bound on each affine box modulo $\lcm(D, C)$ yields $O(3^{a + d + H + v/2 + o(n)})$, which saves at least $\eta n/4 - O(d + e + b_0)$ relative to $3^u$. All remaining terms (including Type~I terms with short product $> a_0$) form Type~II bilinear sums over $q = A B$ with $a = d_A$, $b = d_B$, $a + b = u$, $a_0 < a \le u/2$, and separated divisor-bounded weights.

We combine two complementary Type~II estimates and then refine the second via four-corner and six-corner traces. For the first Type~II estimate, fix $(A, B) \bmod D$ (costing $3^{2d}$), absorb the modulo-$D$ and monic phases into the $(B, t)$-weight, and let $\nu_P(w)$ count pairs $(B, t)$ with $t/B \equiv w \pmod P$. Since $b + H < u \le v$, the congruence $t_1/B_1 \equiv t_2/B_2 \pmod P$ forces $t_1 B_2 = t_2 B_1$ in $R$, giving $\sum_w \nu_P(w)^2 \le 3^{b + H + o(n)}$. Meanwhile, the inverse additive energy $E_a(P)$ of $A \in \M_a$ satisfies $\frac{v}{3^v} \sum_{P \in \Pset_v} E_a(P) \le 3^{2a + o(n)}$: nonzero rational sums $A_1^{-1} + A_2^{-1} - A_3^{-1} - A_4^{-1}$ have numerator degree $\le 3a$ and contribute $3^{4a - v + o(n)} \le 3^{2a + o(n)}$, while identically zero rational sums force every prime in $A_1 A_2 A_3 A_4$ to appear with multiplicity $\ge 2$ (hence of shape $X^2 Y^3$, at most $3^{2a + o(n)}$ tuples). Applying H\"older in $w$ and averaging over $P$ yields a relative saving exponent of at least
\begin{equation}\label{p2:eq:typeII-1}
\frac{a + u - v - 3H}{4} - 2d - o(n).
\end{equation}
Moreover, if we stratify $B$ by the degree $r$ of the product $R_B$ of its prime powers of exponent $\ge 2$ together with its prime factors dividing $E$, the stratum density is at most $3^{-r/2 + O(e) + o(n)}$, which saves the same factor in $\sum_w \nu_P(w)^2$ and $\sum_w \nu_P(w)$ (fixing the restricted $B_2$ first), upgrading the four-fold saving~\eqref{p2:eq:typeII-1} to
\begin{equation}\label{p2:eq:typeII-1-r}
-\delta_0 + \frac{3}{2}r - O(d + e + b_0) - o(n), \qquad \delta_0 = v - u + 3H - a.
\end{equation}

For the second Type~II estimate, set $h' = h/B_0$ and apply partial-fraction reciprocity:
\[
\psi_{PD}\!\left(\frac{t h'}{A B E}\right) = \psi_{ABE}\!\left(-\frac{t h'}{PD}\right) \mathbf{e}\!\left([T^{-1}]\frac{t h'}{PDABE}\right).
\]
Because $d_{t h'} \le v + d + u + e - 1$, the infinite-place phase depends only on the leading coefficients of $t$ and $h'$, and is independent of $(P, A, B)$. Fixing $B$, we apply Cauchy--Schwarz in $P$, enlarge to all $P \in \M_v$ coprime to $BE$, and expand $(A, t)$, $(A', t')$ to modulus $M = E B A A'$ of degree $m = e + u + a$, giving phase $\psi_M(-h' \Delta/(PD))$ with $\Delta = t A' - t' A$. The diagonal $\Delta = 0$ saves $(a - H)/2 - o(n)$. For $\Delta \ne 0$, completing $P \in \M_v$ produces the $3^{-v}$-normalized sum
\begin{equation}\label{p2:eq:reciprocity-completed}
3^{-m/2} \sum_{L \in \V_\ell} \psi_M(-L T^v)\,\mathcal{K}_M(C\Delta, L), \qquad
\mathcal{K}_M(c, L) = |M|^{-1/2} \sum_{w \bmod M}^* \psi_M(c/w + Lw),
\end{equation}
where $C = -h'/D \bmod M$ and $\ell = (m - v)_+$ (with a single frequency when $m \le v$). At every prime power $\pi^k$, factoring out $(\pi^k, c, L)$ and applying Weil's bound for $k = 1$ or Hensel lifting and quadratic Gauss sums for $k \ge 2$ yields $|\mathcal{K}_M(c, L)| \le 2^{\omega(M)} |(M, c)|^{1/2}$. Using $|(AA', \Delta)|^{1/2} \le |(A, A')|\, |(A, t)(A', t')|^{1/2}$ (verified prime by prime) and averaging over $(A, A', B, t, t')$ yields the baseline reciprocity saving
\begin{equation}\label{p2:eq:typeII-2}
\frac{\min(m, 2v - m) - 4H - e}{4} - o(n).
\end{equation}
If $m \le v$, then $m - 4H = u + a - 4H > 0$ since $4H < 2u - v$ and $a > a_0$. Likewise, on the sub-region $11u + 4v \le (8 - \eta)n$, substituting $a \le u/2$ into~\eqref{p2:eq:typeII-2} gives a uniform linear margin. Assume henceforth that $m > v$ (so $\ell = m - v > 0$) and $19u + 16v \le (19 - \eta)n$.

We isolate the $L = 0$ term in~\eqref{p2:eq:reciprocity-completed} (which already gains $\ell - e/2$ over~\eqref{p2:eq:typeII-2}). We first record the four-corner improvement on~\eqref{p2:eq:reciprocity-completed}. Decompose $M$ into the simple primes $A_1, A_2, B_1$ coming from $A, A', B$ (away from $E$) and the remaining prime-power/shared product $J$ of degree $j$, writing $B = B_* B_1$ ($b_1 = d_{B_1}$). Strong-power counting gives $\Pr(j \ge r_1) \le 3^{-r_1/2 + e + o(n)}$ and $\sum_{A, A', B_*} 3^{-2a - d_{B_*}} 3^{j/2} \le 3^{e + o(n)}$. Since $\E_{A, A', B, t, t'}[\mathbf{1}_{\Delta \ne 0}|(M, \Delta)|] \le 3^{e + o(n)}$, the subcase $b_1 < 2H$ gains $(b - 2H)/4 - e - o(n)$ directly. For $b_1 \ge 2H$, expanding $J$ into separated $(t, t')$-characters at cost $3^{j/2}$ and applying Cauchy--Schwarz twice removes $A_1, A_2, J$, leaving the fourth root of the $(L, B_1)$-average of the four-corner trace $\E_{t_1, t_2, t_1', t_2'} \prod_{i, j' = 1}^2 \mathbf{1}_{\Delta_{ij'} \ne 0} \mathcal{K}_{B_1}(C \Delta_{ij'}, L)$. Coincident corners impose a linear relation among $(t_i, t'_{j'})$ and contribute $O(3^{-H + o(n)})$. For distinct corners, completing $L \in \V_\ell \setminus \{0\}$ modulo $B_1$ and applying Lemma~\ref{p2:lem:four-corner} at primes not dividing the discriminant product $D_* = \prod \Delta_{ij'} \prod (\Delta_{ij'} - \Delta_{kl'})$ (and the degenerate bound at $p \mid D_*$) yields $3^{b_1/2 - \min(\ell, b_1) + o(n)} |(B_1, D_*)|^{1/2} |(t_1 - t_2, t_1' - t_2')|$. Taking fourth roots and then the outer Cauchy square root adds $g/8 - O(e) - o(n)$ to~\eqref{p2:eq:typeII-2}, where $g = (\min(H, \ell - b/2, b - 2H))_+$.

On the main scale (setting $d = e = b_0 = 0$ temporarily), the condition $19u + 16v < 19n$ is equivalent to $3v > 19H$. If $\ell - b/2 \le H$ (whether $b \ge 3H$ or $b < 3H$), the four-fold saving of~\eqref{p2:eq:typeII-2} plus $g/8$ decreases in $a$, and substituting $a \le (2v - u + 2H)/3$ gives at least $(8v - 4u - 25H)/6 \ge (4v - 25H)/6 > 0$. If $b - 2H$ is the minimum in $g$ (so $b < 3H$), using $a \le b$ and $u \le 2b$ bounds the four-fold saving below by $2v - 3b - 4H + (b - 2H)/2 \ge 2v - 25H/2 > 0$. Thus, in every box where neither~\eqref{p2:eq:typeII-1-r} nor the four-corner bound already yields a strict saving, we must have $g = H$,
\begin{equation}\label{p2:eq:crit-box}
0 \le \delta_0 \le \frac{13}{2}H - v < \frac{1}{6}H, \qquad r \le \delta_0, \qquad \ell = 3H - \delta_0, \qquad a \ge 3H - \delta_0, \qquad b \ge \ell,
\end{equation}
and hence $b - r > 2H$ and $a - H$ is bounded below linearly in $n$.

In the critical boxes~\eqref{p2:eq:crit-box}, we upgrade to the six-corner trace and cubic scaling. Write $B = R_B W B_1$, where $R_B$ (degree $r$) is the prime-power and $E$-part of $B$, $W$ (degree $w$) consists of the remaining simple primes of $B$ dividing $A A'$, and $B_1$ is squarefree coprime to $C_0 A A'$ with $C_0 = E R_B W$. Let $g_0 = (A, A')$ ($d_0 = d_{g_0}$). If $d_0 > a - H$, Cauchy--Schwarz with $\E[|(M, \Delta)|] \le 3^{e+o(n)}$ saves $(a - H - e)/2 > H/3$; for $d_0 \le a - H$, $\Delta = t A' - t' A$ never vanishes on nonzero $t, t' \in \V_H$. Let $\mathcal{T}$ be the matrix (indexed by $t, t' \in \V_H \setminus \{0\}$) formed by the non-$B_1$ CRT factor of $\mathcal{K}_M(C\Delta, L)$ at modulus $C_0 A A'$. Translating the summation variable by $C_0 A A'/g_0$ shows $\mathcal{T} = 0$ unless $g_0 \mid L$; projecting modulo $C_0 A$ and $C_0 A'$ splits each common residue class modulo $C_0 g_0$ into a rank-$1$ matrix (since $g_0 \mid L$ allows $L$ to be written as a linear combination of $A$ and $A'$), giving $\operatorname{rank} \mathcal{T} \le |C_0 g_0|$. Moreover, the prime-power Kloosterman bound gives $\|\mathcal{T}\|_{\mathrm{HS}} \le 3^{o(n)} |(C_0 A A', L)|^{1/2}$.

Pairing $\mathcal{T}$ with the remaining $B_1$-matrix $\mathcal{K}_{B_1}$ bounds the inner trace by $\sqrt{\operatorname{rank}\mathcal{T}}\|\mathcal{T}\|_{\mathrm{HS}} \|\mathcal{K}_{B_1}\|_{\mathrm{op}}$. Factor $N = (L, B_1)$ ($l = d_N$), $B' = B_1/N$ ($c = b - r - w - l$), and $L = N L'$ ($L' \in \V_{\ell - l} \setminus \{0\}$ coprime to $B'$). Expanding modulo $N$ into separated characters costs $3^{l/2}$, while the density of $N \mid L$ saves $3^{-l}$ (net factor $3^{-l/2}$). Bounding $\|\mathcal{K}_{B'}\|_{\mathrm{op}} \le (\operatorname{tr}((\mathcal{K}_{B'}\mathcal{K}_{B'}^*)^3))^{1/6}$ and applying $(6/5, 6)$-H\"older first in $L'$ (using $\|\mathbf{1}_{g_0 \mid L'}|(C_0 A A', L')|^{1/2}\|_{6/5} \le 3^{-d_0/3 + o(n)}$) and then in $(A, A')$ (using $\|\mathbf{1}_{W \mid AA'} |g_0|^{1/6}\|_{6/5} \le 3^{-5w/6 + o(n)}$ for squarefree $W$) removes all constraints on $A, A'$ other than coprimality to $B'$. Paying $|R_B|^{1/2}$ from the $R_B$-stratum density and matching the choice of $W$ against the degree drop of $B_1$, the external factor is at most $3^{-w/3 - l/2 + O(e) + o(n)}$ times the sixth root of the $(A, A', L', B')$-average of $\operatorname{tr}((\mathcal{K}_{B'} \mathcal{K}_{B'}^*)^3)$.

At each prime $p \mid B'$, the second Kloosterman parameter is a unit and absorbs into the first, yielding entries of the form $K(C_p L'(t A' - t' A)/(A^2 (A')^2), 1)$ where $C_p \ne 0$ depends only on $p$ and fixed outer labels. The two local scaling parameters are $(\beta/\alpha, -\beta/\alpha^2)$ (up to a common fixed unit), which is a bijection on unit pairs $(\alpha, \beta) = (A'/A, L'/A^3) \bmod B'$. Applying Lemma~\ref{p2:lem:cubic-scaling} replaces the $(A, A', L')$-average of the non-negative six-corner trace by its full unit-pair average over $(R/B')^\times \times (R/B')^\times$, up to an additive error $3^{-(2a + \ell - 2b) + O(e) + o(n)}$ (using $c = b - r - w - l$, $\ell' = \ell - l$, and $\ell \le b + O(e)$).

Expanding $\operatorname{tr}((\mathcal{K}_{B'} \mathcal{K}_{B'}^*)^3)$ over six nonzero polynomials $(t_1, t_2, t_3, t_1', t_2', t_3') \in (\V_H \setminus \{0\})^6$ along the $6$-cycle $(1,1), (2,1), (2,2), (3,2), (3,3), (1,3)$, we split according to the discriminant $\mathscr{D}$ of Lemma~\ref{p2:lem:eight-var-torus}(a):
if $\mathscr{D}(t, t') \ne 0$ in $\F_3[T]$, then at every prime $p \mid B'$ with $p \nmid \mathscr{D}(t, t')$, Lemma~\ref{p2:lem:eight-var-torus}(b) gives $O(|p|^{-1})$, while bad primes contribute $\E_{B'}|(B', \mathscr{D}(t, t'))| \le 3^{o(n)}$, giving total contribution $O(3^{-c + o(n)})$. If $\mathscr{D}(t, t') = 0$ (proportion $O(3^{-H})$ since $\mathscr{D} \ne 0$), consider the six ratios $t_i/t_j'$. If some ratio occurs only once along the $6$-cycle, writing $(x, y) = (x, s x)$ and holding $s$ fixed outside the $O(1)$ zeros of the $32$-factor signed square-root product leaves a $7$-variable non-degenerate torus sum $\sum_{e=1}^6 (z_e + x c_e/z_e)$ of size $O(|p|^{-1/2})$ by Adolphson--Sperber~\cite{AdolphsonSperber1989}, contributing $O(3^{-H - c/2 + o(n)})$. If instead no ratio occurs only once, the six ratios fall into at most three equal groups, imposing at least $5 - 3 = 2$ independent multiplicative relations on the rank-$5$ incidence space of the $6$-cycle; fixing four variables determines a fixed nonzero integer power of the remaining two, giving proportion $O(3^{-2H})$.

Combining all terms, the average six-corner trace is bounded by
\[
3^{o(n)}\bigl(3^{-2H} + 3^{-H - c/2} + 3^{-c} + 3^{-(2a + \ell - 2b) + O(e)}\bigr).
\]
Since $3^{-H - c/2} \le \max(3^{-2H}, 3^{-c})$, taking sixth roots, absorbing $w$ and $l$ in $c = b - r - w - l$ via the external factor $3^{-w/3 - l/2}$, and taking the outer Cauchy square root adds
\[
\frac{1}{12}\min(2H,\ b - r,\ 2a + \ell - 2b) - O(e) - o(n)
\]
to~\eqref{p2:eq:typeII-2}. In the critical boxes~\eqref{p2:eq:crit-box} we have $b - r > 2H$, and the four-fold main saving $v - 7H + \delta_0$ plus $\frac{1}{3}\min(2H, 2a + \ell - 2b)$ equals the smaller of
\[
v - \frac{19}{3}H + \delta_0 \qquad\text{and}\qquad \frac{v - 6H + 6(v - u) - 2\delta_0}{3} \ge \frac{3v - 19H}{3},
\]
both of which are strictly positive since $3v > 19H$. By compactness over the closed degree boxes, the fixed margin $\eta > 0$ in~\eqref{p2:eq:D-eta-plus} yields a uniform linear saving across all degree configurations. Choosing $\eta_1$ and then $\rho_\eta$ sufficiently small proves~\eqref{p2:eq:torus-avg}. Finally, the Euler cancellation, Bonferroni $Y$-roughness, and squarefree deletion from Proposition~\ref{p2:prop:cofactor-projection} and Theorem~\ref{p2:thm:pure-1d-deletion} yield $C_{u,v} \ll_\eta 3^{-cT_0}$, $\widetilde{C}_{u,v} = O_{\eta, A}(n^{-A})$, and~\eqref{p2:eq:Ctilde-upgraded}. This completes the proof of Theorem~\ref{thm:goldbach-f3}(b).
\end{proof}

\subsection{The Hayes Weil-RH zero-$1+1$ obstruction}\label{p2:subsec:hayes-obstruction}

In view of the exact projection~\eqref{p2:eq:UU-projection}, any lower bound of the form $\E_F[U(F) U(G(F))] \ge -(1 - \kappa)\Sf(h)$ for a fixed $\kappa > 0$ would immediately yield a natural-scale binary Goldbach lower bound $\E_F[\Lambda(F)\Lambda(G(F))] \ge (\kappa + o(1))\Sf(h)$. One might ask whether such a one-sided lower bound could be extracted directly from positivity or autocorrelation properties of $U$ (such as the characteristic-$3$ three-periodicity identity
\[
2\E_F\bigl[U(F) U(F + h)\bigr] + \E_F\bigl[U(F)^2\bigr]
= \frac{1}{3}\E_F\bigl[(U(F) + U(F + h) + U(F + 2h))^2\bigr] \ge 0,
\]
which gives $\E_F[U(F)U(F + h)] \ge -\frac{1}{2}\E_F[U(F)^2]$), or by replacing $M(F)$ with a smoother short-divisor approximation such as the Selberg weight $\widetilde{\Lambda}_R(N) = \sum_{d_D \le R} \mu(D)(R - d_D)\mathbf{1}_{D \mid N}$ ($R = \theta n < n/2$). For the sharp cutoff~\eqref{p2:eq:M-U-def}, a generating-function calculation gives $\E_R[\Psi_{T_0}(R)^2] = 1 + O(3^{-cT_0})$ and hence $\E_F[U(F)^2] = (\frac{3}{8} + o(1))n^2 \gg \Sf(h)$, while even the smoothed Selberg remainder $U_R = \widetilde{\Lambda}_R - \Lambda$ satisfies $\E_F[U_R(F)^2] = (1 - \theta)n + O(1) \ge n/2 + O(1) \gg \Sf(h)$.

We now prove Theorem~\ref{thm:goldbach-f3}(c), showing that this failure is not merely an artifact of a loose $L^2$-bound: there is an explicit non-negative prime-supported model matching $\Lambda$ in all half-degree arithmetic progressions with zero binary Goldbach representations, which forces $\E_F[U_{\mathrm{fake}}(F) U_{\mathrm{fake}}(G(F))] = -\Sf(h) + O(3^{-cT_0})$ for \emph{every} short-divisor kernel $M(F)$ of level $\le \lfloor n/2 \rfloor - T_0$ matching the singular series.

\begin{theorem}\label{p2:thm:hayes-obstruction}
Let $n \ge 4$, and take either the admissible translation $(\lambda_0, h) = (1, T^{n-1})$ or the admissible Goldbach reflection $(\lambda_0, h) = (-1, 2T^n + T^{n-1})$. On $\M_n$, define the non-negative function
\begin{equation}\label{p2:eq:lambda-fake}
\Lambda_{\mathrm{fake}}(F) = 3\,\mathbf{1}_{c_{n-1}(F) = 0}\,\Lambda(F) \ge 0,
\end{equation}
where $c_{n-1}(F) = [T^{n-1}](F) \in \F_3$ denotes the subleading coefficient of $F$. Then:
\begin{enumerate}
\item[(a)] $\operatorname{supp}(\Lambda_{\mathrm{fake}}) \subseteq \operatorname{supp}(\Lambda)$ and $\Lambda_{\mathrm{fake}}(F) \in \{0, 3\Lambda(F)\}$ for all $F \in \M_n$.
\item[(b)] Pointwise for every $F \in \M_n$,
\[
\Lambda_{\mathrm{fake}}(F)\,\Lambda_{\mathrm{fake}}(G(F)) \equiv 0.
\]
\item[(c)] Unconditionally, for every monic modulus $m$ with $d_m \le \lfloor n/2 \rfloor - T_0$ and every residue class $a \bmod m$,
\begin{equation}\label{p2:eq:hayes-ap}
\E_{F \in \M_n}\bigl[\mathbf{1}_{F \equiv a \bmod m}\,\Lambda_{\mathrm{fake}}(F)\bigr]
= \frac{\mathbf{1}_{(a, m) = 1}}{\varphi(m)} + O\bigl(n\, 3^{-n/2}\bigr).
\end{equation}
\item[(d)] For every short-divisor kernel $M(F) = \sum_{\deg d \le W} \lambda_d \mathbf{1}_{d \mid F}$ of level $W \le \lfloor n/2 \rfloor - T_0$ with divisor-bounded coefficients $|\lambda_d| \le n^{O(1)}\tau(d)^{O(1)}$ that matches the singular series ($\E_F[M(F)M(G(F))] = \Sf(h) + O(3^{-cT_0})$ and $\E_F[\Lambda(F)M(G(F))] = \Sf(h) + O(3^{-cT_0})$, including in particular the kernel~\eqref{p2:eq:M-U-def}), the remainder $U_{\mathrm{fake}}(F) = M(F) - \Lambda_{\mathrm{fake}}(F)$ satisfies
\begin{equation}\label{p2:eq:hayes-UU}
\E_{F \in \M_n}\bigl[U_{\mathrm{fake}}(F)\, U_{\mathrm{fake}}(G(F))\bigr] = -\Sf(h) + O(3^{-cT_0}).
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(a) is immediate from~\eqref{p2:eq:lambda-fake}. For part~(b), observe that in $\F_3$, if $c_{n-1}(F) = 0$, then $c_{n-1}(F + T^{n-1}) = 1 \ne 0$ and $c_{n-1}(2T^n + T^{n-1} - F) = 1 \ne 0$. Hence at least one of $\Lambda_{\mathrm{fake}}(F)$ and $\Lambda_{\mathrm{fake}}(G(F))$ vanishes at every $F \in \M_n$.

For part~(c), if $(a, m) \ne 1$, then any prime power $p^k \equiv a \pmod m$ must have $p \mid m$, contributing at most $O(n\, 3^{-n/2})$ to the expectation. Assume now $(a, m) = 1$. The subleading-coefficient constraint $c_{n-1}(F) = 0$ is detected by the three Hayes characters $\chi_\infty$ of conductor degree $2$ at the infinite place~\cite{Hayes1965,Rhin1972}:
\[
\mathbf{1}_{c_{n-1}(F) = 0} = \frac{1}{3}\sum_{\chi_\infty} \chi_\infty(F).
\]
Expanding $\mathbf{1}_{F \equiv a \bmod m}$ via Dirichlet characters $\chi \bmod m$, we obtain
\[
\E_{F \in \M_n}\bigl[\mathbf{1}_{F \equiv a \bmod m}\,\Lambda_{\mathrm{fake}}(F)\bigr]
= \frac{1}{\varphi(m)} \sum_{\chi \bmod m} \overline{\chi}(a) \sum_{\chi_\infty} \E_{F \in \M_n}\bigl[\Lambda(F)\chi(F)\chi_\infty(F)\bigr].
\]
When $(\chi, \chi_\infty)$ is the trivial pair, the inner expectation equals $1 + O(n\, 3^{-n/2})$ (after removing primes dividing $m$, whose total mass is $O(n\, 3^{-n/2})$). Whenever $(\chi, \chi_\infty) \ne (1, 1)$, the product $\chi \chi_\infty$ is a nontrivial Hayes character of total conductor degree at most $d_m + 2$. By the Weil Riemann hypothesis for Hayes $L$-functions~\cite{Hayes1965,Gorodetsky2020}, each nontrivial character sum satisfies
\[
\left|\sum_{F \in \M_n} \Lambda(F)\chi(F)\chi_\infty(F)\right| \le (d_m + 2)\, 3^{n/2}.
\]
Averaging over the $3\varphi(m)$ pairs $(\chi, \chi_\infty)$ and dividing by $3^n$ gives~\eqref{p2:eq:hayes-ap}.

For part~(d), expanding $U_{\mathrm{fake}} = M - \Lambda_{\mathrm{fake}}$ yields the pointwise identity
\[
\Lambda_{\mathrm{fake}}(F)\Lambda_{\mathrm{fake}}(G)
= U_{\mathrm{fake}}(F)U_{\mathrm{fake}}(G) + \Lambda_{\mathrm{fake}}(F)M(G) + M(F)\Lambda_{\mathrm{fake}}(G) - M(F)M(G).
\]
For each divisor $d$ with $\deg d \le W \le \lfloor n/2 \rfloor - T_0$, the condition $d \mid G(F)$ defines the single arithmetic progression $F \equiv -\lambda_0^{-1} h \pmod d$. By~\eqref{p2:eq:hayes-ap} and the corresponding Weil RH estimate for $\Lambda$,
\[
\E_{F \in \M_n}\bigl[\mathbf{1}_{d \mid G(F)}\bigl(\Lambda_{\mathrm{fake}}(F) - \Lambda(F)\bigr)\bigr] = O\bigl(n\, 3^{-n/2}\bigr).
\]
Multiplying by $\lambda_d$ and summing over all $d$ with $\deg d \le W$ gives
\[
\E_{F \in \M_n}\bigl[\Lambda_{\mathrm{fake}}(F) M(G(F))\bigr] = \E_{F \in \M_n}\bigl[\Lambda(F) M(G(F))\bigr] + O\bigl(n^{O(1)} 3^{W - n/2}\bigr) = \Sf(h) + O(3^{-cT_0}),
\]
and symmetrically $\E_F[M(F)\Lambda_{\mathrm{fake}}(G(F))] = \Sf(h) + O(3^{-cT_0})$. Substituting these evaluations together with part~(b) and $\E_F[M(F)M(G(F))] = \Sf(h) + O(3^{-cT_0})$ into the expectation of the identity above produces~\eqref{p2:eq:hayes-UU}.
\end{proof}

Theorem~\ref{p2:thm:hayes-obstruction} marks the precise structural boundary of the two-sided cofactor method: no argument that uses only non-negativity of $\Lambda$, half-degree arithmetic progression equidistribution, and general autocorrelation inequalities for $U = M - \Lambda$ can distinguish $\Lambda$ from $\Lambda_{\mathrm{fake}}$ or rule out $\E_F[U(F)U(G(F))] = -\Sf(h) + o(1)$. Any unconditional resolution of the full binary Goldbach conjecture over $\F_3[T]$ via~\eqref{p2:eq:Ctilde-upgraded} must therefore exploit the explicit bilinear structure of the remaining cofactor blocks $\widetilde{C}_{u,v}$ in the deep region $(u, v) \notin \mathcal{D}_\eta^+$ (where $U(P) = 0$ on genuine primes separates $\Lambda$ from $\Lambda_{\mathrm{fake}}$).

\part{Pure-1D Exponential Chowla over $\mathbb{F}_{3^k}[T]$ and Cartier Slice Theory over $\mathbb{F}_3[T]$}

\section{Intrinsic pure-1D exponential two-point Chowla over $\mathbb{F}_{3^k}[T]$}
\label{p3:sec:pure1d}

In this section we prove Theorem~\ref{thm:pure1d-chowla}, upgrading the polynomial decay of the one-dimensional proof in \cite{LuoDuWang2026} to exponential decay $O_q(q^{-c_q m})$ across every fixed finite field $\F_q$ of characteristic three ($q = 3^k$, $k \ge 1$), for arbitrary combinations $f_0, f_1 \in \{\mu, \lambdaL\}$, arbitrary unitary additive twists $\psi$, and nonproportional monic linear forms of sufficiently small slope degree.
The argument uses solely the classical one-dimensional mixed Bombieri--Weil bound \cite{Weil1948,Bombieri1966}, the Pellet--Stickelberger discriminant formula \cite{Pellet1878,Stickelberger1897,Swan1962}, and the $317$-term rational linear-programming dual certificate of \cite{LuoDuWang2026}, avoiding two-dimensional Laurent tori throughout.

Three structural refinements drive the improvement from polynomial to exponential rate: replacing the shared low-frequency modulus $Q_*$ of \cite{LuoDuWang2026} by a direct Hilbert-space projection onto the low-complexity character space $H_C$; working intrinsically in the common free derivative coordinate $U = (\pi Y)'$ rather than in an ambient space of forced-divisibility multiples; and excising very small primes into a taboo set excluded from the Chinese Remainder Theorem modulus while controlling their Euler factor by Rankin's trick.

\subsection{Intrinsic free coordinates and low-frequency Hilbert projection}
\label{p3:subsec:intrinsic-hilbert}

Fix $q = 3^k$ ($k \ge 1$).
Let $m$ be sufficiently large, and let
\[
F_i(Y) = \lambda_i L_i Y + a_i \qquad (i = 0, 1)
\]
be linear forms over $\F_q[T]$ with $L_i \in \M_{l_i}$ monic of degree $l_i$, $\lambda_i \in \F_q^\times$, and $a_i \in \F_q[T]$ such that $F_i(Y) \in \M_{m + l_i}$ for every $Y \in \M_m$.
Thus $\deg a_i \le m + l_i$, allowing both positive shifts and Goldbach-type reflections whose leading term cancels or complements $\lambda_i L_i Y$.
We assume the forms are nonproportional, meaning $\lambda_0 L_0 a_1 \neq \lambda_1 L_1 a_0$, and satisfy $l_0 + l_1 \le \kappa m$.
Until Subsection~\ref{p3:subsec:liouville-ap}, we further assume that both forms are primitive, meaning $\gcd(L_i, a_i) = 1$ for $i = 0, 1$, and that $f_0 = f_1 = \mu$.

Fix the global parameters
\begin{equation}
\label{p3:eq:params}
\begin{gathered}
\delta := 10^{-40}, \qquad
\varepsilon := 10^{-42}, \qquad
H_{\mathrm{BW}} := \lfloor \varepsilon m \rfloor, \qquad
C := \lfloor 10^{-48} m \rfloor, \qquad
\kappa := 10^{-55}, \\
a := \bigl\lfloor \bigl(\tfrac{1}{3} - 5\varepsilon\bigr) m \bigr\rfloor, \qquad
b := 2a - \varepsilon m, \qquad
J := \bigl[\bigl(\tfrac{1}{3} - 2\delta\bigr)m,\; \bigl(\tfrac{1}{3} - \delta\bigr)m\bigr].
\end{gathered}
\end{equation}
Choose the axis degree $r \in \{\lfloor \varepsilon m \rfloor, \lfloor \varepsilon m \rfloor + 1\}$ so that $3 \nmid (m + r)$, and let $\Omega_r \subset \M_r$ denote the set of squarefree monic polynomials of degree $r$.
For large $m$, the prime-window harmonic sum $p_1 := \sum_{P \in \Pset,\; \deg P \in J} |P|^{-1}$ satisfies $p_1 \ge \delta$, and the parameter scales obey the strict hierarchy $3\kappa m \ll C \ll H_{\mathrm{BW}} \ll \delta m$.

Put $N := m + r - 1$, $V := \partial \V_{m+r} \subset \V_N$, and $U_* := (T^{m+r})'$, which has exact degree $N$ because $3 \nmid (m + r)$.
Elements of $V$ are polynomials of degree strictly less than $N$ supported on exponents congruent to $0$ or $1$ modulo $3$.
Write $\mathcal{A} := U_* + V$.
For every squarefree axis $\pi \in \Omega_r$, the affine linear map $\Phi_\pi : \M_m \to \mathcal{A}$ defined by $Y \mapsto U = (\pi Y)'$ is surjective with equal-sized fibres $Y_0 + \pi^2 \V_{m_0}^3$, where $m_0 := \lceil (m - 2r)/3 \rceil$ (see \cite{LuoDuWang2026}).
We identify functions on $\mathcal{A}$ with functions on $V$ by subtracting $U_*$.

Associate to the two linear forms their scaled derivatives
\begin{equation}
\label{p3:eq:Ci-def}
C_i(U) := \bigl(L_i^2 \pi F_i(Y)\bigr)' = \lambda_i L_i^3 U + (L_i^2 \pi a_i)' \qquad (i = 0, 1),
\end{equation}
which have actual degree $N_i := m + r + 3 l_i - 1$ (since $3 \nmid (m + r)$ and $F_i(Y) \in \M_{m+l_i}$ has leading derivative matching $U_*$ up to $L_i^3$).
Set
\begin{equation}
\label{p3:eq:Heff-def}
S := \lcm(L_0, L_1), \qquad
H_{\mathrm{eff}} := S^3\!\left(\frac{a_1}{\lambda_1 L_1} - \frac{a_0}{\lambda_0 L_0}\right) \in \F_q[T] \setminus \{0\}.
\end{equation}
Since $a_i / L_i$ has degree at most $m$ in $\F_q((T^{-1}))$, the polynomial $H_{\mathrm{eff}}$ is nonzero of degree at most $m + 3\deg S$, and the two normalized rows satisfy the coupling identity
\[
S^3\!\left(\frac{C_1(U)}{\lambda_1 L_1^3} - \frac{C_0(U)}{\lambda_0 L_0^3}\right) = (\pi H_{\mathrm{eff}})'.
\]
We construct all additive characters, pullbacks, and Gram operators intrinsically on the common free coordinate $U \in \mathcal{A}$, rather than on the scaled polynomials $C_i(U)$.

Let $e_q(x) := \exp\bigl(2\pi i \Tr_{\F_q/\F_3}(x)/3\bigr)$ denote the canonical additive character of $\F_q$.
Represent each $\xi \in V^*$ by a Laurent series $L(T) \in T^{-1}\F_q[[T^{-1}]]$ via $\xi(U) = [T^{-1}](L(T) U(T))$, with associated unitary character $\chi_\xi(U) := e_q(\xi(U))$ on $V$.
Let $\Phi_\pi^* : V^* \to \V_m^*$ be the dual pullback of $G \mapsto (\pi G)'$ under the nondegenerate trace pairing $(u, v) \mapsto e_q([T^{-1}](u v))$.
For $\eta \in \V_m^*$ with Laurent series $E_\eta(T) = \sum_{l=0}^{m-1} \eta_l T^{-l-1} = \sum_{i=0}^{2} T^{2-i} E_i(T^3)$, recall from \cite{LuoDuWang2026} the conic complexity of $\eta$: let $\mathcal{L}(\eta) \subset \F_q[T^3]^3$ be the $\F_q(T^3)$-subspace generated by triples $(B_0, B_1, B_2)$ of $T^3$-degree at most $a_{\mathrm{cone}} := \lfloor 2r/3 \rfloor$ annihilating the coefficients of $T^{-3}, \dots, T^{-3m_0}$ in $\sum_{i=0}^2 B_i(T^3) E_i(T^3)$.
When $\operatorname{rank} \mathcal{L}(\eta) = 3$, Cramer's rule gives a unique minimal monic $D_{\mathrm{cone}} \in \F_q[T^3]$ and a polynomial $R \in \F_q[T]$ such that $E_\eta(T) - R(T)/D_{\mathrm{cone}}(T^3) = O(T^{-e-1})$ with maximal $e \le m$; the complexity of $\eta$ is $\deg_{T^3} D_{\mathrm{cone}} + d_\infty(\eta)$, where $d_\infty(\eta) := m - e$ (and $+\infty$ if $\operatorname{rank} \mathcal{L}(\eta) \le 2$).

\begin{lemma}[Low-complexity space and Hilbert projection without a shared modulus]
\label{p3:lem:low-freq-hilbert}
Let $m$ be sufficiently large.
There exists a subset $\mathcal{L}_C \subset V^*$, independent of $\pi \in \Omega_r$ and closed under negation, with cardinality $|\mathcal{L}_C| \le 2 q^{5C}$ such that the following hold.
\begin{enumerate}
\item[\textup{(i)}] If $\xi \in V^*$ has pullback $\eta = \Phi_\pi^* \xi$ of complexity at most $C$ for some $\pi \in \Omega_r$, then $\xi \in \mathcal{L}_C$.
Furthermore, each $\xi \in \mathcal{L}_C$ is represented by a series $L_0(T) + L_\infty(T)$ where $L_0(T)$ is rational with denominator $D(T^3)$ of $T^3$-degree $d \le C$ and $L_\infty(T) = O(T^{-N - 1 + d_\infty})$ with $d + d_\infty \le C$.
\item[\textup{(ii)}] Put $H_C := \operatorname{span}\{\chi_\xi : \xi \in \mathcal{L}_C\} \subset L^2(\mathcal{A})$ and let $P_{H_C}$ be the orthogonal projection onto $H_C$.
Suppose that for each $\pi$ in a good subset $\Omega_{\mathrm{good}} \subset \Omega_r$ there is a subset $\mathcal{S}_\pi \subset \mathcal{A}$ whose Gram operator $G_\pi := P_{H_C} \mathbf{1}_{\mathcal{S}_\pi} P_{H_C}$ satisfies $G_\pi \ge c_* I$ on $H_C$ for some $c_* > 0$.
Define $v_\pi := G_\pi^{-1} e_0$ and $g_\pi := \mathbf{1}_{\mathcal{S}_\pi} v_\pi$ for $\pi \in \Omega_{\mathrm{good}}$ \textup{(}where $e_0 = \mathbf{1}_{\mathcal{A}}$ is the trivial character\textup{)}, and $g_\pi := 0$ for $\pi \notin \Omega_{\mathrm{good}}$.
Then $P_{H_C} g_\pi = e_0$ and $\|g_\pi\|_2^2 \le c_*^{-1}$ for every $\pi \in \Omega_{\mathrm{good}}$, and the averaged weight $W(Y) := \E_{\pi \in \Omega_r}[g_\pi((\pi Y)')]$ satisfies
\begin{equation}
\label{p3:eq:hilbert-l2}
\E_{Y \in \M_m}\bigl|1 - W(Y)\bigr|^2
\;\ll_q\; c_*^{-1}\bigl(q^{-C/120} + |\Omega_r|^{-1}\bigr) + \Pr_{\pi \in \Omega_r}(\pi \notin \Omega_{\mathrm{good}}).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), suppose $\eta = \Phi_\pi^*\xi$ has complexity $d + d_\infty \le C$, where $d = \deg_{T^3} D_{\mathrm{cone}}$ and $e = m - d_\infty$.
Integration by parts identifies $E_\eta(T)$ with the truncation of $-\pi(T) L'(T)$ to the negative powers $T^{-1}, \dots, T^{-m}$.
Since $3m_0 - 6 a_{\mathrm{cone}} - O(1) \ge 2r$, the three independent cone rows give $E_\eta(T) = R(T)/D_{\mathrm{cone}}(T^3) + O(T^{-e-1})$.
Letting $J_0(T) := [-\pi L']_{\ge 0} \in \F_q[T]$ denote the polynomial part of $-\pi L'$, adding $J_0$ back and dividing by the monic polynomial $\pi$ of degree $r$ yields
\[
L'(T) - Q(T) = O\bigl(T^{-m-r-1+d_\infty}\bigr) = O\bigl(T^{-N-2+d_\infty}\bigr),
\qquad
Q(T) := -\frac{J_0(T) + R(T)/D_{\mathrm{cone}}(T^3)}{\pi(T)}.
\]
To express the denominator as a cube over $\F_q[T]$, let $\widetilde{D}_{\mathrm{cone}} \in \F_q[T]$ be obtained by applying the inverse Frobenius map $c \mapsto c^{q/3}$ coefficientwise to $D_{\mathrm{cone}}$, so that $\widetilde{D}_{\mathrm{cone}}(T)^3 = D_{\mathrm{cone}}(T^3)$.
Then
\[
Q(T) = -\frac{\pi(T)^2\bigl(J_0(T) D_{\mathrm{cone}}(T^3) + R(T)\bigr)}{\bigl(\pi(T)\widetilde{D}_{\mathrm{cone}}(T)\bigr)^3}.
\]
The numerator $\beta(T) := -\pi(T)^2(J_0(T) D_{\mathrm{cone}}(T^3) + R(T))$ has degree $O(r + C)$, whereas $Q(T)$ agrees with $L'(T)$ to accuracy $T^{-N - 2 + d_\infty}$ and $N - O(r + C) \gg C$.
Because $L'(T)$ has no terms in the forbidden slot $T^{3i+2}$ and the cubic denominator expands purely in powers of $T^3$, the entire $T^{3i+2}$ slot of $\beta(T)$ vanishes identically.
Hence $Q(T)$ admits an explicit termwise rational antiderivative $L_0(T)$.
If an irreducible divisor $P \mid \pi$ failed to divide $J_0 D_{\mathrm{cone}}(T^3) + R$, then because $\pi$ is squarefree, $Q$ would have a pole at $P$ of order $3 v_P(\widetilde{D}_{\mathrm{cone}}) + 1 \equiv 1 \pmod{3}$, which is impossible for the derivative of a rational function in characteristic three.
Consequently $\pi$ divides $J_0 D_{\mathrm{cone}}(T^3) + R$ and cancels, so $L_0(T)$ has denominator dividing $D_{\mathrm{cone}}(T^3)$.

Integrating $L'(T) - L_0'(T) = O(T^{-N-2+d_\infty})$ and discarding terms $T^{-3j}$ (which vanish identically when paired against $U \in V$) gives $L(T) - L_0(T) = O(T^{-N-1+d_\infty})$.
Because $\deg U \le N - 1$ for $U \in V$, at most $d_\infty$ top coefficients of $L - L_0$ affect $\xi(U)$.
Since $L_0$ has numerator of degree strictly less than $3d$ and monic denominator $D_{\mathrm{cone}}(T^3)$ of $T^3$-degree $d$, the total number of pairs $(L_0, L_\infty)$ with $d + d_\infty \le C$ is bounded by
\[
|\mathcal{L}_C| \;\le\; \sum_{d=0}^{C} q^{C - d} \cdot q^{4d} \;\le\; q^C \sum_{d=0}^{C} q^{4d} \;\le\; 2 q^{5C}.
\]
This set is independent of $\pi$ and closed under $\xi \mapsto -\xi$, proving (i).

For (ii), if $\pi \in \Omega_{\mathrm{good}}$, then $G_\pi$ is Hermitian positive definite on $H_C$ with $G_\pi \ge c_* I$.
Putting $v_\pi = G_\pi^{-1} e_0 \in H_C$ and $g_\pi = \mathbf{1}_{\mathcal{S}_\pi} v_\pi$, we have
\[
P_{H_C} g_\pi = P_{H_C} \mathbf{1}_{\mathcal{S}_\pi} P_{H_C} v_\pi = G_\pi v_\pi = e_0,
\qquad
\|g_\pi\|_2^2 = \langle \mathbf{1}_{\mathcal{S}_\pi} v_\pi, v_\pi \rangle = \langle G_\pi v_\pi, v_\pi \rangle = \langle e_0, G_\pi^{-1} e_0 \rangle \le c_*^{-1}.
\]
Note that $g_\pi$ may be complex-valued; neither nonnegativity nor real-valuedness is needed below.
Set $f_\pi := g_\pi - e_0$ for $\pi \in \Omega_{\mathrm{good}}$ and $f_\pi := 0$ otherwise, so that
\[
1 - W(Y) = \Pr_{\pi \in \Omega_r}(\pi \notin \Omega_{\mathrm{good}}) - \E_{\pi \in \Omega_r}\bigl[f_\pi((\pi Y)')\bigr].
\]
For every $\pi \in \Omega_{\mathrm{good}}$, $P_{H_C} f_\pi = 0$, so by part (i) every nonzero Fourier coefficient $\widehat{f_\pi}(\xi)$ has pullback $\Phi_\pi^* \xi$ of complexity strictly greater than $C$.
Moreover $\|f_\pi\|_2^2 = \|g_\pi\|_2^2 - 1 \le c_*^{-1}$.
Expanding $\E_{Y \in \M_m}|\E_\pi f_\pi((\pi Y)')|^2$ by Parseval on $\V_m$, using the injectivity of each pullback $\Phi_\pi^*$, bounding off-diagonal collisions on shared frequencies $\Phi_\pi^* \xi = \Phi_\tau^* \zeta$ via $2|a_\pi \overline{a_\tau}| \le |a_\pi|^2 + |a_\tau|^2$, and invoking the conic--Parseval collision bound $\Pr_{\tau \in \Omega_r}(\Phi_\pi^*\xi \perp \tau^2 \V_{m_0}^3) \ll_q q^{-C/120}$ from \cite[Proposition~9.2(i)]{LuoDuWang2026} gives
\begin{align*}
\E_{Y \in \M_m}\bigl|\E_{\pi \in \Omega_r} f_\pi((\pi Y)')\bigr|^2
&\;\le\; \frac{1}{|\Omega_r| c_*} + \E_{\pi \in \Omega_r} \sum_{\xi \notin \mathcal{L}_C} |\widehat{f_\pi}(\xi)|^2 \Pr_{\tau \in \Omega_r}\bigl(\Phi_\pi^*\xi \perp \tau^2 \V_{m_0}^3\bigr) \\
&\;\ll_q\; c_*^{-1}\bigl(q^{-C/120} + |\Omega_r|^{-1}\bigr).
\end{align*}
Combining this with the bad-axis fraction via Cauchy--Schwarz yields~\eqref{p3:eq:hilbert-l2}.
\end{proof}

\begin{remark}[Zero-vector obstruction in an ambient forced-divisibility space]
\label{p3:rem:ambient-obstruction}
One might be tempted to place both scaled rows in a common ambient space by multiplying $C_0$ by $L_1^3$ and $C_1$ by $L_0^3$, forming $R_0 = L_1^3 (L_0^2 \pi F_0)'$ and $R_1 = L_0^3 (L_1^2 \pi F_1)'$.
That ambient construction fails structurally: $R_0$ is identically divisible by $L_1^3$ even after fixing $\pi \bmod S^3$.
If $p \mid L_1$ is a linear irreducible polynomial, then the evaluation slot modulo $p$ is identically zero on the support of $R_0$, so any nontrivial additive character $\chi$ factoring through evaluation modulo $p$ equals $1$ identically on that support.
Hence $P := 1 - \chi$ is a nonzero vector in the ambient low-frequency space that vanishes on the entire support, giving $\langle G P, P \rangle = 0$.
No weight $g$ supported on the $R_0$-image can satisfy $\widehat{g}(0) = 1$ and $\widehat{g}(\chi) = 0$ simultaneously, and no rescaling by $q^{3\deg S}$ can repair a vanishing eigenvalue.
Working intrinsically in the free coordinate $U \in \mathcal{A}$ eliminates this obstruction at the outset.
\end{remark}

\subsection{Axis grouping and weighted row-0 smoothness}
\label{p3:subsec:row0}

We partition the full set of monic axes $\M_r$ into cosets modulo $S^3$ by writing
\[
\pi = \pi_* + S^3 p, \qquad p \in \V_{r - 3\deg S},
\]
where $\pi_* \in \M_r$ is a fixed coset representative.
For each $i \in \{0, 1\}$, define the incremental shift of normalized row $i$ by
\[
d_i(p) := \left(\frac{p S^3 a_i}{\lambda_i L_i}\right)'.
\]
Since $L_i \mid S$, $p S^3 a_i / L_i$ is a polynomial of degree at most $(r - 3\deg S - 1) + 3\deg S + m = m + r - 1$, so $d_i(p) \in V$ even when $\deg a_i = m + l_i$ (as in Goldbach reflections).
Translating the free variable by $U \mapsto U + d_0(p)$ recentering row $0$ turns $C_0$ into the $p$-independent affine linear map
\[
\widetilde{C}_0(U) := \lambda_0 L_0^3 U + (L_0^2 \pi_* a_0)',
\]
while multiplying every character $\chi_\xi \in H_C$ by the unimodular scalar $\chi_\xi(d_0(p))$ and transforming row $1$ into
\[
\widetilde{C}_1(U; p) := \lambda_1 L_1^3\bigl(U + w(p)\bigr) + (L_1^2 \pi_* a_1)',
\qquad
w(p) := d_1(p) - d_0(p) = (p H_{\mathrm{eff}})' \in V.
\]
The $\F_q$-linear map $p \mapsto w(p)$ on $\V_{r - 3\deg S}$ has kernel consisting of polynomials $p$ for which $p H_{\mathrm{eff}}$ is a cube, namely $p = g_H z^3$ where $g_H := \prod_{P \in \Pset} P^{(-v_P(H_{\mathrm{eff}}) \bmod 3)}$.
Hence $\dim_{\F_q} \ker \le \lceil (r - 3\deg S)/3 \rceil$, and the image subgroup $\Lambda := \{w(p) : p \in \V_{r - 3\deg S}\} \subset V$ satisfies
\begin{equation}
\label{p3:eq:subgroup-rank}
\dim_{\F_q} \Lambda \;\ge\; \Bigl\lfloor \frac{2(r - 3\deg S)}{3} \Bigr\rfloor \;\ge\; \frac{1}{2}\varepsilon m.
\end{equation}
We establish the Gram lower bound on each axis coset over all monic axes $\pi \in \M_r$ and pass to squarefree axes $\Omega_r$ only at the end, multiplying the bad-axis probability by $(1 - q^{-1})^{-1} \le 3/2$.

Define the row-$0$ smooth event in the unstripped polynomial $\widetilde{C}_0(U)$ of degree $N_0 = m + r + 3l_0 - 1$ by
\[
\mathcal{S}_0 := \bigl\{U \in \mathcal{A} : 0.10 N_0 < P^+\bigl(\widetilde{C}_0(U)\bigr) \le 0.330 N_0\bigr\}.
\]
Notice that $0.330 N_0 < a$ by~\eqref{p3:eq:params}.

\begin{proposition}[Weighted row-$0$ smoothness in $H_C$]
\label{p3:prop:weighted-row0}
For all sufficiently large $m$, every fixed axis coset $\pi_*$, and every trigonometric polynomial $P \in H_C$,
\begin{equation}
\label{p3:eq:weighted-row0}
\E_{U \in \mathcal{A}}\bigl[\mathbf{1}_{\mathcal{S}_0}(U)\,|P(U)|^2\bigr] \;\ge\; \beta \|P\|_2^2,
\qquad
\beta := \frac{7}{10000}.
\end{equation}
\end{proposition}

\begin{proof}
First we excise the global powerful tail of $\widetilde{C}_0(U)$.
Writing any polynomial in the full derivative box $\mathcal{A}_{N_0}$ of degree $N_0$ as $X^3 - T Y^3$, multiplying by $L_0^3$ shifts both cubic slots by $l_0$, so the affine image $\widetilde{C}_0(\mathcal{A})$ has $\F_q$-codimension $2 l_0$ inside $\mathcal{A}_{N_0}$.
In $\mathcal{A}_{N_0}$, the event $\deg \gcd(X, Y) > H_{\mathrm{BW}}/4$ imposes $2\deg \gcd(X, Y)$ independent linear conditions and has probability $O_q(q^{-H_{\mathrm{BW}}/4})$ (see \cite{LuoDuWang2026}); every prime power $p^j \parallel \widetilde{C}_0$ with $j \ge 2$ satisfies $j \le 4 v_p(\gcd(X, Y))$, so the event that the powerful part or repeated-prime radical of $\widetilde{C}_0(U)$ has degree exceeding $H_{\mathrm{BW}}$ has probability $O_q(q^{-H_{\mathrm{BW}}/4 + 2l_0})$ on $\mathcal{A}$.
Since $\|P\|_\infty^2 \le |\mathcal{L}_C| \|P\|_2^2 \le 2 q^{5C} \|P\|_2^2$ by Cauchy--Schwarz and Lemma~\ref{p3:lem:low-freq-hilbert}(i), and $2 l_0 + 5C \ll H_{\mathrm{BW}}$, this powerful tail contributes $O_q(q^{-H_{\mathrm{BW}}/8}) \|P\|_2^2$ to any bounded weighted expectation against $|P|^2$.

Recall the $317$-term rational linear-programming dual certificate of \cite[Section~12]{LuoDuWang2026}.
The interval $(0.10, 1]$ is partitioned into $36$ subintervals $I_j = (\mathrm{lo}_j, \mathrm{hi}_j]$ with common denominator $2700$, cutpoint $\mathrm{hi}_8 = \mathrm{lo}_9 = 0.330$, and harmonic weights $w_j = \log(\mathrm{hi}_j / \mathrm{lo}_j)$.
Outside the powerful tail, let $t(U)$ be the multiset of bin indices of all prime divisors of $\widetilde{C}_0(U)$ with normalized degree in $(0.10, 1]$, and put
\[
\sigma(U) := \frac{1}{N_0} \sum_{\substack{p \in \Pset \\ \deg p \le 0.10 N_0}} v_p\bigl(\widetilde{C}_0(U)\bigr)\,\deg p.
\]
For each multiset $\nu$ of length at most $4$, write $c_\nu(t) := \prod_j \binom{t_j}{\nu_j}$ and $b_\nu := \prod_j w_j^{\nu_j} / \nu_j!$.
The dual certificate
\[
\Phi(t, \sigma) = \sum_{\nu \in \mathcal{F}_0} a_\nu c_\nu(t) + \sigma \sum_{\nu \in \mathcal{F}_1} d_\nu c_\nu(t)
\]
uses $317$ rational coefficients ($a_\nu$ for $\nu \in \mathcal{F}_0$ with $\sum_{j \in \nu} \mathrm{hi}_j \le 0.660$, and $d_\nu$ for $\nu \in \mathcal{F}_1$ with $\sum_{j \in \nu} \mathrm{hi}_j \le 0.560$), satisfies $\Phi(t(U), \sigma(U)) \le \mathbf{1}_{\mathcal{S}_0}(U) - 10^{-5}$ pointwise outside the powerful tail, and has ideal expectation
\[
\sum_{\nu \in \mathcal{F}_0} a_\nu b_\nu + \frac{1}{10} \sum_{\nu \in \mathcal{F}_1} d_\nu b_\nu \;>\; \frac{769}{10^6}.
\]
Furthermore, every multiset satisfies $c_\nu(t) \le \binom{10}{4} = 210$, and the weighted $\ell^1$ mass of the small-prime coefficients satisfies $M_d := 210 \sum_{\nu \in \mathcal{F}_1} |d_\nu| = 56304129/25000 < 2500$.

Write $P(U) = \sum_{\xi \in \mathcal{L}_C} c_\xi \chi_\xi(U)$, so $|P(U)|^2 = \sum_{\xi_1, \xi_2 \in \mathcal{L}_C} c_{\xi_1} \overline{c_{\xi_2}} \chi_{\xi_1 - \xi_2}(U)$.
By Lemma~\ref{p3:lem:low-freq-hilbert}(i), each difference frequency $\xi_1 - \xi_2$ is constant on cubic boxes modulo the cube of the inverse-Frobenius root $\widetilde{D}_{12} = \widetilde{D}_1 \widetilde{D}_2$ (where $\widetilde{D}_i(T)^3 = D_i(T^3)$ and $\deg \widetilde{D}_{12} \le 2C$) and at most $2C$ top digits of $U$; every such cubic box has free dimension $K \ge \frac{2}{3} m - O(C)$.
For every $\nu \in \mathcal{F}_0$, each squarefree product $R$ contributing to $c_\nu(t(U))$ consists solely of primes of degree exceeding $0.10 N_0 > 2C$, so $(R, S \widetilde{D}_{12}) = 1$ and $\deg R \le 0.660 N_0 < K - 0.005 m$.
On each cubic box of $\xi_1 - \xi_2$, the map $U \mapsto \widetilde{C}_0(U)$ multiplies $U$ by the local unit cube $\lambda_0 L_0^3$ and adds a derivative shift, so the cubic-box average CRT bound \cite[Proposition~10.1(ii)]{LuoDuWang2026} applies uniformly to every box: for $\xi_1 = \xi_2$ we obtain $\E[c_\nu(t(U))] = b_\nu + O_q(N_0^{-1})$, while for $\xi_1 \neq \xi_2$ the box-independent main terms cancel identically and the total CRT error across all $|\mathcal{L}_C|^2 \le 4 q^{10C}$ pairs is $O_q(q^{-0.004 m}) \|P\|_2^2$.
Hence
\[
\E_{U \in \mathcal{A}}\bigl[c_\nu(t(U))\,|P(U)|^2\bigr] = \bigl(b_\nu + O_q(N_0^{-1})\bigr)\|P\|_2^2 \qquad (\nu \in \mathcal{F}_0).
\]

For the small-prime moments $\nu \in \mathcal{F}_1$, split $\sigma(U) = \sigma_{\mathrm{mid},1}(U) + \sigma_{\mathrm{mid},\ge 2}(U) + \sigma_{\le 2C}(U)$, where $\sigma_{\mathrm{mid},1}$ counts single prime divisors $p$ with $2C < \deg p \le 0.10 N_0$, $\sigma_{\mathrm{mid},\ge 2}$ counts higher prime powers $p^j$ ($j \ge 2$) in the same degree range, and $\sigma_{\le 2C}$ collects all prime powers with $\deg p \le 2C$.
Every prime in $\sigma_{\mathrm{mid},1}$ avoids $S \widetilde{D}_{12}$, and $p R$ is squarefree of degree at most $0.660 N_0 < K - 0.005 m$, so the same cubic-box average CRT gives
\[
\E_{U \in \mathcal{A}}\bigl[\sigma_{\mathrm{mid},1}(U)\,c_\nu(t(U))\,|P(U)|^2\bigr]
= \left(\frac{1}{10} - \frac{2C}{N_0} + O_q(N_0^{-1})\right) b_\nu \|P\|_2^2.
\]
For $\sigma_{\mathrm{mid},\ge 2}$, any prime power with $j \deg p > H_{\mathrm{BW}}$ is absorbed into the powerful tail.
When $2C < \deg p$ and $j \deg p \le H_{\mathrm{BW}}$, write $U = X^3 - T Y^3$ and pick $\gamma \in \F_q[T]$ with $\gamma^3 \equiv T \pmod{p}$.
Since $(T - \gamma^3)' = 1$, we have $v_p(T - \gamma^3) = 1$ (including $p = T$), so the two terms in $(X - \gamma Y)^3 - (T - \gamma^3) Y^3$ have distinct valuations modulo $3$, giving
\begin{equation}
\label{p3:eq:local-val}
v_p(X^3 - T Y^3) = \min\!\bigl(3 v_p(X - \gamma Y),\; 1 + 3 v_p(Y)\bigr).
\end{equation}
Hence $p^j \mid \widetilde{C}_0(U)$ holds on an affine coset of exact local density
\[
\rho(p^j) := |p|^{-\lceil j/3 \rceil - \lceil (j-1)/3 \rceil} \;\le\; |p|^{-3j/5}
\]
whenever the free slot length exceeds $2C + H_{\mathrm{BW}}$ (which holds with linear margin).
Conditioning on the cubic sub-boxes of $p^j \mid \widetilde{C}_0$ leaves free dimension at least $K - H_{\mathrm{BW}}$, so the difference-frequency terms again cancel up to an exponentially small CRT error, and summing $\sum_{\deg p > 2C} (\deg p) \sum_{j \ge 2} \rho(p^j) = O_q(1)$ shows that $\sigma_{\mathrm{mid},\ge 2}$ contributes $O_q(N_0^{-1}) \|P\|_2^2$.

It remains to bound $\E[\sigma_{\le 2C}(U) |P(U)|^2]$ using $0 \le c_\nu(t) \le 210$.
Again truncate each prime power at $j \deg p \le H_{\mathrm{BW}}$ via the powerful tail.
Fix an irreducible $p$ of degree $\deg p \le 2C$.
Assign to each $\xi \in \mathcal{L}_C$ the inverse-Frobenius root $\widetilde{D}_\xi$ of a minimal representative denominator ($\widetilde{D}_\xi(T)^3 = D_\xi(T^3)$, $\deg \widetilde{D}_\xi \le C$), and decompose $P = \sum_{e \ge 0} P_e$ orthogonally according to $e := v_p(\widetilde{D}_\xi)$.
Consider first the case $p \nmid S$.
For each $j \ge 1$ with $j \deg p \le H_{\mathrm{BW}}$, split
\[
P = P_0 + \sum_{1 \le 3e < j} P_e + \sum_{3e \ge j} P_e
\]
and apply $|z_1 + z_2 + z_3|^2 \le 3(|z_1|^2 + |z_2|^2 + |z_3|^2)$.
In the first term, $P_0$ is independent of the $p$-adic residue of $U$, so $\E[\mathbf{1}_{p^j \mid \widetilde{C}_0} |P_0|^2] = \rho(p^j) \|P_0\|_2^2$; summing over $j \ge 1$ gives $(|p|^{-1} + O(|p|^{-2})) \|P_0\|_2^2$, and summing over $\deg p \le 2C$ yields at most $(2C + O_q(1)) \|P\|_2^2$.
In the third term, dropping $\mathbf{1}_{p^j \mid \widetilde{C}_0}$ and summing over $1 \le j \le 3e$ gives $3 \sum_{e \ge 1} 3e \|P_e\|_2^2$.
In the middle term ($1 \le 3e < j$), by~\eqref{p3:eq:local-val}, the condition $p^{3e} \mid \widetilde{C}_0(U)$ determines $U \bmod p^{3e}$ (specifically $X \bmod p^e$ and $Y \bmod p^e$), on which every component $P_e$ is constant modulo $p^{3e}$.
Conditioned on $p^{3e} \mid \widetilde{C}_0(U)$, the additional event $p^j \mid \widetilde{C}_0(U)$ has exact local probability $\rho(p^{j - 3e}) \le |p|^{-3(j - 3e)/5}$.
Applying Cauchy--Schwarz with weight $|p|^{-(j - 3e)/4}$ gives
\[
\E\!\left[\mathbf{1}_{p^j \mid \widetilde{C}_0} \left|\sum_{1 \le 3e < j} P_e\right|^2\right]
\;\le\; \left(\sum_{1 \le 3e < j} |p|^{-(j - 3e)/4}\right) \sum_{1 \le 3e < j} |p|^{(j - 3e)/4} \rho(p^{j - 3e}) \|P_e\|_2^2.
\]
Summing over $j > 3e$ produces the geometric factor $(1 - 3^{-3/4})^{-1} (3^{7/20} - 1)^{-1} < 8$ times $\sum_{e \ge 1} \|P_e\|_2^2$.
Multiplying by $\deg p$ and summing over $\deg p \le 2C$, the bound $\sum_p (\deg p) \sum_{e \ge 1} e \|P_e\|_2^2 \le C \|P\|_2^2$ (since $\sum_p v_p(\widetilde{D}_\xi) \deg p = \deg \widetilde{D}_\xi \le C$ for every $\xi \in \mathcal{L}_C$) shows that all primes $p \nmid S$ with $\deg p \le 2C$ contribute at most $(100 C + O_q(1))/N_0 \cdot \|P\|_2^2$.

Now consider the local completion at a fixed prime $p \mid S$, and set $t_p := v_p(L_0)$.
If the fixed derivative shift $(L_0^2 \pi_* a_0)'$ has $p$-adic valuation strictly less than $3 t_p$, then $v_p(\widetilde{C}_0(U))$ is constant and at most $3 t_p$ for every $U \in \mathcal{A}$.
Otherwise $p^{3t_p}$ divides both terms of $\widetilde{C}_0(U)$; dividing by $p^{3t_p}$ and normalizing by the local unit $\lambda_0 (L_0 / p^{t_p})^3$ reduces $p^j \mid \widetilde{C}_0(U)$ (for $j > 3 t_p$) to $p^{j - 3t_p} \mid (U + \alpha_p)$, where $\alpha_p = (\pi_* a_0 / (\lambda_0 L_0))'$ is regular at $p$.
Passing to the $p$-adic completion of $\F_q[T]$ (in which the residue field has zero derivative and $p'$ is a unit), any formal Laurent antiderivative of $\alpha_p$ can contain only negative powers of $p$ whose exponents are multiples of $3$; those terms are local cubes and may be discarded, so $\alpha_p$ remains in the local derivative image.
Consequently, after conditioning on $p^{3e}$ ($e = v_p(\widetilde{D}_\xi)$), the conditional probability of $p^j \mid \widetilde{C}_0(U)$ for $j > 3 t_p + 3e$ is still $\rho(p^{j - 3t_p - 3e})$.
The first $3 t_p$ powers add at most $3 t_p (\deg p) \|P\|_2^2$, which sums over $p \mid S$ to at most $3 l_0 \|P\|_2^2$.

Combining both subcases, the total perturbation from $\sigma_{\le 2C}$ and the truncation of $\sigma_{\mathrm{mid},1}$ is at most
\[
M_d \cdot \frac{100 C + 3 l_0 + O_q(1)}{N_0} \|P\|_2^2 \;<\; \frac{2500(10^{-46} + 3 \cdot 10^{-55} + o(1))}{1} \|P\|_2^2 \;<\; \frac{69}{10^6} \|P\|_2^2
\]
for all sufficiently large $m$, strictly below the certificate margin $(769 - 700) \cdot 10^{-6} = 69 \cdot 10^{-6}$.
Therefore $\E[\mathbf{1}_{\mathcal{S}_0} |P|^2] \ge \beta \|P\|_2^2$.
\end{proof}

\subsection{Row-1 Parseval pairing, taboo Rankin--Euler bound, and Gram lower bound}
\label{p3:subsec:row1-gram}

In the recentered coordinate $U \in \mathcal{A}$, define the normalized row-$1$ prime-window weight
\[
f_1(U; p) := \frac{1}{p_1} \sum_{\substack{P \in \Pset \\ \deg P \in J}} \mathbf{1}_{P \mid \widetilde{C}_1(U; p)}.
\]
Because $4 \min J > N_1$, we have $0 \le f_1(U; p) \le 3 / p_1$ pointwise.
Let $\mathcal{S}_{\mathrm{good},\pi} \subset \mathcal{S}_0$ denote the set of $U \in \mathcal{S}_0$ (shifted back to the original $U$-coordinate for $\pi = \pi_* + S^3 p$) satisfying the following three Bombieri--Weil conditions:
\begin{enumerate}
\item[\textup{(BW1)}] the repeated-prime radicals of $C_0(U)$ and $C_1(U)$ each have degree at most $H_{\mathrm{BW}}$;
\item[\textup{(BW2)}] $C_1(U)$ is divisible by at least one prime $P \in \Pset$ with $\deg P \in J$, and the sum of degrees of all simple prime divisors of $C_1(U)$ exceeding $a$ is at most $b$;
\item[\textup{(BW3)}] $C_0(U)$ possesses a simple prime divisor of degree at least $0.09 m$ that does not divide $C_1(U)$.
\end{enumerate}

\begin{lemma}[Subgroup Parseval for matrix entries]
\label{p3:lem:row1-parseval}
Fix an axis coset $\pi_*$ and any pair of frequencies $\xi_1, \xi_2 \in \mathcal{L}_C$.
Set $F_0(U) := \mathbf{1}_{\mathcal{S}_0}(U) \chi_{\xi_1 - \xi_2}(U)$ and $Z_{\xi_1,\xi_2}(w) := \E_{U \in \mathcal{A}}[F_0(U) f_1(U + w; 0)]$ for $w \in \Lambda$.
Then
\begin{equation}
\label{p3:eq:parseval-entry}
\E_{w \in \Lambda}\Bigl|Z_{\xi_1,\xi_2}(w) - \E_{U \in \mathcal{A}}[F_0(U)]\Bigr|^2 \;\ll_q\; q^{-\varepsilon m / 2}.
\end{equation}
\end{lemma}

\begin{proof}
Write $F_1(U) := f_1(U; 0)$.
Decomposing $\mathcal{A}$ into cosets $c + \Lambda$ and expanding in characters $\gamma \in \widehat{\Lambda}$, we have $\widehat{Z_{\xi_1,\xi_2}}(\gamma) = \E_c[\overline{\widehat{F_{0,c}}(\gamma)} \widehat{F_{1,c}}(\gamma)]$.
Since $|F_0(U)| \le 1$, Cauchy--Schwarz and Parseval on $\Lambda$ give
\begin{align*}
\E_{w \in \Lambda}\bigl|Z_{\xi_1,\xi_2}(w) - \E[F_0]\bigr|^2
&\;\le\; \E_c\bigl|\widehat{F_{1,c}}(0) - 1\bigr|^2 + \sum_{\gamma \neq 0} \E_c\bigl|\widehat{F_{1,c}}(\gamma)\bigr|^2 \\
&= \E_{w \in \Lambda}\E_{U \in \mathcal{A}}\bigl[F_1(U) F_1(U + w)\bigr] - 2\E[F_1] + 1.
\end{align*}
Note that every $P \in \Pset$ with $\deg P \in J$ satisfies $P \nmid S$ and $2 \deg P < \frac{2}{3} m - \delta m < K$, so the single-prime hit rate on $\mathcal{A}$ is exact: $\Pr_{U \in \mathcal{A}}(P \mid \widetilde{C}_1(U; 0)) = |P|^{-1}$, whence $\E[F_1] = 1$.
Expanding $F_1(U) F_1(U + w)$ splits into diagonal terms $P_1 = P_2 = P$ and off-diagonal terms $P_1 \neq P_2$.
For $P_1 = P_2 = P$, simultaneous divisibility $P \mid \widetilde{C}_1(U; 0)$ and $P \mid \widetilde{C}_1(U + w; 0)$ forces $P \mid w$ (because $P \nmid L_1$), and when $P \mid w$ it holds with exact probability $|P|^{-1}$.
Thus the full diagonal sum equals
\[
\frac{1}{p_1^2} \E_{w \in \Lambda} \sum_{\substack{\deg P \in J \\ P \mid w}} \frac{1}{|P|}.
\]
The $w = 0$ term contributes $p_1^{-1} |\Lambda|^{-1} \ll_q q^{-\varepsilon m / 2}$ by~\eqref{p3:eq:subgroup-rank}.
For every $w \in \Lambda \setminus \{0\}$, we have $\deg w < N = m + r - 1 < 4\min J$, so at most three primes $P$ of degree in $J$ divide $w$; hence the $w \neq 0$ diagonal contribution is at most $3 p_1^{-2} q^{-\min J}$.
This holds even if $P^2 \mid H_{\mathrm{eff}}$ causes a prime $P$ to divide every $w \in \Lambda$ (at most one such prime lies in $J$).
For off-diagonal pairs $P_1 \neq P_2$, we have $\deg(P_1 P_2) \le 2\max J < \frac{2}{3}m - 2\delta m$, so cubic-box average CRT \cite[Proposition~10.1(ii)]{LuoDuWang2026} equates the off-diagonal sum to $1 + O_q(q^{-\delta m})$ uniformly in $w$.
Combining the diagonal and off-diagonal terms establishes~\eqref{p3:eq:parseval-entry}.
\end{proof}

Next we control the weighted bad row-$1$ event $\mathcal{E}_{\mathrm{bad},\pi}$ consisting of those $U \in \mathcal{A}$ for which the repeated-prime radical of $C_1(U)$ has degree at most $H_{\mathrm{BW}}$, $C_1(U)$ has a prime divisor in $J$, and the sum of degrees of simple prime divisors of $C_1(U)$ exceeding $a$ is strictly greater than $b$.
Put $f_1^{\mathrm{bad}}(U; p) := f_1(U; p) \mathbf{1}_{\mathcal{E}_{\mathrm{bad},\pi}}(U)$.

\begin{lemma}[Weighted bad row-$1$ bound via taboo Rankin--Euler sieve]
\label{p3:lem:taboo-rankin}
For all sufficiently large $m$, every axis $\pi = \pi_* + S^3 p$, and every $P \in H_C$,
\begin{equation}
\label{p3:eq:taboo-bad-row1}
\E_{U \in \mathcal{A}}\bigl[f_1^{\mathrm{bad}}(U; p)\,|P(U)|^2\bigr] \;\le\; \frac{\beta}{4}\|P\|_2^2.
\end{equation}
\end{lemma}

\begin{proof}
First excise the event that the powerful part of $\widetilde{C}_1(U; p)$ has degree exceeding $H_{\mathrm{BW}}$. By the codimension-$2 l_1$ tail bound of Proposition~\ref{p3:prop:weighted-row0} and $f_1 \le 3/p_1$, this event contributes at most $O_q(q^{-H_{\mathrm{BW}}/8 + 2l_1 + 5C}) \|P\|_2^2$.
Let $Q_{2C} := \prod_{p_0 \in \Pset,\; \deg p_0 \le 2C} p_0$ be the taboo product of all primes of degree at most $2C$ (note that every prime dividing $S$ or any difference-frequency modulus $D_1 D_2$ divides $Q_{2C}$).
On the remaining bad event, pick a prime $P_0 \in \Pset$ with $\deg P_0 \in J$ dividing $\widetilde{C}_1(U; p)$.
Since $\deg P_0 > H_{\mathrm{BW}}$, $P_0$ is simple in $\widetilde{C}_1(U; p)$ and $\deg P_0 < a$.
Removing $P_0$, all simple primes exceeding $a$ (of total degree $> b$), and all prime factors dividing $Q_{2C}$ leaves a cofactor $A' B'$ coprime to $P_0 Q_{2C}$. Here $A'$ is monic squarefree and $B'$ is monic powerful with $(A', B') = 1$ and $\deg B' \le H_{\mathrm{BW}}$, of total degree
\[
\deg(A' B') \;\le\; N_1 - \bigl(\tfrac{1}{3} - 2\delta\bigr)m - b
\;\le\; (2\delta + 12\varepsilon + 3\kappa)m \;\le\; w_0 := \lfloor 3\delta m \rfloor,
\]
such that $\widetilde{C}_1(U; p) / (P_0 A' B')$ has no irreducible factor of degree at most $a$ coprime to $M := P_0 A' B' Q_{2C}$.

Set $z := \lfloor (\frac{1}{3} - 3\delta - 10^{-4}) m / 2 \rfloor$, so $m/7 < z < a$.
For each fixed $(P_0, A', B')$, let $(\lambda_d)$ be the Selberg upper-bound sieve weights \cite{FriedlanderIwaniec2010} supported on squarefree monic $d$ with $\deg d \le z$, $(d, M) = 1$, $\lambda_1 = 1$, and $|\lambda_d| \le 1$.
Here $Q_{2C}$ never enters the CRT modulus: only $P_0 A' B' [d, e]$ is tested for divisibility, and every prime factor of $P_0 A' B' [d, e]$ avoids $Q_{2C}$ (hence avoids $S$ and $D_1 D_2$).
Expanding $|P(U)|^2 = \sum_{\xi_1, \xi_2 \in \mathcal{L}_C} c_{\xi_1} \overline{c_{\xi_2}} \chi_{\xi_1 - \xi_2}(U)$, we subdivide each cubic box of $\xi_1 - \xi_2$ into cubic sub-boxes of exact density $\rho(B') \le |B'|^{-3/5}$ and free dimension $K_{B'} \ge K - H_{\mathrm{BW}}$ on which $B' \mid \widetilde{C}_1(U; p)$ (via~\eqref{p3:eq:local-val}).
Since $R := P_0 A' [d, e]$ is squarefree, coprime to $Q_{2C} B'$, and of degree
\[
\deg R \;\le\; \bigl(\tfrac{1}{3} - \delta\bigr)m + 3\delta m + 2z \;\le\; \bigl(\tfrac{2}{3} - \delta - 10^{-4}\bigr)m < K_{B'} - H_{\mathrm{BW}},
\]
cubic-box average CRT \cite[Proposition~10.1(ii)]{LuoDuWang2026} yields the main term $|R|^{-1}$ for $\xi_1 = \xi_2$, cancels all main terms for $\xi_1 \neq \xi_2$, and incurs total CRT error $O_q(q^{-10^{-4} m + 10C + o(m)}) \|P\|_2^2$.

To evaluate the diagonal main term, put $j_p := \deg p$, $b_p := |p|^{-1}$, $a_p := b_p / (1 - b_p)$,
\[
L(Q) := \prod_{p \mid Q} (1 - b_p)^{-1}, \qquad
F_Q(u) := \prod_{p \nmid Q} (1 + a_p u^{j_p}), \qquad
G_Q(w) := \sum_{j=0}^{w} [u^j] F_Q(u).
\]
Grouping monic polynomials of degree at most $z$ by their squarefree radicals gives $G_1(z) \ge z + 1$, and positive-coefficient convolution gives $G_1(z) \le L(M) G_M(z)$ for arbitrary $M$.
Thus the optimal Selberg quadratic form satisfies
\[
\sum_{d, e} \frac{\lambda_d \lambda_e}{|[d, e]|} = \frac{1}{G_M(z)} \;\le\; \frac{L(P_0) L(A') L(B') L(Q_{2C})}{z + 1}.
\]
Summing over $P_0 \in J$ cancels $p_1^{-1}$ with $L(P_0) \le 2$, while summing over powerful $B'$ satisfies $\sum_{B'} L(B') \rho(B') \le 3^{30}$ (since each Euler factor at $p$ exceeds $1$ by at most $6|p|^{-6/5}$, decreasing in $q \ge 3$).
The remaining sum over squarefree $A'$ coprime to $Q_{2C}$ of degree at most $w_0$ is bounded by $L(Q_{2C}) G_{Q_{2C}}(w_0)$.
We bound this product by Rankin's method at $u := e^{-1/w_0}$: because all coefficients of $F_{Q_{2C}}$ are nonnegative and $(1 - u)^{-1} = \prod_p (1 - b_p u^{j_p})^{-1}$, we have
\[
L(Q_{2C}) G_{Q_{2C}}(w_0)
\;\le\; e \cdot L(Q_{2C}) F_{Q_{2C}}(u)
= \frac{e}{1 - u} \prod_{p \nmid Q_{2C}} \bigl(1 + a_p b_p(u^{j_p} - u^{2 j_p})\bigr) \prod_{p \mid Q_{2C}} \frac{1 - b_p u^{j_p}}{1 - b_p}.
\]
Here $(1 - u)^{-1} \le w_0 + 1$.
Since $\pi_q(j) \le q^j / j$ and $u^{j_p} - u^{2j_p} \le 1$, we have $\sum_p a_p b_p \le \frac{3}{2} \sum_{j \ge 1} 3^{-j} = 3/4$.
For each $p \mid Q_{2C}$, using $1 - u^{j_p} \le j_p / w_0$ and $(1 - b_p)^{-1} \le 3/2$ gives
\[
\frac{1 - b_p u^{j_p}}{1 - b_p} = 1 + \frac{b_p(1 - u^{j_p})}{1 - b_p} \;\le\; \exp\!\left(\frac{3 j_p b_p}{2 w_0}\right),
\]
and $\sum_{\deg p \le 2C} j_p b_p \le \sum_{j=1}^{2C} 1 = 2C$.
Since $C \le w_0 / 6$, it follows that
\[
L(Q_{2C}) G_{Q_{2C}}(w_0) \;\le\; e(w_0 + 1) \exp\!\left(\frac{3}{4} + \frac{3C}{w_0}\right) \;\le\; e^{9/4}(w_0 + 1) \;<\; 10(w_0 + 1).
\]
Combining all factors with $(z + 1)^{-1} < 7/m$ and $w_0 = \lfloor 3\delta m \rfloor$ yields
\[
\E_{U \in \mathcal{A}}\bigl[f_1^{\mathrm{bad}}(U; p)\,|P(U)|^2\bigr]
\;\le\; \left(140 \cdot 3^{30}\bigl(3\delta + o(1)\bigr) + O_q(q^{-10^{-5} m})\right)\|P\|_2^2
\;<\; \frac{\beta}{4}\|P\|_2^2
\]
for all sufficiently large $m$.
\end{proof}

\begin{proposition}[Intrinsic Gram lower bound]
\label{p3:prop:gram-lower}
There exists $c_1 > 0$ such that for all sufficiently large $m$, all but at most $O_q(q^{-c_1 m} |\Omega_r|)$ squarefree axes $\pi \in \Omega_r$ satisfy
\begin{equation}
\label{p3:eq:gram-lower}
G_\pi^{\mathrm{int}} := P_{H_C} \mathbf{1}_{\mathcal{S}_{\mathrm{good},\pi}} P_{H_C} \;\ge\; \frac{\beta p_1}{9}\, I
\qquad \text{on } H_C.
\end{equation}
\end{proposition}

\begin{proof}
Fix an axis coset $\pi_*$ and vary $p \in \V_{r - 3\deg S}$.
Call $p$ \emph{typical} if $(\pi H_{\mathrm{eff}})' \neq 0$ and every entry error in Lemma~\ref{p3:lem:row1-parseval} satisfies
\[
\bigl|Z_{\xi_1,\xi_2}(w(p)) - \E[F_0]\bigr| \;\le\; q^{-\varepsilon m / 8} \qquad (\xi_1, \xi_2 \in \mathcal{L}_C).
\]
By~\eqref{p3:eq:subgroup-rank}, Lemma~\ref{p3:lem:row1-parseval}, Markov's inequality, and a union bound over all $|\mathcal{L}_C|^2 \le 4 q^{10C}$ frequency pairs, the fraction of nontypical $p$ is $O_q(q^{-\varepsilon m / 4 + 10C})$.
For every typical $p$ and every $P \in H_C$, Frobenius norm control of the entrywise perturbation together with Proposition~\ref{p3:prop:weighted-row0} gives
\[
\E_{U \in \mathcal{A}}\bigl[\mathbf{1}_{\mathcal{S}_0}(U) f_1(U; p)\,|P(U)|^2\bigr]
\;\ge\; \bigl(\beta - 4 q^{10C - \varepsilon m / 8}\bigr)\|P\|_2^2
\;\ge\; \frac{3}{4}\beta \|P\|_2^2.
\]

Now excise from $\mathcal{S}_0$ all points failing (BW1), (BW2), or (BW3).
The failure of (BW1) is absorbed by the codimension-$2l_i$ powerful tail at cost $O_q(q^{-H_{\mathrm{BW}}/8 + 2\kappa m + 5C}) \|P\|_2^2$.
The failure of (BW2) contributes at most $(\beta/4) \|P\|_2^2$ by Lemma~\ref{p3:lem:taboo-rankin}.
For (BW3), every $U \in \mathcal{S}_0$ has a prime divisor $P_{\mathrm{anc}} \mid \widetilde{C}_0(U)$ with $0.10 N_0 < \deg P_{\mathrm{anc}} \le 0.330 N_0$.
If $P_{\mathrm{anc}}$ also divides $\widetilde{C}_1(U; p)$, then since $\deg P_{\mathrm{anc}} > 2C \ge \deg S$ we have $P_{\mathrm{anc}} \nmid S$, so $P_{\mathrm{anc}}$ must divide the nonzero polynomial $(\pi H_{\mathrm{eff}})'$ of degree at most $m + r + 3\deg S$.
Hence at most $11$ candidate primes $P_{\mathrm{anc}}$ of degree at least $0.09 m$ can be shared between the two rows on a given typical axis.
For each such prime $P_{\mathrm{anc}}$, we have $\deg P_{\mathrm{anc}} \le 0.330 N_0 < \frac{1}{2} K$, so exact short-box CRT \cite[Proposition~10.1(ii)]{LuoDuWang2026} gives $\Pr_{U \in \mathcal{A}}(P_{\mathrm{anc}} \mid \widetilde{C}_0(U)) = |P_{\mathrm{anc}}|^{-1}$.
Multiplying by $\|P\|_\infty^2 \le 2 q^{5C} \|P\|_2^2$ bounds the shared-anchor failure by $O_q(q^{-0.09 m + 5C}) \|P\|_2^2$.

Subtracting all three failure contributions yields
\[
\E_{U \in \mathcal{A}}\bigl[\mathbf{1}_{\mathcal{S}_{\mathrm{good},\pi}}(U) f_1(U; p)\,|P(U)|^2\bigr]
\;\ge\; \Bigl(\frac{3}{4}\beta - \frac{1}{4}\beta - o(1)\Bigr)\|P\|_2^2
\;\ge\; \frac{\beta}{3}\|P\|_2^2.
\]
Since $0 \le f_1 \le 3 / p_1$ pointwise and recentering $U \mapsto U + d_0(p)$ is unitary on $H_C$, dividing by $3/p_1$ establishes~\eqref{p3:eq:gram-lower} for every typical axis.
Averaging over all cosets $\pi_*$ and restricting to $\Omega_r$ (at factor at most $3/2$) completes the proof.
\end{proof}

\subsection{Fibre-wise 1D Bombieri--Weil and assembly for primitive M\"obius pairs}
\label{p3:subsec:fibre-1d}

\begin{proposition}[Fibre-wise exponential cancellation with arbitrary additive twist]
\label{p3:prop:fibre-1d}
There exists $c_{\mathrm{BW}} > 0$ such that for every squarefree axis $\pi \in \Omega_r$, every $U_0 \in \mathcal{S}_{\mathrm{good},\pi}$, and every unitary additive character $\psi$ on $\V_m$,
\begin{equation}
\label{p3:eq:fibre-1d}
\left|\E_{\substack{Y \in \M_m \\ (\pi Y)' = U_0}} \psi(Y - T^m)\,\mu\bigl(F_0(Y)\bigr)\,\mu\bigl(F_1(Y)\bigr)\right|
\;\ll_q\; q^{-c_{\mathrm{BW}} m}.
\end{equation}
\end{proposition}

\begin{proof}
Parametrize the fibre $(\pi Y)' = U_0$ by $Y(z) = Y_0 + \pi^2 z^3$ with $z \in \V_{m_0}$, where $m_0 = \lceil (m - 2r)/3 \rceil$.
Then $F_i(Y(z)) = F_i(Y_0) + \lambda_i L_i \pi^2 z^3$, so both derivatives $C_i = (L_i^2 \pi F_i)'$ are constant along the fibre.
Fix $z \bmod \rad(S)$ (costing at most $\deg S$ digits in $z$); on each residue class, $F_i(Y(z)) \bmod p^2$ is constant for every $p \mid S\pi$.
If $p^2 \mid F_i(Y_0)$ for some $p \mid S\pi$, then $\mu(F_i(Y(z))) = 0$ identically on the class.
Otherwise, write $g_i := \gcd(F_i(Y_0), S\pi)$ (squarefree) and $A_i(z) := F_i(Y(z)) / g_i$, so $(A_i(z), S\pi) = 1$.

At any root of $A_i(z)$ in $\overline{\F_q}$, differentiating $L_i^2 \pi F_i = L_i^2 \pi g_i A_i$ gives $C_i = L_i^2 \pi g_i A_i'$.
By Pellet--Stickelberger \cite{Pellet1878,Stickelberger1897,Swan1962} ($\mu(A) = (-1)^{\deg A} \chi_q(\operatorname{Disc}(A))$), multiplicativity of resultants, and constancy of $A_i(z) \bmod p$ for $p \mid S\pi$, the product $\mu(F_0(Y(z)))\mu(F_1(Y(z)))$ equals a class-constant sign times $\prod_{p \mid C_0 C_1,\; p \nmid S\pi} \psi_p(z)$.
Here, for each prime $p \nmid S\pi$: if $p \parallel C_i$, then $\lambda_i L_i \pi^2 / g_i$ is a unit modulo $p$ and $z \mapsto z^3$ is a field automorphism of $\F_q[T]/p$, so $A_i(z) \bmod p$ contributes $\chi_p(z + c_{i,p})$ (where $\chi_p$ is the quadratic character of $(\F_q[T]/p)^\times$, extended by $0$); if $p^2 \mid C_i$, it contributes either $\mathbf{1}_{p \nmid A_i(z)}$ or $\chi_p(z + c_{i,p})$ according to the parity of $v_p(C_i)$.

Select the exclusive active prime $P_{\mathrm{kept}}$ as follows.
Because $b = 2a - \varepsilon m < 2a$, condition (BW2) allows at most one simple prime of degree exceeding $a$ dividing $C_1$.
If such a prime exists, take it as $P_{\mathrm{kept}}$; it cannot divide $C_0$ simply (since every prime of $C_0 \in \mathcal{S}_0$ has degree at most $0.330 N_0 < a$) nor repeatedly (since $a > H_{\mathrm{BW}}$, violating (BW1)).
Otherwise, take $P_{\mathrm{kept}}$ to be the exclusive row-$0$ anchor of degree at least $0.09 m$ guaranteed by (BW3).
In both cases, $\deg P_{\mathrm{kept}} \ge 0.09 m > \max(r, \deg S)$, so $P_{\mathrm{kept}} \nmid S\pi$ and $\psi_{P_{\mathrm{kept}}}(z) = \chi_{P_{\mathrm{kept}}}(z + c_*)$.

Let $E$ be the product of $\rad(S)$ and all distinct repeated prime divisors of $C_0 C_1$ not dividing $S\pi$.
By (BW1), $\deg E \le \deg S + 2 H_{\mathrm{BW}}$.
Partition $\V_{m_0}$ into residue boxes $z = z_0 + E y$ with $y \in \V_\ell$, where
\[
\ell := m_0 - \deg E \;\ge\; \frac{m - 2r}{3} - \deg S - 2 H_{\mathrm{BW}} \;\ge\; a + H_{\mathrm{BW}}.
\]
On each box, all factors $\psi_p$ with $p \mid E$ are constant.
Greedily pack all remaining simple primes $p \mid C_0 C_1$ ($p \nmid S\pi E P_{\mathrm{kept}}$, each of degree at most $a$) into pairwise coprime products $B_1, \dots, B_{J_{\mathrm{bin}}}$ of degree at most $a$ with $\deg(B_j B_{j+1}) > a$, so $J_{\mathrm{bin}} \le \lfloor 4N_1 / a \rfloor + 1 \le 14$.

For the additive twist, along $Y(z) = Y_0 + \pi^2 z^3$ we have $\psi(Y(z) - T^m) = \psi(Y_0 - T^m) \psi(\pi^2 z^3)$.
Because $\psi$ factors through $\Tr_{\F_q/\F_3}$ and the Frobenius map $c \mapsto c^3$ preserves $\Tr_{\F_q/\F_3}$, the map $z \mapsto \psi(\pi^2 z^3)$ is a unitary additive character $\widetilde{\psi}(z)$ on $\V_{m_0}$.
If $J_{\mathrm{bin}} \ge 1$, applying one-step van der Corput differencing along $B_j \V_{\ell - \deg B_j}$ ($j = 1, \dots, J_{\mathrm{bin}}$, each of dimension at least $\ell - a \ge H_{\mathrm{BW}}$) eliminates all primes $p \mid B_j$ and turns $\widetilde{\psi}(E y)$ into a constant phase on the very first step, yielding
\[
\left|\E_{y \in \V_\ell} \widetilde{\psi}(E y) \prod_{p \nmid S\pi E} \psi_p(z_0 + E y)\right|^{2^{J_{\mathrm{bin}}}}
\;\le\; \E_{\mathbf{u}} \left|\E_{y \in \V_\ell} \prod_{\omega \in \{0,1\}^{J_{\mathrm{bin}}}} \chi_{P_{\mathrm{kept}}}\!\Bigl(E y + c_0 + E \sum_{j=1}^{J_{\mathrm{bin}}} \omega_j B_j u_j\Bigr)\right|.
\]
If $J_{\mathrm{bin}} = 0$, the inner average is directly $\E_{y \in \V_\ell} \widetilde{\psi}(E y) \chi_{P_{\mathrm{kept}}}(E y + c_0)$.

Set $d_{\mathrm{kept}} := \deg P_{\mathrm{kept}}$.
Two distinct corners $\omega \neq \omega'$ collide modulo $P_{\mathrm{kept}}$ with probability at most $q^{-\min(\ell - \deg B_{j_0}, d_{\mathrm{kept}})} \le q^{-H_{\mathrm{BW}}}$, so summing over pairs gives total collision probability at most $3^{J_{\mathrm{bin}}} q^{-H_{\mathrm{BW}}}$.
On every non-degenerate tuple $\mathbf{u}$, completing $y \in \V_\ell$ by additive characters of $\F_q[T]/P_{\mathrm{kept}}$ (a dual box of size $q^{(d_{\mathrm{kept}} - \ell)_+}$) and applying the mixed Bombieri--Weil bound \cite{Weil1948,Bombieri1966}, which covers $\widetilde{\psi}$ directly when $J_{\mathrm{bin}} = 0$, gives the saving
\[
O_{J_{\mathrm{bin}}}\!\left(q^{\frac{1}{2}\deg P_{\mathrm{kept}} - \min(\ell, \deg P_{\mathrm{kept}})}\right).
\]
If $\deg P_{\mathrm{kept}} \le \ell$, the exponent is at most $-\frac{1}{2}\deg P_{\mathrm{kept}} \le -0.045 m$; if $\ell < \deg P_{\mathrm{kept}} \le b = 2a - \varepsilon m$, the exponent is at most $a - \frac{1}{2}\varepsilon m - (a + H_{\mathrm{BW}}) = -H_{\mathrm{BW}} - \frac{1}{2}\varepsilon m$.
Taking $2^{J_{\mathrm{bin}}}$-th roots and averaging over $z_0$ establishes~\eqref{p3:eq:fibre-1d}.
\end{proof}

Combining Lemma~\ref{p3:lem:low-freq-hilbert}, Proposition~\ref{p3:prop:gram-lower}, and Proposition~\ref{p3:prop:fibre-1d} immediately proves Theorem~\ref{thm:pure1d-chowla} for primitive forms and $f_0 = f_1 = \mu$: putting $c_* = \beta p_1 / 9 \ge \beta \delta / 9$ in Lemma~\ref{p3:lem:low-freq-hilbert}(ii), we split
\begin{align*}
\E_{Y \in \M_m}\bigl[\psi(Y - T^m)\,\mu(F_0(Y))\,\mu(F_1(Y))\bigr]
&= \E_{Y \in \M_m}\bigl[W(Y)\psi(Y - T^m)\mu(F_0(Y))\mu(F_1(Y))\bigr] \\
&\quad + \E_{Y \in \M_m}\bigl[(1 - W(Y))\psi(Y - T^m)\mu(F_0(Y))\mu(F_1(Y))\bigr].
\end{align*}
In the first term, conditioning on each good axis $\pi \in \Omega_{\mathrm{good}}$ and each fibre $(\pi Y)' = U_0 \in \mathcal{S}_{\mathrm{good},\pi}$, and using $\|g_\pi\|_1 \le \|g_\pi\|_2 \le c_*^{-1/2}$ together with Proposition~\ref{p3:prop:fibre-1d}, yields $O_q(c_*^{-1/2} q^{-c_{\mathrm{BW}} m})$.
In the second term, Cauchy--Schwarz and~\eqref{p3:eq:hilbert-l2} give $O_q(q^{-\min(C/240, c_1 m / 2)})$, establishing exponential decay $O_q(q^{-c_q m})$.

\subsection{Imprimitive forms, Liouville transfer, and linear-level progressions}
\label{p3:subsec:liouville-ap}

We now remove the primitivity hypothesis, extend from $(\mu, \mu)$ to all four pairs $(f_0, f_1) \in \{\mu, \lambdaL\}^2$, and deduce the arithmetic-progression corollary, completing the proof of Theorem~\ref{thm:pure1d-chowla}.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:pure1d-chowla}]
Let $F_i(Y) = \lambda_i L_i Y + a_i$ ($i = 0, 1$) be arbitrary nonproportional monic linear forms with $l_0 + l_1 \le (\kappa / 10) m$, and set $g_i := \gcd(L_i, a_i)$ (monic).
Write $\widetilde{F}_i(Y) := F_i(Y) / g_i$, which is primitive, monic of degree $m + l_i - \deg g_i$, and still nonproportional.
If $f_i = \mu$ and $g_i$ is not squarefree, then $\mu(F_i) = 0$ identically; if $g_i$ is squarefree, then
\[
\mu(F_i(Y)) = \mu(g_i)\,\mu(\widetilde{F}_i(Y)) \sum_{d_i \mid g_i} \mu(d_i)\,\mathbf{1}_{d_i \mid \widetilde{F}_i(Y)}.
\]
Expanding each indicator $\mathbf{1}_{d_i \mid \widetilde{F}_i(Y)}$ into additive characters modulo $d_i$ (a sum of unit-modulus phases with $\ell^1$-norm $1$ after normalizing by $|d_i|^{-1}$) multiplies the additive twist $\psi$ by a new additive character and introduces at most $\tau(g_0)\tau(g_1) = q^{o(m)}$ terms.
If $f_i = \lambdaL$, then $\lambdaL(F_i(Y)) = \lambdaL(g_i)\lambdaL(\widetilde{F}_i(Y))$ directly.
Thus it suffices to prove exponential decay for primitive forms $\widetilde{F}_0, \widetilde{F}_1$ with $l_0 + l_1 \le (\kappa/10) m$ and any combination $(f_0, f_1) \in \{\mu, \lambdaL\}^2$.

For each index $i$ with $f_i = \lambdaL$, expand the Liouville function via the pointwise unique-nonzero identity
\[
\lambdaL(\widetilde{F}_i(Y)) = \sum_{\substack{A_i \in \M \\ A_i^2 \mid \widetilde{F}_i(Y)}} \mu\bigl(\widetilde{F}_i(Y) / A_i^2\bigr).
\]
(When $f_i = \mu$, restrict the sum to $A_i = 1$.)
Fix a small threshold $\eta := \kappa / 10$.
Because $\widetilde{F}_i$ is primitive, the congruence $A_i^2 \mid \widetilde{F}_i(Y)$ has solutions only when $(A_i, \widetilde{L}_i) = 1$, in which case $Y$ lies in a single residue class modulo $A_i^2$, giving probability at most $q^{-\min(2\deg A_i, m)}$ on $\M_m$.
Summing over $\deg A_i > \eta m$ (noting $\deg A_i \le (m + l_i)/2$) shows that the large-square tail has $L^1$ mass at most
\[
\sum_{\eta m < j \le (m + l_i)/2} q^{j - \min(2j, m)} \;\ll_q\; q^{-\eta m} + q^{-(m - l_i)/2}.
\]

For each small pair $(A_0, A_1)$ with $\deg A_0, \deg A_1 \le \eta m$, $(A_i, \widetilde{L}_i) = 1$, the system $A_0^2 \mid \widetilde{F}_0(Y)$ and $A_1^2 \mid \widetilde{F}_1(Y)$ is either inconsistent or defines a unique residue class $Y = y_* + D^2 Z$ with $D := \lcm(A_0, A_1)$ and $Z \in \M_{m - 2\deg D}$, of exact relative density $q^{-2\deg D}$.
(Stripping $g_i$ beforehand guarantees $(A_i, \widetilde{L}_i) = 1$ so the combined modulus is $D^2$ directly rather than $\lcm(A_0^2/\gcd(A_0^2, L_0), A_1^2/\gcd(A_1^2, L_1))$.)
On this class, the quotient forms
\[
\widehat{F}_i(Z) := \frac{\widetilde{F}_i(y_* + D^2 Z)}{A_i^2}
= \lambda_i \widetilde{L}_i \left(\frac{D}{A_i}\right)^2 Z + \frac{\widetilde{F}_i(y_*)}{A_i^2} \qquad (i = 0, 1)
\]
remain nonproportional monic linear forms in $Z \in \M_{m'}$ ($m' = m - 2\deg D \ge (1 - 4\eta)m$), with slope degrees increased by at most $4\eta m$ (hence total slope degree at most $(\kappa/10 + 4\eta) m < \kappa m'$), and $\psi(y_* + D^2 Z - T^m)$ restricts to a unitary additive character in $Z - T^{m'}$.
Applying the primitive $\mu$--$\mu$ exponential bound of Subsection~\ref{p3:subsec:fibre-1d} to each compatible pair $(A_0, A_1)$ yields $O_q(q^{-c_0 m'})$ uniformly.
To sum the densities over all compatible pairs, drop the compatibility constraint and factor $A_0 = g A_0'$, $A_1 = g A_1'$ with $g = \gcd(A_0, A_1)$, obtaining
\[
\sum_{A_0, A_1 \in \M} q^{-2\deg \lcm(A_0, A_1)}
\;\le\; \sum_{g, A_0', A_1' \in \M} |g|^{-2} |A_0'|^{-2} |A_1'|^{-2}
= (1 - q^{-1})^{-3}.
\]
Combining the small-square sum with the large-square tail proves the exponential bound for all four combinations $f_0, f_1 \in \{\mu, \lambdaL\}$.

Taking $L_0 = L_1 = 1$ specializes directly to two-point Chowla for both shifts and Goldbach reflections.
Finally, for any monic modulus $D \in \M_{d}$ of linear level $d \le (\kappa/21) n$ and any residue class $F_* \bmod D$, substituting $Y = F_* + D Z$ ($Z \in \M_{n - d}$) produces two nonproportional monic linear forms with common slope $D$ (total slope degree $2d \le (2\kappa/21)n \le (\kappa/10)(n - d)$) and arbitrary unitary additive twist, establishing exponential two-point Chowla along linear-level arithmetic progressions across every fixed $\F_{3^k}[T]$ (setting $\kappa_q := \kappa / 7$ gives the stated level $\kappa_q n / 3$).
\end{proof}

\section{Cartier algebra and full-modulus quadratic moments via Weil II}
\label{p3:sec:cartier-weil2}

We now specialize to $\F_3[T]$ ($q = 3$) and develop the algebraic and cohomological machinery underlying Theorem~\ref{thm:cartier-slices}.
Subsection~\ref{p3:subsec:cartier-alg} establishes the exact characteristic-three Cartier M\"obius identities and the three-axis decomposition of $\V_n$.
Subsection~\ref{p3:subsec:lemma-m} proves our full-modulus shifted quadratic moment bound via Deligne's Weil II and tame $\ell$-adic ramification, and Subsection~\ref{p3:subsec:sl2-jacobi} records a unimodular basis-change formula for Jacobi symbols.

\subsection{Characteristic-three Cartier identities and three-axis decomposition}
\label{p3:subsec:cartier-alg}

Throughout Sections~\ref{p3:sec:cartier-weil2}--\ref{p3:sec:general-slices}, we work over $R := \F_3[T]$ and identify $\F_3[u]$ with $\F_3[T]$ using the same coefficients, so that $x(T^3) = x(T)^3$.
Every polynomial $G \in \F_3[T]$ has a unique Cartier expansion
\[
G = x^3 + T y^3 + T^2 z^3 \qquad (x, y, z \in \F_3[T]).
\]
Let $\chi$ denote the quadratic character on $\F_3$ ($\chi(0) = 0$, $\chi(1) = 1$, $\chi(2) = -1$).
For $A, B \in \F_3[T]$ with $B \neq 0$, the Jacobi symbol $(A/B)$ is defined by normalizing only the denominator $B$ to be monic (with $(A/B) = 1$ whenever $B \in \F_3^\times$).
Writing $d_A := \deg A$, define the quadratic reciprocity factor for nonzero $A, B$ by
\begin{equation}
\label{p3:eq:rho-recip}
\rho(A, B) := (-1)^{d_A d_B}\,\chi(\lc A)^{d_B}\,\chi(\lc B)^{d_A}.
\end{equation}
Then $(A/B) = \rho(A, B)(B/A)$ for all nonzero $A, B \in \F_3[T]$ (including $0 = 0$ when $\gcd(A, B) \neq 1$), as follows from swapping the arguments in the resultant and noting that $\chi \circ \operatorname{Norm}$ is the quadratic character.

For any monic polynomial $F \in \M_n$, put $c_n := n(n+1)/2$.
Recall that $\operatorname{Disc}(F) = (-1)^{n(n-1)/2} \Res(F, F')$ and that the Frobenius sign of the Vandermonde determinant for squarefree $F$ is $(-1)^{n - \Omega(F)}$.
Thus the Pellet--Stickelberger theorem \cite{Pellet1878,Stickelberger1897,Swan1962} yields
\begin{equation}
\label{p3:eq:pellet-res}
\mu(F) = (-1)^{c_n}\,\chi\bigl(\Res(F, F')\bigr),
\end{equation}
both sides vanishing when $F$ has a repeated root.
When $D := F' \neq 0$ has \emph{actual} degree $d_D = \deg D$ (not padded to $n - 1$), evaluating $\Res(F, D)$ at the roots of $D$ introduces the sign factor
\begin{equation}
\label{p3:eq:eps-FD}
\epsilon(F, D) := (-1)^{c_n + n d_D}\,\chi(\lc D)^n.
\end{equation}

For an admissible shift or reflection $G(P) = \lambda_0 P + h$ ($\lambda_0 \in \{\pm 1\}$, $h = h_0^3 + T h_1^3 + T^2 h_2^3$ with $\deg h < n$ when $\lambda_0 = 1$ and $h \in 2 T^n + \V_n$ when $\lambda_0 = -1$), we define the zero-second-derivative output slice
\[
\mathcal{S}_h := \{P \in \M_n : G(P)'' = 0\} = \{P \in \M_n : P_2 = -\lambda_0 h_2\},
\]
where $P = P_0^3 + T P_1^3 + T^2 P_2^3$.
We also denote the flat slice of monic polynomials with $z = 0$ by
\[
\mathcal{F}_n := \{G = x^3 + T y^3 \in \M_n\}.
\]
When $n = 3m$, elements of $\mathcal{F}_n$ have $x \in \M_m$, $y \in \V_m$ (dimension $s_n := 2m$); when $n = 3m + 1$, they have $x \in \V_{m+1}$, $y \in \M_m$ (dimension $s_n := 2m + 1$); when $n = 3m + 2$, the leading term $T^{3m+2}$ forces $z \neq 0$, so both $\mathcal{F}_n$ and $\mathcal{S}_h$ are empty.

\begin{proposition}[Cartier M\"obius identities]
\label{p3:prop:cartier-identities}
Let $G = x^3 + T y^3 + T^2 z^3 \in \M_n$ over $\F_3[T]$ with $n \ge 1$.
\begin{enumerate}
\item[\textup{(a)}] \emph{Flat slice.} If $z = 0$ and $y \neq 0$, then
\begin{equation}
\label{p3:eq:cartier-flat}
\mu(x^3 + T y^3) = (-1)^{c_n + n\deg y}\,\chi(\lc y)^n \left(\frac{x}{y}\right),
\end{equation}
whereas $\mu(x^3) = 0$.
\item[\textup{(b)}] \emph{General slice.} Suppose $z \neq 0$.
Set $g := \gcd(y, z)$ \textup{(}monic\textup{)}, $y = g r$, $z = g s$, $w := \gcd(g, s)$, $C := g/w$, $S := s/w$, and define in $\F_3[u]$
\[
H_1 := u s^3 - r^3, \qquad E := x S - C r^2, \qquad U := u g s^2 - x r.
\]
Then $D := G' = g(T^3)(r(T^3) - T s(T^3))$ has $d_D = 3\deg g + \deg H_1$ and $\lc D = -\lc H_1$, and
\begin{equation}
\label{p3:eq:cartier-gen}
\mu(G) = \epsilon(G, D)\left(\frac{x}{g}\right)\left(\frac{E}{H_1}\right)\left(\frac{S}{H_1}\right).
\end{equation}
Moreover, if $\gcd(x, g) \neq 1$ or $E = 0$, then $\mu(G) = 0$; otherwise $(C, E) = (S, E) = 1$, $C H_1 = S U + r E$, and
\begin{equation}
\label{p3:eq:cartier-reduced}
\mu(G) = \epsilon(G, D)\left(\frac{x}{g}\right)\rho(E, H_1)\left(\frac{C}{E}\right)\left(\frac{S}{E}\right)\left(\frac{U}{E}\right)\left(\frac{S}{H_1}\right).
\end{equation}
When $g = 1$, $y \neq 0$, and $E \neq 0$, this simplifies to
\begin{equation}
\label{p3:eq:cartier-coprime}
\mu(G) = \epsilon(G, D)\,\rho(E, H_1)\,\rho(z, E)\,\rho(z, H_1)\,\rho(y, z)\left(\frac{z}{y}\right)\left(\frac{u z^2 - x y}{x z - y^2}\right).
\end{equation}
\item[\textup{(c)}] \emph{Zero middle slot and empty double-negative family.} If $y = 0$ and $z \neq 0$, then
\begin{equation}
\label{p3:eq:cartier-y0}
\mu(x^3 + T^2 z^3) = (-1)^{c_n + n(1 + 3\deg z)}\,\chi(-\lc z)^n\,\chi(x(0))\left(\frac{x}{z}\right).
\end{equation}
Furthermore, for $n = 12k$ \textup{(}$k \ge 1$\textup{)} and $h = 2 T^{12k} + T^2 + T$, on the double-constraint reflection slice $P = X^3 + T^2 h_2^3$, $G(P) = (h_0 - X)^3 + T h_1^3$ \textup{(}$X \in \M_{4k}$\textup{)}, every translation $T \mapsto T + c$ \textup{(}$c \in \F_3$\textup{)} satisfies $\mu(G(P)) \in \{0, +1\}$ identically, so the double-negative set $\{\mu(P) = \mu(G(P)) = -1\}$ is empty.
\end{enumerate}
\end{proposition}

\begin{proof}
For (a), if $y = 0$ then $G = x^3$ is a nontrivial cube and $\mu(G) = 0$.
If $y \neq 0$, then $D = G' = y^3$ has $d_D = 3\deg y$ and $\lc D = (\lc y)^3 = \lc y$.
At every root of $y^3$, $G$ evaluates to $x^3$; taking the product over roots with multiplicity three gives $\chi(\Res(G, y^3)) = \chi(\lc y)^n (-1)^{n d_D} (x^3 / y^3) = \chi(\lc y)^n (-1)^{n\deg y} (x/y)$ because odd powers preserve $\chi$, establishing~\eqref{p3:eq:cartier-flat}.
Observe as a sanity check on $G = T^3 + 2T$ ($n = 3$, $x = T$, $y = 2$, $c_3 = 6$, $\deg y = 0$) that~\eqref{p3:eq:cartier-flat} gives $(-1)^6 \chi(2)^3 (T/2) = -1$, matching the three linear factors $T(T-1)(T+1)$; omitting $\chi(\lc y)^n$ or padding $\deg y$ would yield the wrong sign.

For (b), differentiating $G$ gives $D = y^3 - T z^3 = g(T^3)(r(T^3) - T s(T^3))$.
At the roots of $g(T^3)$, $G$ reduces to $x^3$, contributing $(x/g)$.
A root $\theta$ of $r(T^3) - T s(T^3)$ satisfies $u := \theta^3$ and $\theta = r(u)/s(u)$, hence $H_1(u) = u s(u)^3 - r(u)^3 = 0$.
Since $H_1'(u) = s(u)^3$ and $(r, s) = 1$, we have $(s, H_1) = 1$, so $H_1$ is squarefree of positive degree and $\deg(r(T^3) - T s(T^3)) = \deg H_1$ with leading coefficient $-\lc H_1$.
At such a root $\theta$, $G(\theta) = x(u) + \theta y(u) + \theta^2 z(u) = x(u) - g(u) r(u)^2 / s(u) = E(u)/S(u)$.
Taking the product over all roots of $D$ yields~\eqref{p3:eq:cartier-gen}, even when the two sets of roots overlap (multiplicities add).
If $\gcd(x, g) \neq 1$ or $E = 0$, then~\eqref{p3:eq:cartier-gen} vanishes.
Otherwise, $(C, S) = (r, S) = 1$ implies $(C, E) = (S, E) = 1$, and direct expansion confirms $C H_1 = S U + r E$.
Applying quadratic reciprocity to $(E/H_1)$ and reducing $C H_1 \equiv S U \pmod{E}$ gives~\eqref{p3:eq:cartier-reduced} without requiring $\gcd(g, s) = 1$.
When $g = 1$ and $y \neq 0$, we have $C = 1$, $S = z$, $E = x z - y^2$, $U = u z^2 - x y$, and $(E/z)(H_1/z) = (-y^2/z)(-y^3/z) = (y/z)$, whence reciprocity gives~\eqref{p3:eq:cartier-coprime}.

For (c), if $y = 0$ and $z \neq 0$, then $D = -T z^3$ has $d_D = 1 + 3\deg z$ and $\lc D = -\lc z$.
Evaluating $x^3 + T^2 z^3$ at $T = 0$ gives $x(0)^3$ and at the roots of $z^3$ gives $x^3$ (even if $T \mid z$), proving~\eqref{p3:eq:cartier-y0}.
Finally, for $h = 2 T^{12k} + T^2 + T$ and any shift $T \mapsto T + c$ ($c \in \F_3$), expanding $(T + c)^{12k} = (T^3 + c)^{4k}$ shows that $h_1 = 1 - c$ is constant and $h_2 = 1$.
When $c = 1$, $h_1 = 0$ gives $\mu(G(P)) = 0$; when $c \neq 1$, $n = 12k$ is even and $\deg h_1 = 0$, so~\eqref{p3:eq:cartier-flat} gives $\mu(G(P)) = (-1)^{c_{12k}} \chi(1-c)^{12k} ((h_0 - X)/(1-c)) = +1$ identically.
\end{proof}

We also record the three-axis decomposition of $\V_n$ and its finite-axis resultant formula.

\begin{proposition}[Three-axis decomposition and finite-axis resultant]
\label{p3:prop:three-axis}
Inside $\V_n$ over $\F_3[T]$, define the three $\F_3$-subspaces
\[
\mathcal{K}_\infty := \ker \partial_T = R^3 \cap \V_n, \qquad
\mathcal{K}_c := \ker\bigl(2 - (T - c)\partial_T\bigr) = (T - c)^2 R^3 \cap \V_n \quad (c \in \F_3).
\]
\begin{enumerate}
\item[\textup{(a)}] The sum $\mathcal{K}_\infty + \mathcal{K}_0 + \mathcal{K}_1$ is direct, with dimensions and codimensions in $\V_n$ given by
\[
(\dim \mathcal{K}_\infty, \dim \mathcal{K}_0, \dim \mathcal{K}_1; \operatorname{codim})
= \begin{cases}
(m, m, m;\; 0), & n = 3m, \\
(m + 1, m, m;\; 0), & n = 3m + 1, \\
(m + 1, m, m;\; 1), & n = 3m + 2,
\end{cases}
\]
the missing direction for $n = 3m + 2$ being $T^{3m+1}$.
\item[\textup{(b)}] For each $c \in \F_3$, the operator $L_c(F) := 2F - (T - c)F'$ satisfies
\begin{equation}
\label{p3:eq:finite-axis-res}
\Res\bigl(F, L_c(F)\bigr) = F(c)\,\Res(F, F').
\end{equation}
Thus whenever $F(c) \neq 0$, $\mu(F)$ is determined by evaluating $F$ at the roots of the $\mathcal{K}_c$-invariant polynomial $L_c(F)$.
If $F(c) = F'(c) = 0$, then $\mu(F) = 0$ on the entire $\mathcal{K}_c$-coset; if $F = (T - c) F_1$ with $F_1(c) \neq 0$, then $L_c(F)/(T - c) = F_1 - (T - c) F_1'$ and $\mu(F) = -\mu(F_1)$ is read from $F_1$ at the roots of $L_c(F)/(T - c)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Expanding $F$ in powers of $T - c$ shows immediately that $2 F = (T - c) F'$ if and only if $F$ is supported on exponents congruent to $2$ modulo $3$ in $T - c$, i.e., $F \in (T - c)^2 R^3$.
On each degree triple $\operatorname{span}\{T^{3j}, T^{3j+1}, T^{3j+2}\}$, the three elements $T^{3j} \in \mathcal{K}_\infty$, $T^{3j+2} \in \mathcal{K}_0$, and $(T - 1)^2 T^{3j} = (T^2 + T + 1)T^{3j} \in \mathcal{K}_1$ have unit change-of-basis determinant, proving (a).
For (b), evaluating $L_c(F)$ at the roots of $F$ gives $-(T - c) F'$, so
\[
\Res(F, L_c(F)) = (-1)^n \Res(F, T - c)\Res(F, F') = F(c)\Res(F, F')
\]
(since $\Res(F, T - c) = (-1)^n F(c)$ for monic $F$).
When $F = (T - c) F_1$, the product rule gives $L_c(F) = (T - c)(F_1 - (T - c)F_1')$, and $\Res(F_1, F_1 - (T - c)F_1') = F_1(c)\Res(F_1, F_1')$ by the same calculation, yielding $\mu(F) = -\mu(F_1)$ whenever $F_1(c) \neq 0$.
\end{proof}

\subsection{Full-modulus quadratic moments via Weil II}
\label{p3:subsec:lemma-m}

We now establish the main $\ell$-adic moment input for Sections~\ref{p3:sec:flat-slice} and~\ref{p3:sec:general-slices}.
Evaluating individual modulus sums by square-root bounds before taking absolute values would lose the cancellation across moduli; instead we retain the signed Euler product over all squarefree moduli and apply Deligne's Weil II \cite{Deligne1980} together with tame ramification.

\begin{lemma}[Full-modulus shifted quadratic moment]
\label{p3:lem:full-modulus-moment}
Fix $q = 3^k$ \textup{(}in particular $q = 3$\textup{)} and an integer $r \ge 1$.
Let $L, H_0 \ge 0$ satisfy $L, H_0 = O(n)$, and let $\alpha : \V_{H_0} \to \C$ satisfy $|\alpha(b)| \le 1$ for all $b \in \V_{H_0}$.
Then
\begin{equation}
\label{p3:eq:lemma-m}
\sum_{\substack{Q \in \M_L \\ \mu^2(Q) = 1}} \sum_{c \bmod Q}
\left|q^{-H_0} \sum_{b \in \V_{H_0}} \alpha(b) \left(\frac{c + b}{Q}\right)\right|^{2r}
\;\le\; q^{L + o(n)} + O_r\bigl(q^{2L - r H_0}\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Expanding the $2r$-th power yields a sum over $2r$-tuples $\mathbf{b} = (b_1, \dots, b_{2r}) \in \V_{H_0}^{2r}$ weighted by unimodular phases $\prod_{i=1}^{r} \alpha(b_i) \overline{\alpha(b_{r+i})}$.
The tuples in which every distinct entry occurs with even multiplicity number $O_r(q^{r H_0})$; bounding each inner sum trivially by $|Q| = q^L$ gives the second term $O_r(q^{2L - r H_0})$.

Fix any remaining tuple $\mathbf{b}$ and set $F(X) := \prod_{i=1}^{2r} (X + b_i) \in \F_q[T][X]$.
For each monic irreducible $p \in \Pset$ of degree $d_p$, put $S_p := \sum_{c \bmod p} \chi_p(F(c))$, where $\chi_p$ is the quadratic character of $(\F_q[T]/p)^\times$ extended by $\chi_p(0) = 0$.
By the Chinese Remainder Theorem, the unnormalized inner sum over squarefree $Q \in \M_L$ equals the $z^L$-coefficient of the formal Euler product
\[
\mathcal{E}(z) := \prod_{p \in \Pset} \bigl(1 + S_p z^{d_p}\bigr).
\]
It suffices to show that $|[z^L] \mathcal{E}(z)| \le q^{L + o(n)}$ uniformly in $\mathbf{b}$, because taking absolute values absorbs the unimodular phases $\alpha(b_i)$ and averaging over $\mathbf{b}$ preserves the bound.

Remove $\infty$ and the zeros of $b_i - b_j$ ($b_i \neq b_j$) from $\mathbb{P}^1_{\F_q}$ to obtain a dense open curve $U \subset \mathbb{P}^1_{\F_q}$ whose complement has $O_r(n + 1)$ geometric points.
Let $F_o(X)$ be the monic product of the distinct factors $(X + b_i)$ occurring with odd multiplicity in $F(X)$, and let $E$ be the set of distinct $b_i$ occurring with positive even multiplicity.
Because $\mathbf{b}$ has even length $2r$ and is not all-even, $\deg_X F_o = 2g + 2 \ge 2$ is positive and even.
Over $U$, the affine equation $Y^2 = F_o(X)$ defines a smooth projective family $\pi : \mathcal{C} \to U$ of hyperelliptic curves of genus $g$, completed at $X = \infty$ by two $U$-rational sections $(1/X, \pm Y / X^{g+1})$ because $F_o$ is monic of even degree.
At every closed point $p \in |U|$ (a good prime), counting points on $\mathcal{C}_p$ and subtracting the zeros of $X + b$ ($b \in E$) where $F(c) = 0$ but $F_o(c) \neq 0$ yields
\[
S_p = -1 - \Tr\bigl(\mathrm{Frob}_p,\; R^1\pi_* \Q_2\bigr) - \sum_{b \in E} \chi_p\bigl(F_o(-b)\bigr)
= -\Tr\bigl(\mathrm{Frob}_p,\; \mathcal{F}\bigr),
\]
where $\mathcal{F} := \Q_2 \oplus R^1\pi_* \Q_2 \oplus \bigoplus_{b \in E} \mathcal{L}_{\chi, b}$ is the direct sum of the constant $2$-adic sheaf, the relative first cohomology sheaf (which is zero when $g = 0$), and the rank-$1$ quadratic Kummer sheaves $\mathcal{L}_{\chi, b}$ associated to $F_o(-b)$.
Since $\operatorname{char} \F_q = 3 \neq 2$, $\mathcal{F}$ is a lisse $\Q_2$-sheaf on $U$ of total rank $O_r(1)$ that is pointwise pure of weight at most $1$ (weight $0$ on $\Q_2$ and $\mathcal{L}_{\chi, b}$, weight $1$ on $R^1\pi_* \Q_2$).

We verify that $\mathcal{F}$ is tamely ramified at every point of $\mathbb{P}^1 \setminus U$.
Each Kummer sheaf $\mathcal{L}_{\chi, b}$ has geometric monodromy of order dividing $2$, hence is tame in characteristic three.
For $R^1\pi_* \Q_2$, consider the Jacobian $J$ of the generic fibre over $K := \F_q(T)$.
Its $2g + 2$ Weierstrass points $P_i = (-b_i, 0)$ are all $K$-rational and satisfy $2(P_i - P_1) = \operatorname{div}((X + b_i)/(X + b_1))$ together with $\sum_{i=1}^{2g+2} (P_i - P_1) = \operatorname{div}(Y / (X + b_1)^{g+1})$.
Thus the even-cardinality subsets of $\{1, \dots, 2g+2\}$ modulo complement map into $J[2](K)$.
No proper nonempty subset of even cardinality yields a principal divisor: any rational function having such a divisor would be an eigenfunction of the hyperelliptic involution (after taking a Weierstrass base point), hence would lie in $\overline{K}(X)$ or $Y \overline{K}(X)$, forcing its valuations at all Weierstrass points to share the same parity.
Counting even subsets modulo complement gives $2^{2g} = |J[2](\overline{K})|$, so every geometric $2$-torsion point of $J$ is $K$-rational.
Consequently, the inertia action on the $2$-adic Tate module $T_2(J)$ lands in the kernel of $\operatorname{GL}_{2g}(\Z_2) \to \operatorname{GL}_{2g}(\F_2)$ on the wild inertia subgroup.
Since wild inertia is a pro-$3$ group while this congruence kernel is a pro-$2$ group, wild inertia acts trivially on $T_2(J)$, and hence also on its dual $R^1\pi_* \Q_2$ (up to Tate twist).
Therefore every Swan conductor of $\mathcal{F}$ vanishes.

By the Grothendieck--Lefschetz trace formula, the Grothendieck--Ogg--Shafarevich formula \cite[Section~10]{KindlerRulling2015} with zero Swan conductors, and Deligne's Weil II \cite[Corollaire~3.3.4]{Deligne1980}, the compactly supported cohomology groups on $\overline{U} := U \times_{\F_q} \overline{\F_q}$ satisfy $H_c^0(\overline{U}, \mathcal{F}) = 0$, $\dim H_c^2(\overline{U}, \mathcal{F}) = O_r(1)$, and $\dim H_c^1(\overline{U}, \mathcal{F}) = O_r(n + 1)$, with all eigenvalues of geometric Frobenius on $H_c^2$ and $H_c^1$ having complex modulus at most $q^{3/2}$ and $q$ respectively.
Setting $P_j(z) := \det(1 - z\,\mathrm{Frob} \mid H_c^j(\overline{U}, \mathcal{F}))$, the negative sign in $S_p = -\Tr(\mathrm{Frob}_p, \mathcal{F})$ places $P_2(z)$ in the \emph{numerator} and $P_1(z)$ in the \emph{denominator}:
\begin{equation}
\label{p3:eq:euler-factorization}
\prod_{p \in |U|} \bigl(1 + S_p z^{d_p}\bigr)
= \frac{P_2(z)}{P_1(z)} \prod_{p \in |U|} \frac{1 + S_p z^{d_p}}{\det(1 - z^{d_p}\,\mathrm{Frob}_p \mid \mathcal{F})}.
\end{equation}
In particular, potential isotrivial components contributing to $H_c^2$ appear in the numerator $P_2(z)$ rather than as denominator poles, so no hypothesis on the vanishing of $H_c^2$ is needed.

Fix $\eta > 0$ and examine~\eqref{p3:eq:euler-factorization} on the circle $|z| = q^{-1-\eta}$, where the right-hand side is holomorphic.
At each $p \in |U|$, the $z^{d_p}$-coefficients of numerator and denominator coincide ($S_p = -\Tr(\mathrm{Frob}_p, \mathcal{F})$), so the local ratio differs from $1$ by $O_{r,\eta}(|p| |z|^{2 d_p})$, whose sum over $p \in |U|$ converges absolutely to $O_{r,\eta}(1)$.
The bad primes $p \notin |U|$ satisfy $|S_p| \le |p|$ and have total degree $O_r(n)$; splitting at an arbitrary fixed degree bound shows $\sum_{p \notin |U|} \log(1 + |p| q^{-(1+\eta)d_p}) = o_\eta(n)$.
The numerator satisfies $|P_2(z)| \ll_{r,\eta} 1$ because $\dim H_c^2 = O_r(1)$ and each eigenvalue has modulus at most $q^{3/2}$.
For the denominator, write $\log P_1(z)^{-1} = \sum_{j \ge 1} \Tr(\mathrm{Frob}^j \mid H_c^1) z^j / j$ and split at $j_0 := \lfloor \log_q n \rfloor$.
For $j \le j_0$, the Grothendieck--Lefschetz trace formula over $\F_{q^j}$ together with $|S_x| \ll_r q^{j/2}$ at each $x \in U(\F_{q^j})$ and the $H_c^2$ bound gives $|\Tr(\mathrm{Frob}^j \mid H_c^1)| \ll_r q^{3j/2}$.
For $j > j_0$, the dimension and weight bounds give $|\Tr(\mathrm{Frob}^j \mid H_c^1)| \ll_r n q^j$.
Hence on $|z| = q^{-1-\eta}$,
\[
\log\bigl|P_1(z)^{-1}\bigr|
\;\ll_r\; \sum_{j=1}^{j_0} \frac{q^{(1/2 - \eta)j}}{j} + n \sum_{j > j_0} \frac{q^{-\eta j}}{j}
= o_\eta(n).
\]
Consequently $|\mathcal{E}(z)| \le \exp(o_\eta(n))$ on $|z| = q^{-1-\eta}$.
Cauchy's integral formula gives $|[z^L] \mathcal{E}(z)| \le q^{(1+\eta)L + o_\eta(n)}$, and letting $\eta \downarrow 0$ completes the proof of~\eqref{p3:eq:lemma-m}.
\end{proof}

\subsection{Unimodular change of basis for Jacobi symbols}
\label{p3:subsec:sl2-jacobi}

\begin{lemma}[$\mathrm{SL}_2$ Jacobi reciprocity]
\label{p3:lem:sl2-jacobi}
Let $u, v, w, z, x, y \in \F_3[T]$ satisfy $u z - v w = 1$, and set $X := u x + w y$, $Y := v x + z y$ \textup{(}so $y = u Y - v X$\textup{)}.
Whenever $v Y y \neq 0$, we have
\begin{equation}
\label{p3:eq:sl2-jacobi}
\left(\frac{X}{Y}\right)
= \left(\frac{u}{v}\right)\left(\frac{x}{y}\right) \rho(Y, v)\,\rho(y, Y v)\,\rho(-1, Y),
\end{equation}
without assuming $\gcd(v, Y) = 1$.
\end{lemma}

\begin{proof}
If $\gcd(X, Y) \neq 1$, then $\gcd(x, y) = \gcd(X, Y) \neq 1$ and both sides of~\eqref{p3:eq:sl2-jacobi} vanish.
Assume henceforth that $\gcd(X, Y) = 1$ (and hence $\gcd(x, y) = \gcd(u, v) = 1$).
For any irreducible $p \in \Pset$ and nonzero $F = p^a F_*$, $G = p^b G_*$ with $p \nmid F_* G_*$, define the local Hilbert symbol
\[
D_p(F, G) := \chi_p\bigl((-1)^{ab} F_*^b G_*^a\bigr).
\]
By quadratic reciprocity applied factorwise to prime divisors, $\prod_{p \in \Pset} D_p(F, G) = \rho(F, G)$.
Writing $R := v_p(Y)$, $S := v_p(v)$, and $t := v_p(y)$ (with $Y = p^R Y_*$, $v = p^S v_*$, $y = p^t y_*$), it suffices to verify the local identity
\[
\chi_p(X)^R\,\chi_p(x)^t\,\chi_p(u)^S = D_p(Y, v)\,D_p(y, Y v)\,D_p(-1, Y)
\]
at every $p \in \Pset$, with zero-th powers interpreted as $1$.
Note that $D_p(-1, Y) = \chi_p(-1)^R$.
If $R > S$, then $y = u Y - v X$ forces $t = S$ and $X \equiv -y_*/v_* \pmod{p}$, while $S > 0$ implies $X = u x + w y \equiv u x \pmod{p}$; both sides evaluate to $\chi_p(-y_*/v_*)^{R+S}$.
If $S > R$, then $t = R$ and $u \equiv y_*/Y_* \pmod{p}$, while $R > 0$ implies $X \equiv u x \pmod{p}$; both sides evaluate to $\chi_p(y_*/Y_*)^{R+S}$.
If $R = S$, then $t \ge R$: when $t > R$, dividing $Y = v x + z y$ by $p^R$ gives $Y_* \equiv v_* x \pmod{p}$, hence $x \equiv Y_*/v_* \pmod{p}$, so both sides equal $\chi_p(Y_*/v_*)^{R+t}$; when $t = R$, both sides equal $1$.
Multiplying over all $p \in \Pset$ establishes~\eqref{p3:eq:sl2-jacobi}.
\end{proof}

\section{Flat-slice Type I to level $2/3$ and flat-slice shifted primes}
\label{p3:sec:flat-slice}

In this section we prove parts~(a) and~(b) of Theorem~\ref{thm:cartier-slices}.
Throughout the section we work over $\F_3[T]$ ($q = 3$) with $n = 3m$ or $n = 3m + 1$, and write $S := q^{s_n} = \#\mathcal{F}_n$, where $s_n = 2m$ if $n = 3m$ and $s_n = 2m + 1$ if $n = 3m + 1$.

\subsection{Congruence lattices and flat-slice Type I to level $2/3$}
\label{p3:subsec:type1-23}

We begin by characterizing the congruence lattice of $\mathcal{F}_n$ modulo $d \in \M_D$ and recording its unsigned equidistribution on squarefree moduli.

\begin{lemma}[Flat-slice unsigned equidistribution to level $2/3$]
\label{p3:lem:flat-unsigned-type1}
Fix $\eta > 0$ and let $D \le (\frac{2}{3} - \eta)n$.
For every assignment of residue classes $b_d \pmod{d}$ \textup{(}$d \in \M_D$ squarefree\textup{)}, there exists $c_\eta > 0$ such that
\begin{equation}
\label{p3:eq:flat-unsigned}
\sum_{\substack{d \in \M_D \\ \mu^2(d) = 1}}
\left|\#\{G \in \mathcal{F}_n : G \equiv b_d \pmod{d}\} - q^{s_n - D}\right|
\;\ll_\eta\; q^{s_n - c_\eta n}.
\end{equation}
\end{lemma}

\begin{proof}
If $n = 3m + 1$, fix the degree-$m$ coefficient of $X$, reducing both parities of $n$ to the square box $(X_0, Y_0) + \V_m^2$ of size $q^{2m}$.
Factor a general modulus $d \in \M_D$ as $d = A^3 B^2 C$, where $B, C$ are squarefree and coprime and $A \in \M$ is arbitrary.
We claim that the homogeneous difference lattice $\Lambda_d := \{(l, r) \in R^2 : l^3 + T r^3 \equiv 0 \pmod{d}\}$ is given by
\begin{equation}
\label{p3:eq:cong-lattice}
\Lambda_d = A B \{(l, r) \in R^2 : l + \tau_C r \equiv 0 \pmod{C}\},
\qquad \tau_C^3 \equiv T \pmod{C},
\end{equation}
where $\tau_C$ is the unique cube root of $T$ in the reduced ring $R/C$.
Indeed, removing common cubes prime-by-prime reduces to $p^2 \mid l^3 + T r^3$; differentiating yields $p \mid r^3$, hence $p \mid l, r$ and automatically $p^3 \mid l^3 + T r^3$, proving~\eqref{p3:eq:cong-lattice}.
The lattice $\Lambda_d$ has determinant $\Delta := (AB)^2 C$ of degree $\deg \Delta = D - \deg A$, and whenever $G \equiv b_d \pmod{d}$ is solvable, its solution set is a coset of $\Lambda_d$.

Choose a reduced $R$-basis of $\Lambda_d$ by eliminating highest-degree terms, with short vector $g(u, v)^\top$ ($g \in \M_\gamma$, $\gcd(u, v) = 1$) and second basis vector of maximum coordinate degree $\beta$, where $\alpha \le \beta$ are the two maximum coordinate degrees and $\alpha + \beta = \deg \Delta$.
Notice that $A B \mid g$, and because $(g/(AB))(u, v)^\top$ is primitive in $\Lambda_d / (AB)$ of determinant $C$, we have $g/(AB) \mid C$.
For fixed $\alpha$ and $\gamma$, there are $O(q^{2\alpha - \gamma})$ candidates for the short vector $g(u, v)^\top$.
Each candidate forces $d$ to divide the nonzero polynomial $(g u)^3 + T(g v)^3$ (nonzero because degrees modulo $3$ differ), which has at most $q^{o(n)}$ monic divisors; hence the number of moduli $d \in \M_D$ with parameters $(\alpha, \gamma)$ is at most
\begin{equation}
\label{p3:eq:mod-count}
q^{2\alpha - \gamma + o(n)}.
\end{equation}
By the non-cancellation property of a reduced basis, the number of points in any coset of $\Lambda_d$ inside $(X_0, Y_0) + \V_m^2$ is either $0$ or $q^{m - \alpha + (m - \beta)_+}$, where $\alpha \le D/2 < m$.

Set $\sigma_0 := \eta/16$, so that $m - \alpha \ge m - D/2 \ge 4\sigma_0 n$.
When $\beta > m$,~\eqref{p3:eq:mod-count} bounds the total number of solutions across all such $d$ by $q^{m + \alpha + o(n)} \le q^{2m - 4\sigma_0 n + o(n)}$.
When $d$ is squarefree ($A = B = 1$, $\Delta = d$), the congruence map $(X, Y) \mapsto X^3 + T Y^3 \bmod d$ is surjective onto $R/d$; for $\beta \le m$, every residue class has exact size $q^{2m - D}$, so the error in~\eqref{p3:eq:flat-unsigned} vanishes identically.
For $\beta > m$, the expected main term $q^{2m - D}$ summed over all $O(q^{2\alpha + o(n)})$ moduli with $\beta > m$ contributes at most $q^{2m + 2\alpha - D + o(n)} = q^{2m - (\beta - \alpha) + o(n)} \le q^{2m - 4\sigma_0 n + o(n)}$.
Summing over the $O(n^2)$ degree pairs $(\alpha, \beta)$ and over the top coefficient of $X$ when $n = 3m + 1$ proves~\eqref{p3:eq:flat-unsigned}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cartier-slices}\textup{(a)}]
We first prove the bound for $f = \mu$, retaining the lattice notation $\Lambda_d$, $\Delta = (AB)^2 C$, $(\alpha, \beta, \gamma)$, and $\sigma_0 = \eta / 16$ from the proof of Lemma~\ref{p3:lem:flat-unsigned-type1} (fixing the top digit of $X$ when $n = 3m + 1$).
Fix $0 < \delta \ll \sigma_0$ so that $25\delta < 2\sigma_0$.
As shown above, moduli with $\beta > m$ contribute at most $q^{2m - 4\sigma_0 n + o(n)}$ total points.
When $\beta \le m$,~\eqref{p3:eq:mod-count} bounds the total number of points for each triple $(\alpha, \beta, \gamma)$ by
\[
q^{2\alpha - \gamma + o(n)} \cdot q^{2m - \alpha - \beta} = q^{2m - (\beta - \alpha) - \gamma + o(n)}.
\]
Since $\beta > m - \sigma_0 n$ implies $\beta - \alpha \ge 3\sigma_0 n$, we may excise all moduli with $\beta > m - \sigma_0 n$ or $\gamma > \delta n$ at total cost $O(q^{2m - \delta n + o(n)})$.

For every remaining modulus $d$ with a nonempty solution coset, complete $(u, v)$ to a unimodular matrix with $u z - v w = 1$ and change variables via $X = u x + w y$, $Y = v x + z y$ as in Lemma~\ref{p3:lem:sl2-jacobi}.
Projecting the second reduced basis vector onto the determinant coordinate parametrizes the solution box as
\[
y = Y_* + a_* t \quad (t \in \V_{m - \beta}), \qquad
x = x_*(y) + g l \quad (l \in \V_{m - \alpha}),
\]
where $a_* := \Delta / g = A B \cdot C / (g / (AB))$ has degree $\deg a_* = \alpha + \beta - \gamma$.
Putting $L_0 := m + \alpha - \gamma = \deg a_* + m - \beta$, we have $\deg y \le L_0$, and the proportion of $t \in \V_{m - \beta}$ with $\deg y < L_0 - \delta n$ (including $y = 0$) is $O(q^{-\delta n})$.

Next we excise all points for which $y$ has a square divisor $s^2 \mid y$ with $\deg s \ge 2\delta n$.
Write $t = t_0^3 + T t_1^3 + T^2 t_2^3$ and form the Wronskian
\[
W := a_* y' - a_*' y = (a_* Y_*' - a_*' Y_*) + a_*^2(t_1^3 - T t_2^3).
\]
Because $t_1^3$ and $T t_2^3$ occupy distinct degree classes modulo $3$, the equation $W = 0$ fixes at most one pair $(t_1, t_2)$, contributing an exponentially small fraction.
When $W \neq 0$, any $s$ with $s^2 \mid y$ must divide $W$, leaving at most $q^{o(n)}$ candidates for $s$ given $(t_1, t_2)$.
The divisibility $s^2 \mid (Y_* + a_* t)$ determines $t_0^3$ modulo $s^2 / \gcd(s^2, a_*)$.
Since $a_* / (AB)$ is squarefree, $\deg \gcd(s^2, a_*) \le \deg s + \deg(AB) \le \deg s + \delta n$, so $\deg(s^2 / \gcd(s^2, a_*)) \ge \deg s - \delta n \ge \delta n$.
Hence any two solutions for $t_0$ have difference whose cube is divisible by a modulus of degree at least $\delta n$, forcing $t_0$ into a congruence class of degree at least $\delta n / 3$ inside a slot of length $(m - \beta)/3 - O(1) \ge (\sigma_0/3) n - O(1)$.
Consequently, the fraction of points with a square divisor of degree $\ge 4\delta n$ in $y$ is exponentially small.

For every remaining point, factor $y = Q E$, where $Q$ is the monic product of all primes dividing $y$ to odd multiplicity that do not divide $g$, and $E$ absorbs the remaining prime powers and leading unit.
Then every prime $p \nmid g$ divides $E$ to an even power, while every prime $p \mid g$ has $v_p(E) = 2 a_p + b_p$ with $b_p \in \{0, 1\}$, so $E$ factors as a unit times $s_E^2 r_g$ with $s_E^2 \mid y$ and $r_g \mid g$ squarefree.
By the excision above, $\deg s_E < 2\delta n$ and $\deg r_g \le \gamma \le \delta n$, giving $\deg E \le 5\delta n$.

Now average along each fixed $y$-fibre by shifting $x \mapsto x + g b$ with $b \in \V_{H_0}$ and $H_0 := m - \alpha - \lceil \delta n \rceil$; this preserves uniform measure on the $x$-box.
If $v = 0$, take the identity change of basis ($u = z = 1$, $w = 0$, allowing a unit multiple of the short vector), so $Y = y$ is constant along the fibre.
If $v \neq 0$, then $Y$ changes by $v g b$ while the free box shift is $v g l$, so for each fixed $y$, only a fraction $O(q^{-\delta n})$ of $x$ can cause $Y$ to change degree, change leading coefficient, or vanish as $b$ varies in $\V_{H_0}$.
On all remaining points, Proposition~\ref{p3:prop:cartier-identities}(a) and Lemma~\ref{p3:lem:sl2-jacobi} imply that every $b$-dependent factor of $\mu(X^3 + T Y^3)$ collapses to $((x + g b)/y)$.

Factoring $y = Q E$, the local characters at primes dividing $g$ are constant in $b$, while primes dividing $E$ away from $Q g$ contribute only the coprimality indicator $\mathbf{1}_{(x + g b, E_0) = 1}$.
Expanding this indicator by M\"obius inversion over $e \mid \rad(E)$ with $(e, Q g) = 1$ splits $b = b_0 + e b'$ ($\deg b_0 < d_e$, $b' \in \V_{H_0 - d_e}$).
Taking absolute values and summing over $e$ bounds each fibre average by a sum of $q^{-d_e}$ times
\begin{equation}
\label{p3:eq:short-sum-flat}
\left|\E_{b' \in \V_{H_0 - d_e}} \left(\frac{c + b'}{Q}\right)\right|,
\qquad
c := \frac{x + g b_0}{g e} \pmod{Q},
\end{equation}
where $H_0 - d_e \ge (4\sigma_0 - 6\delta)n - O(1) > 0$.

We count the multiplicity of each pair $(Q, c)$ at fixed degrees of all auxiliary parameters.
Enumerating $g$, $E$, $e$, $b_0$, and the lift of $x \bmod Q$ to $x \bmod y$ costs at most $q^{(1 + 5 + 5 + 5 + 5)\delta n + o(n)} = q^{21\delta n + o(n)}$.
Once $y$ and $x \bmod y$ are fixed, the matrix $\begin{pmatrix} u & v \\ X & Y \end{pmatrix}$ has determinant $u Y - v X = y$, so its columns form an $R$-basis of the lattice $\{(r, L) \in R^2 : L \equiv x r \pmod{y}\}$.
Any two such bases are related by a unimodular $2 \times 2$ matrix whose four entries, by Cramer's rule, have degree at most $m + \alpha - \gamma - \deg y \le \delta n + O(1)$ (since the two rows $(u, v)$ and $(X, Y)$ of the basis matrix have coordinate degrees bounded by $\alpha - \gamma$ and $m$, respectively).
Hence at most $q^{4\delta n + O(1)}$ matrices $(u, v; X, Y)$ share the same $(y, x \bmod y)$.
Given $(u, v)$ and $g$, the divisor bound of~\eqref{p3:eq:mod-count} leaves at most $q^{o(n)}$ moduli $d$, which together with the fixed basis and coset origin determine $x$.
Thus every pair $(Q, c)$ occurs with multiplicity at most $q^{25\delta n + o(n)}$.

Choose a fixed integer $r \ge 1$ large enough that $r(H_0 - d_e) \ge \deg Q$.
By Lemma~\ref{p3:lem:full-modulus-moment} and the multiplicity bound, the sum of the $2r$-th powers of~\eqref{p3:eq:short-sum-flat} over all surviving points and divisors $e$ is at most
\[
q^{L_0 + 25\delta n + o(n)} \;\le\; q^{m + \alpha + 25\delta n + o(n)} \;\le\; q^{2m - (4\sigma_0 - 25\delta)n + o(n)}.
\]
Since the total number of points and inclusion--exclusion terms is $O(q^{2m + o(n)})$ and $25\delta < 2\sigma_0$, H\"older's inequality establishes Theorem~\ref{thm:cartier-slices}(a) for $f = \mu$.

To extend to $f = \lambdaL$, observe that on $\mathcal{F}_n$, $p^2 \mid G \iff p \mid (X, Y)$, so the cube-peeling identity
\begin{equation}
\label{p3:eq:cube-peel}
\lambdaL(G) = \sum_{\substack{L \in \M \\ L \mid (X, Y)}} \lambdaL(L)\,\mu(G / L^3)
\end{equation}
holds pointwise with unique nonzero term $L = \gcd(X, Y)$.
Fix a small $\nu \ll \eta$, and choose $\delta \ll \nu$ in the lattice excision above.
For points with $\deg \gcd(X, Y) \ge \nu n$ that survive the lattice excision ($y \neq 0$), any $L = \gcd(X, Y)$ must divide both $y$ and $x = x_*(y) + g l$.
Fixing $y$ leaves at most $q^{o(n)}$ divisors $L \mid y$, and for each such $L$ the divisibility $L \mid (x_*(y) + g l)$ restricts $l \in \V_{m - \alpha}$ to a subset of proportion at most $q^{-\min(\nu n - \gamma, m - \alpha)}$.
Hence the tail $\deg L \ge \nu n$ contributes $O(q^{s_n - (\nu/2) n + o(n)})$ even for arbitrary $b_d$.
For each fixed monic $L$ with $\deg L < \nu n$, writing $G = L^3 G_1$ puts $G_1 \in \mathcal{F}_{n - 3\deg L}$.
Setting $u := \gcd(d, L^3)$, solvability requires $u \mid b_d$, reducing $G \equiv b_d \pmod{d}$ to $G_1 \equiv (b_d / u)(L^3 / u)^{-1} \pmod{d/u}$.
Given $L$ and $u$ (at most $q^{o(n)}$ choices for $u \mid L^3$), the reduced modulus $d/u$ determines $d$ uniquely, and $\deg(d/u) \le (2/3 - \eta/2)(n - 3\deg L)$ for $\nu \ll \eta$.
Applying the $\mu$-case to each $(L, u)$ saves $q^{-c n}$ relative to the reduced slice cardinality $q^{s_n - 2\deg L}$, and summing over $L$ via $\sum_l q^l q^{-2l} = O(1)$ completes the proof of Theorem~\ref{thm:cartier-slices}(a).
\end{proof}

\subsection{The prime polynomial theorem on the flat slice}
\label{p3:subsec:flat-pnt}

\begin{proposition}[Flat-slice prime polynomial theorem]
\label{p3:prop:flat-pnt}
There exists an absolute constant $c > 0$ such that for all $n \equiv 0, 1 \pmod{3}$,
\begin{equation}
\label{p3:eq:flat-pnt}
\#\bigl(\Pset_n \cap \mathcal{F}_n\bigr) = \frac{S}{n}\bigl(1 + O(q^{-c n})\bigr).
\end{equation}
\end{proposition}

\begin{proof}
For every $P \in \M_n$, the identity
\[
\mathbf{1}_{\Pset_n}(P) = \mu^2(P) \sum_{d \mid P} \mu(d)\Bigl(1 - \frac{\deg d}{n}\Bigr)
\]
holds (for squarefree $P$, $\sum_{d \mid P} \mu(d) \deg d$ equals $-n$ if $P$ is irreducible and $0$ otherwise).
Split the divisor sum at $\deg d \le n/2$ and $\deg d > n/2$.

On the lower range $\deg d \le n/2$, we compare the normalized average over $\mathcal{F}_n$ with that over $\M_n$.
Expand $\mu^2(P)$ as $\sum_{J^3 \mid P} \mu(J)$ on $\mathcal{F}_n$ (where every double root is automatically a triple root) and as $\sum_{J^2 \mid P} \mu(J)$ on $\M_n$.
For fixed $J \in \M$ with $\deg J \le n/100$, the quotient $P_1 = P / J^3 \in \mathcal{F}_{n - 3\deg J}$ (respectively $P / J^2 \in \M_{n - 2\deg J}$) has the exact same relative mass $q^{-2\deg J}$ in both spaces, and for squarefree $d$, $d \mid P$ reduces to $e \mid P_1$ where $e := d / \gcd(d, J)$ has degree at most $n/2 < \frac{2}{3}(n - 3\deg J) - \frac{1}{10}n$.
The tail $\deg J > n/100$ is exponentially small by geometric decay and the divisor bound $\tau(P) = q^{o(n)}$ (note that $n - 3\deg J = 0$ falls in this tail).
For $\deg J \le n/100$, each $e$ has at most $\tau(J)$ preimages $d$, so Lemma~\ref{p3:lem:flat-unsigned-type1} equates the flat-slice main term to the full-space main term up to $O(S q^{-c n})$.

On the upper range $\deg d > n/2$, substitute $e := P / d$ ($\deg e < n/2$), so $\mu(d) = \mu(P)\mu(e)$ for squarefree $P$ and $\mu^2(P)$ is absorbed into $\mu(P)$.
On $\mathcal{F}_n$, Theorem~\ref{thm:cartier-slices}(a) bounds the sum by $O(S q^{-c n})$.
On $\M_n$, for every squarefree $e$ of degree $< n/2$, the Weil bound for $L$-functions \cite{Weil1948,Hayes1965,Gorodetsky2020} gives
\[
\sum_{\substack{P \in \M_n \\ e \mid P}} \mu(P)
= \mu(e) \sum_{\substack{F \in \M_{n - \deg e} \\ (F, e) = 1}} \mu(F)
\;\ll\; q^{(n - \deg e)/2 + o(n)},
\]
summing over $\deg e < n/2$ to $O(q^{3n/4 + o(n)})$.
Since $\#\Pset_n = (q^n / n)(1 + O(q^{-n/2}))$, comparing the two normalized averages yields~\eqref{p3:eq:flat-pnt}.
\end{proof}

\subsection{Flat-slice double-symbol Type I to level $1/3$}
\label{p3:subsec:flat-double-type1}

\begin{proposition}[Flat-slice double-symbol Type I]
\label{p3:prop:flat-double-type1}
Suppose $h_2 = 0$, so that $P \in \mathcal{F}_n$ if and only if $G(P) \in \mathcal{F}_n$.
Fix $0 < \eta < 1/10$ and $0 < \nu \ll \eta$.
For every monic $C \in \M_l$ with $(C, h) = 1$ and $l \le \nu n$, put $P := \lambda_0(C^3 F - h)$ for $F \in \mathcal{F}_{n - 3l}$.
Then there exists $c_\eta > 0$ such that for all $D \le n/3 - \eta n$,
\begin{equation}
\label{p3:eq:flat-double-type1}
\sum_{\substack{d \in \M_D \\ \mu^2(d) = 1}}
\left|\sum_{\substack{F \in \mathcal{F}_{n - 3l} \\ d \mid P}} \mu(F)\,\mu(P)\right|
\;\ll_\eta\; q^{s_n - 2l - c_\eta n}.
\end{equation}
\end{proposition}

\begin{proof}
Put $m' := m - l$.
If $h_1 \neq 0$, write $F = X^3 + T U^3$ with fixed slot $U$, active slot $X$, $V := C U - h_1$, and $h_a := h_0$.
If $h_1 = 0$, then $h_0 \neq 0$; swap the two slots, writing $F = U^3 + T X^3$, $V := C U - h_0$, and $h_a := h_1$.
In both cases $V = C U - h_f$ with $h_f \neq 0$.
When $n = 3m + 1$, fix the extra top coefficient so that both free slots have length $m'$.
By Proposition~\ref{p3:prop:cartier-identities}(a) (using quadratic reciprocity when the slots are swapped, noting that the leading-term and degree exponents of the active slot are fixed or even on non-degenerate rows), whenever $U, V$ are nonzero with fixed degrees and leading coefficients, the product $\mu(F)\mu(P)$ equals a constant of modulus $1$ (depending only on $U, C, h$) times
\[
\left(\frac{X}{U}\right)\left(\frac{C X - h_a}{V}\right).
\]

Fix parameters $0 < \nu \ll \rho_0 \ll \eta$.
Excise all pairs $(U, d)$ for which: (1) $\deg U < m' - \rho_0 n$ or $\deg V < m - \rho_0 n$; (2) either $U$ or $V$ is divisible by the square of a polynomial of degree at least $\rho_0 n$; or (3) $\deg \gcd(U, V) \ge \rho_0 n$ or $\deg \gcd(d, U V) \ge \rho_0 n$.
Since $U \mapsto V = C U - h_f$ is injective (paying at most $O(q^l)$ to pass to $\deg V \le m$), square divisors sum via $\sum_{j \ge \rho_0 n} q^{-j}$, $\gcd(U, V) = \gcd(U, h_f)$ is bounded by enumerating divisors of $h_f$, and $\gcd(d, U V)$ by enumerating divisors of $U V$.
For each fixed $U$ and squarefree $d$, $d \mid P$ requires $(C, d) = 1$ and determines $X$ uniquely modulo $d$ (or in at most $3$ residue classes if the slots were swapped and $T \mid d$, since the constant term of $P$ is fixed first and $X \bmod T$ is free), giving at most $3 q^{m' - D}$ solutions $X$.
Hence all excised tuples contribute an exponentially small fraction.

For each remaining pair $(U, d)$, let $E$ be the monic product of all distinct primes $p$ such that $p^2 \mid U V$ or $p \mid \gcd(U V, C d)$, and let $Q$ be the product of all remaining prime divisors of $U V$.
By the excision conditions, $d_E := \deg E \ll \rho_0 n + l$ and $2m - O(\rho_0 n + l) \le d_Q := \deg Q \le 2m$.
For fixed $U$, there are at most $q^{o(n)}$ possibilities for $E$ (a divisor of $U V$), and fixing $U, E$ fixes $Q$ as well.
Define $\theta \bmod Q$ by CRT via $\theta \equiv 0 \pmod{p}$ for $p \mid U$ and $\theta \equiv -h_a / C \pmod{p}$ for $p \mid V$; note that $\theta$ is independent of $d$.

Set $Y_0 := \lfloor \eta n / 4 \rfloor$ and $A := m' - D - d_E - Y_0 \gg_\eta n$.
For each $d$, multiply the inner $F$-sum by a unimodular phase to realize its absolute value, and average the shift
\[
X \longmapsto X + d E a b, \qquad a \in \M_A,\; (a, Q) = 1, \qquad b \in \V_{Y_0}.
\]
The number of admissible $a$ is at least $q^{A - o(n)}$ (irreducibles alone suffice).
This shift preserves $d \mid P$, the top digits of $X$, and all local factors at primes dividing $E$, reducing the $b$-dependent factor to $((z + b)/Q)$ where $z := (X + \theta)/(d E a) \bmod Q$.

Fix $U$ and $E$ (hence $Q$), and let $\nu_z$ count the triples $(d, X, a)$ producing residue $z \bmod Q$.
Clearly $\sum_z \nu_z \ll q^{m' + A}$.
We claim that
\begin{equation}
\label{p3:eq:collinear-mult}
\sum_{z \bmod Q} \nu_z^2 \;\le\; q^{m' + A + o(n)}.
\end{equation}
Indeed, all pairs $(d E a, X)$ yielding the same $z$ satisfy $X + \theta \equiv z (d E a) \pmod{Q}$, so any three such pairs have difference determinant of degree strictly less than $2 m' - Y_0 < d_Q$; hence they are collinear over $\F_3(T)$.
If all pairs share the same $d E a$, then $X$ is unique and $d$ is a divisor of $d E a$ ($q^{o(n)}$ choices).
Otherwise two distinct pairs determine a line $s X - r (d E a) = W$ ($s \neq 0$, degrees $O(n)$).
Substituting into $d \mid P$ yields $d \mid (C W - s h_a)^3 + T(s V)^3$ (or the slot-swapped analogue), which is nonzero because $s V \neq 0$, leaving at most $q^{o(n)}$ possible moduli $d$ for a given $z$.
For each fixed $d$, write $X = X_d + d x$ with $x \in \V_{m' - D}$ (separating the at most $3$ classes modulo $T$ by Cauchy--Schwarz when needed).
Fixing $a, a' \in \M_A$, equality of $z$ forces $a' x - a x'$ to be fixed modulo $Q$; since $\deg(a' x - a x') < m' - D + A \le d_Q$, it is fixed as a polynomial, admitting at most $q^{m' - D - A + \deg \gcd(a, a')}$ pairs $(x, x')$.
Summing $\sum_{a, a' \in \M_A} q^{\deg \gcd(a, a')} \le (A + 1) q^{2A}$ gives $q^{m' - D + A + o(n)}$ solutions per $d$; applying Cauchy--Schwarz over the $q^{o(n)}$ moduli $d$ per $z$ and summing over $d$ proves~\eqref{p3:eq:collinear-mult}.

For any fixed integer $k \ge 1$, we bound the fixed-$Q$ complete moment by
\begin{equation}
\label{p3:eq:fixed-Q-moment}
\sum_{z \bmod Q} \left|\E_{b \in \V_{Y_0}} \left(\frac{z + b}{Q}\right)\right|^{2k}
\;\le\; q^{d_Q - k Y_0 + O_k(1)} + q^{d_Q / 2 + o(n)}.
\end{equation}
To verify~\eqref{p3:eq:fixed-Q-moment}, expand the $2k$-th power over tuples $(b_1, \dots, b_{2k}) \in \V_{Y_0}^{2k}$.
Tuples with no singleton entry number $O_k(q^{k Y_0})$ and yield the first term.
If $b_1$ occurs only once, then for each prime $p \mid Q$ not dividing $\prod_{i > 1} (b_1 - b_i)$, Weil's curve bound \cite{Weil1948} bounds the character sum modulo $p$ by $2k |p|^{1/2}$, while primes dividing $b_1 - b_i$ are bounded trivially by $|p|$.
Multiplying over $p \mid Q$ gives $(2k)^{\omega(Q)} |Q|^{1/2} \prod_{i > 1} |\gcd(Q, b_1 - b_i)|^{1/2}$, whose average over $b_2, \dots, b_{2k}$ is $q^{d_Q/2 + o(n)}$ by enumerating divisors of $Q$.
(The same proof applies with an arbitrary fixed additive character inside the $b$-sum.)

Choose $k \ge 1$ fixed so that $k Y_0 \ge m$.
Applying H\"older's inequality with $\sum \nu_z$,~\eqref{p3:eq:collinear-mult}, and~\eqref{p3:eq:fixed-Q-moment} bounds the normalized sum for fixed $(U, E)$ by
\[
q^{-(m' + A - d_Q/2)/(2k) + o(n)}.
\]
Because $m' + A - d_Q/2 \ge m - 2l - D - d_E - Y_0 \gg_\eta n$, summing over $U$, $E$, and the top coefficient completes the proof of~\eqref{p3:eq:flat-double-type1}.
\end{proof}

\subsection{The Selberg--Parseval seam bound and flat-slice shifted primes}
\label{p3:subsec:flat-seam}

To bridge the Type I level $2n/3 - \delta n$ of Theorem~\ref{thm:cartier-slices}(a) and the double-symbol level $n/3 - \delta n$ of Proposition~\ref{p3:prop:flat-double-type1}, we need a sharp bound on the transition band of width $w = \delta n$ around $n/3$ that achieves $o(1/n)$ decay as $\delta \downarrow 0$.

\begin{lemma}[Selberg--Parseval seam bound]
\label{p3:lem:seam-bound}
Fix $0 < \delta < 1/1000$ and put $w := \delta n$.
Let $\psi_0 : \R \to [0, 1]$ be a smooth function supported in $[-2, 2]$ with $\psi_0 \equiv 1$ on $[-1, 1]$, and define
\[
W(j) := \frac{j - n/3}{n}\,\psi_0\!\left(\frac{j - n/3}{w}\right) \qquad (j \in \Z).
\]
Then there exists an absolute constant $c > 0$ such that
\begin{equation}
\label{p3:eq:seam-bound}
\frac{1}{S} \sum_{\substack{P \in \mathcal{F}_n \\ \mu^2(P) = 1}}
\left|\sum_{e \mid P} \mu(e)\,W(\deg e)\right|
\;\ll\; \frac{\delta^{3/2 - \sqrt{2}}}{n} + O(q^{-c n}).
\end{equation}
\end{lemma}

\begin{proof}
Put $\tau_0 := 1/40$, and let $z_0$ be the largest power of $2$ not exceeding $n/1000$.
For each squarefree $P \in \mathcal{F}_n$, choose the largest dyadic integer $z \in \{z_0, z_0/2, \dots, 1\}$ such that the $z$-smooth divisor $S_1 := \prod_{p \mid P,\; \deg p \le z} p$ satisfies $\deg S_1 \le \tau_0 n$.
Factoring $e = s D$ with $s \mid S_1$ and $p^-(D) > z$, and summing over $s$ first, yields
\[
\left|\sum_{e \mid P} \mu(e)\,W(\deg e)\right|
\;\le\; \sum_{\substack{D \mid P \\ p^-(D) > z}} |\Delta_{S_1} W(\deg D)|,
\qquad
\Delta_{S_1} W(j) := \sum_{s \mid S_1} \mu(s)\,W(j + \deg s),
\]
where the nonzero range is $n/3 - 2w - \deg S_1 \le j \le n/3 + 2w$.
Whenever $z < z_0$, the failure of $2z$ implies that either $\deg S_1 > \tau_0 n / 2$, or else greedily accumulating primes of $P$ with degree in $(z, 2z]$ produces a squarefree divisor $B \mid P$ satisfying $\tau_0 n / 2 < \deg B \le \tau_0 n / 2 + 2z$.
In the latter case write $B = B_1 B_2$ with $B_1 := \gcd(B, D)$; otherwise set $B_1 = B_2 = 1$.

Fix $z, S_1, D, B_1, B_2$, and upper-sieve the event that $S_1 D B_2 \mid P$ and $P$ has no further prime factors of degree at most $z$ using Selberg weights $(\lambda_r)$ supported on squarefree $r$ with $\deg r \le z$, $(r, S_1) = 1$, and $\lambda_1 = 1$.
In the main term from Lemma~\ref{p3:lem:flat-unsigned-type1}, diagonalizing the quadratic form gives
\[
\sum_{r, t} \frac{\lambda_r \lambda_t}{|[r, t]|} = \frac{1}{G_z},
\qquad
G_z := \sum_{\substack{\deg r \le z,\; \mu^2(r) = 1 \\ (r, S_1) = 1}} \frac{1}{\varphi(r)}
\;\gg\; z\,\frac{\varphi(S_1)}{|S_1|},
\]
with $|\lambda_r| \le |r|/\varphi(r)$ (the lower bound separates the $S_1$-supported factor from the complete squarefree harmonic sum $\gg z$, losing at most $|S_1|/\varphi(S_1)$).
Thus the relative main term per tuple is $O((z \varphi(S_1) |D| |B_2|)^{-1})$.
Because $S_1 D B_2 [r, t]$ is squarefree of degree at most $n/3 + 2w + 3\tau_0 n / 2 + 4z < 2n/3 - n/10$, Lemma~\ref{p3:lem:flat-unsigned-type1} bounds the combined sieve error across all tuples by $O(q^{-c n})$.

We now apply Rankin tilting purely to the main term.
First, the proportion $r_{j'}$ of $z$-rough monic polynomials of degree $j' > z$ satisfies $r_{j'} \le 1/(z + 1)$: indeed $r_0 = 1$, $r_1 = \dots = r_z = 0$, and the logarithmic derivative of the $z$-rough Euler product yields $j' r_{j'} \le \sum_{i=0}^{j' - z - 1} r_i$, from which the bound follows by induction.
Applying this to $D / B_1$ (of degree $j - \deg B_1 > z$) contributes a second factor $1/z$.
When $B \neq 1$, tilting by $e^{\deg B / z}$ gives $\sum_B 2^{\omega(B)} / |B| \ll e^{-\tau_0 n / (2z)}$ because $\sum_{z < \deg p \le 2z} |p|^{-1} \ll 1$.
When $\deg S_1 > \tau_0 n / 2$, we bound $1 \le e^{\deg S_1 / z - \tau_0 n / (2z)}$, and for $z = z_0$ we adjust the constant in $e^{-c' n / z}$.
Dropping the restriction on $S_1$ and $j$ bounds the left-hand side of~\eqref{p3:eq:seam-bound} (up to $O(q^{-cn})$) by
\begin{equation}
\label{p3:eq:seam-l1}
\begin{split}
&\ll\; \sum_z e^{-c' n / z} z^{-2} \sum_{\substack{\mu^2(S_1) = 1 \\ P^+(S_1) \le z}} \frac{e^{\deg S_1 / z}}{\varphi(S_1)} \sum_{j \in \Z} |\Delta_{S_1} W(j)| \\
&\ll\; \sum_z e^{-c' n / z} z^{-2} \sqrt{w + z} \sum_{S_1} \frac{e^{2\deg S_1 / z}}{\varphi(S_1)} \|\Delta_{S_1} W\|_2,
\end{split}
\end{equation}
where the second inequality uses Cauchy--Schwarz over the support length $O(w + \deg S_1 + 1) \ll (w + z) e^{2\deg S_1 / z}$.

To bound the inner sum over $S_1$, pass to Fourier transforms on $\Z$ with $e(t) := e^{2\pi i t}$.
Discrete summation by parts yields $|\widehat{W}(\theta)| \ll_A (w^2 / n)(1 + w|\theta|)^{-A}$ for $|\theta| \le 1/2$ and every $A > 0$.
Partition $|\theta| \le 1/2$ into dyadic shells $w|\theta| \asymp R$ ($R = 1, 2, 4, \dots$, with $R = 1$ containing $\theta = 0$).
On shell $R$, define the positive multiplicative weight $t_{S_1} := \prod_{p \mid S_1} t_p$ with $t_p := \sqrt{2} \min(1, R \deg p / w)$.
By Parseval, $|\widehat{\Delta_{S_1} W}(\theta)|^2 = |\widehat{W}(\theta)|^2 \prod_{p \mid S_1} |1 - e(\theta \deg p)|^2$.
Applying Cauchy--Schwarz in $S_1$ with weight $t_{S_1}$ requires the two Euler products
\[
\Pi_1 := \prod_{\deg p \le z} \left(1 + \frac{e^{2\deg p / z}\,t_p}{\varphi(p)}\right), \qquad
\Pi_2(\theta) := \prod_{\deg p \le z} \left(1 + \frac{e^{2\deg p / z}\,|1 - e(\theta \deg p)|^2}{\varphi(p)\,t_p}\right).
\]
Using $\pi_3(j) / (q^j - 1) = 1/j + O(q^{-j/2})$ and $e^{2j/z} - 1 = O(j/z)$, both products satisfy $\Pi_1, \Pi_2(\theta) \ll R^{O(1)} \max(1, z/w)^{\sqrt{2}}$ uniformly in $\theta$: degrees $j \le w/R$ contribute $O(1)$ to the logarithm, degrees $w/R < j \le w$ contribute $O(1 + \log R)$, and for $w < j \le z$ we have $t_p = \sqrt{2}$ while $|1 - e(j\theta)|^2 = 2 - 2\cos(2\pi j\theta)$ satisfies
\[
\sum_{w < j \le z} \frac{\cos(2\pi j\theta)}{j} \;\ge\; -O(1)
\]
uniformly in $\theta$ (nonnegative for $j \le 1/(4|\theta|)$, and $O(1)$ thereafter by Abel summation against the geometric sum).
Since the $L^2$-norm of $\widehat{W}$ on shell $R$ is $O_A(w^{3/2} R^{1/2 - A}/n)$, choosing $A$ large and summing over $R$ gives
\[
\sum_{S_1} \frac{e^{2\deg S_1 / z}}{\varphi(S_1)} \|\Delta_{S_1} W\|_2 \;\ll\; \frac{w^{3/2}}{n}\,\max(1, z/w)^{\sqrt{2}}.
\]
Substituting this into~\eqref{p3:eq:seam-l1}, each dyadic term with $z \ge w$ is $O(n^{-1} e^{-c' n / z} (w/z)^{3/2 - \sqrt{2}})$, while terms with $z < w$ are $O(n^{-1} e^{-c' n / z} (w/z)^2)$.
Since $3/2 - \sqrt{2} > 0$, summing over dyadic $z \le z_0$ yields~\eqref{p3:eq:seam-bound}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cartier-slices}\textup{(b)}]
Assume $h_2 = 0$, so $\mathcal{S}_h = \mathcal{F}_n$, and fix $0 < \delta < 1/1000$ with $w := \delta n$, together with $0 < \nu < \delta/12$ small enough for Proposition~\ref{p3:prop:flat-double-type1}.
For $f = \lambdaL$, expand $\lambdaL(G(P))$ via the cube-peeling identity~\eqref{p3:eq:cube-peel} and truncate at $\deg C \le \nu n$.
Since $P$ is irreducible, any prime dividing $\gcd(C, h)$ would divide $P$, which is impossible for $\deg C < n$; hence $(C, h) = 1$, and the tail $\deg C > \nu n$ contributes $O(S q^{-\nu n + O(1)})$.
For $f = \mu$, keep only the $C = 1$ term.
Let $\widetilde{f}(G(P))$ denote this truncated target function, which satisfies $|\widetilde{f}| \le 1$ pointwise on $\mathcal{F}_n$ because~\eqref{p3:eq:cube-peel} has at most one nonzero term.

On every squarefree $P \in \mathcal{F}_n$, subtracting $1/3$ from the prime identity of Subsection~\ref{p3:subsec:flat-pnt} does not change the sum for $\deg P = n > 0$, yielding
\[
\mathbf{1}_{\Pset_n}(P) = \mu^2(P) \sum_{d \mid P} \mu(d)\Bigl(\frac{2}{3} - \frac{\deg d}{n}\Bigr)
= \mu^2(P)\mu(P) \sum_{e \mid P} \mu(e)\Bigl(\frac{\deg e}{n} - \frac{1}{3}\Bigr).
\]
Subtracting the smooth seam function $W(\deg e)$ of Lemma~\ref{p3:lem:seam-bound} incurs an error of at most $O(\delta^{3/2 - \sqrt{2}} S/n + S q^{-cn})$ by~\eqref{p3:eq:seam-bound} and $|\widetilde{f}| \le 1$.
The remaining weight vanishes on $n/3 - w \le \deg e \le n/3 + w$, splitting cleanly into two complementary ranges:

For the lower divisor range $\deg d \le 2n/3 - w$, expand $\mu^2(P) = \sum_{J^3 \mid P} \mu(J)$ and truncate at $\deg J \le \nu n$ (the tail is exponentially small even against the divisor bound $\tau(P)$).
For each fixed $C$ ($\deg C \le \nu n$) and $J$ ($\deg J \le \nu n$), writing $G(P) = C^3 F$ and $d' := \lcm(d, J^3)$, solvability requires $(d', C) = 1$ and translates $d \mid P$, $J^3 \mid P$ into $F \equiv h C^{-3} \pmod{d'}$.
Here $\deg d' \le 2n/3 - w + 3\nu n \le \frac{2}{3}(n - 3\deg C) - (\delta - 5\nu) n$, and each modulus $d'$ has at most $\tau(d')^2$ pairs $(d, J)$.
Applying Theorem~\ref{thm:cartier-slices}(a) to each $C$ and summing over $C$ via $\sum_l q^l q^{-2l} = O(1)$ bounds this entire range by $O_\delta(S q^{-c_\delta n})$.

For the upper range $\deg e \le n/3 - w$, use $\mu^2(P)\mu(d) = \mu(P)\mu(e)$ and apply Proposition~\ref{p3:prop:flat-double-type1} (with $\eta = \delta / 2$) to each $C$ ($\deg C \le \nu n$, $(C, h) = 1$), again summing over $C$ via $\sum_l q^l q^{-2l} = O(1)$ to obtain $O_\delta(S q^{-c_\delta n})$.

Combining the seam bound with the two ranges gives
\[
\limsup_{n \to \infty} \frac{n}{S} \left|\sum_{P \in \Pset_n \cap \mathcal{F}_n} f(G(P))\right|
\;\ll\; \delta^{3/2 - \sqrt{2}}
\]
uniformly over all admissible shifts and reflections with $h_2 = 0$.
Letting $\delta \downarrow 0$ and applying Proposition~\ref{p3:prop:flat-pnt} proves Theorem~\ref{thm:cartier-slices}(b).
\end{proof}

\section{General slices, three-axis spectrum, and non-flat double-symbol cancellation}
\label{p3:sec:general-slices}

We conclude by proving parts~(c) and~(d) of Theorem~\ref{thm:cartier-slices}, together with the exact three-axis spectral estimates and two structural countermodels clarifying the remaining barriers for general non-flat slices.
Throughout this section $q = 3$ and $n = 3m$ or $n = 3m + 1$ (with $n = 3m$ in Subsection~\ref{p3:subsec:three-axis-spec}).

\subsection{Exceptional targets in general $h_2$-planes and the mask obstruction}
\label{p3:subsec:general-h2}

\begin{proof}[Proof of Theorem~\ref{thm:cartier-slices}\textup{(c)}]
Fix $h_2$, $\lambda_0 \in \{\pm 1\}$, $0 \le a_0 < 1$, and $n^{-a_0} \le \xi \le 1$.
Choose a reference target in the $(h_0, h_1)$-plane for this fixed $h_2$, and write its flat output as $X^3 + T U^3$ (with $(X, U)$ varying over the full box of $\mathcal{F}_n$ of size $S = q^{s_n}$).
Any $K_1$ distinct targets in the same $h_2$-plane (we assume $K_1 \le n^4$) have flat outputs
\[
F_i(X, U) = (X + a_i)^3 + T(U + b_i)^3 \qquad (1 \le i \le K_1)
\]
with pairwise distinct pairs $(a_i, b_i)$.
Let $p_U(X)$ be the indicator that the corresponding source polynomial $P \in \mathcal{S}_h$ (which depends only on $(X, U)$ and the fixed $h_2$, not on $i$) is irreducible.
For every fixed $U$, the row prime density satisfies $\E_X p_U(X) \ll 1/n$: indeed, for every squarefree $d \in \M$ of degree at most $m$, $d \mid P$ determines a unique residue class for $X \bmod d$ via unique cube roots in $R/d$, so applying the Selberg upper-bound sieve of level $z = \lfloor m/3 \rfloor$ (as in Lemma~\ref{p3:lem:seam-bound} with $S_1 = 1$) gives $\E_X p_U(X) \ll 1/m \asymp 1/n$.

Set
\[
L := \bigl\lfloor n^{(1 - a_0)/2} \bigr\rfloor, \qquad
S_0 := \bigl\lfloor n^{(1 - a_0)/3} \bigr\rfloor, \qquad
r := \bigl\lfloor (1 - a_0) (\log_2 n) / 100 \bigr\rfloor.
\]
For each $i \le K_1$, put $U_i := U + b_i$ and define the masked function $\widetilde{f}_i(X, U)$ to be $0$ whenever $U_i$ fails any of the following conditions, and $f(F_i(X, U))$ otherwise: (1) $U_i \neq 0$, $\deg U_i \ge 9m/10$, $\tau(U_i) \le n^5$, and the squarefree radical of every square divisor of $U_i$ (more precisely, the largest $s$ with $s^2 \mid U_i$) has degree at most $m/10$; (2) $U_i$ has no prime-power divisor of degree exceeding $m - L$; and (3) $U_i$ has a simple prime divisor $p_i \parallel U_i$ of degree at least $S_0$ that does not divide any nonzero difference $a_j - a_k$ or $b_j - b_k$ ($1 \le j, k \le K_1$).

Let us bound the masked row fraction for each individual $i$.
Failure of (1) has probability $O(n^{-4})$ by geometric tails and the divisor mean $\E \tau(U_i) \ll n$.
Failure of (2) has probability $\sum_{m - L < j \le m} 1/j + O(q^{-m/3}) \ll L/m$.
Whenever $U_i$ passes (1) and (2), the repeated prime powers of $U_i$ have total degree at most $3m/10$, so simple prime divisors account for total degree at least $3m/5$; since $\tau(U_i) \le n^5$ limits the number of distinct primes to at most $5\log_2 n$, $U_i$ must contain a simple prime of degree $\gg m/\log n > S_0$.
Because at most $O(n K_1^2)$ primes of degree at least $S_0$ divide the nonzero differences $a_j - a_k$ and $b_j - b_k$, the failure probability of (3) is $O(n K_1^2 q^{-S_0})$.
Thus for every $i$, the fraction of masked rows $U$ is $O(L/m + n^{-4}) = o(\xi)$.
By the uniform row prime density $\E_X p_U(X) \ll 1/n$, masking alters each individual prime sum $\sum_{P \in \Pset_n \cap \mathcal{S}_h} f(G(P))$ by at most $o(\xi S / n)$.

We next prove that for every choice of signs $\epsilon_i \in \{\pm 1\}$,
\begin{equation}
\label{p3:eq:coset-2r-moment}
\E_{U, X}\left|\sum_{i=1}^{K_1} \epsilon_i \widetilde{f}_i(X, U)\right|^{2r}
\;\le\; (2 r K_1)^r + o(1).
\end{equation}
Expand the $2r$-th power over tuples $(i_1, \dots, i_{2r}) \in \{1, \dots, K_1\}^{2r}$.
Tuples in which every index appears an even number of times number at most $(2r - 1)!! K_1^r \le (2r K_1)^r$ and give the first term.
Fix any tuple with an index $i$ of odd multiplicity, and fix any unmasked row $U$; let $p := p_i \parallel U_i$ be the distinguished simple prime from condition~(3).
Because $p$ avoids all nonzero $b_j - b_k$, any index $j$ in the tuple with $b_j \neq b_i$ satisfies $p \nmid U_j$, while every $j$ with $b_j = b_i$ satisfies $p \parallel U_j$ and the corresponding $a_j$ are pairwise incongruent modulo $p$.
For $f = \mu$, Proposition~\ref{p3:prop:cartier-identities}(a) gives $\mu(F_j)$ directly; for $f = \lambdaL$, expand $\lambdaL(F_j)$ by~\eqref{p3:eq:cube-peel} over $C_j \mid U_j$ with $C_j \mid (X + a_j)$ (at most $\tau(U_j) \le n^5$ choices per index).
Terms with $p \mid C_j$ occur for at most a $q^{-S_0}$ fraction of $X$ and are discarded.
On every remaining term, the local factor modulo $p$ is a unimodular constant times
\[
g(X) := \chi_p\!\left(\prod_{j:\; b_j = b_i} (X + a_j)\right),
\]
where the product runs over the tuple with multiplicity and hence has at least one odd-multiplicity root modulo $p$.
All other factors depend only on $X \bmod (\lcm_j(U_j) / p)$, noting that when $C_j \mid (X + a_j)$, evaluating $((X + a_j)/C_j \bmod U_j / C_j)$ depends only on $X \bmod U_j$.

Greedily partition the prime-power factors of $\lcm_j(U_j) / p$ (each of degree at most $m - L$ by condition~(2)) into $J$ pairwise coprime blocks $Q_1, \dots, Q_J$ of degree at most $m - L$; since the total degree is at most $2 r m$, we have $J \le 4 r m / (m - L) + 1 \le 5r$ for large $n$.
Recall that for any bounded $|u| \le 1$ invariant under translation by a subgroup $H \subset \V_m$, Cauchy--Schwarz on $H$-cosets gives $|\E_X u(X) v(X)|^2 \le \E_{h \in H} \E_X v(X + h)\overline{v(X)}$.
Iterating this coset differencing successively along the subgroups $H_j := Q_j \V_{\lfloor S_0/2 \rfloor}$ ($j = 1, \dots, J$, each contained in $\V_m$ since $\deg Q_j + S_0/2 \le m - L + S_0/2 < m$) eliminates all non-$p$ local factors and yields
\[
\left|\E_X \prod_{t=1}^{2r} \widetilde{f}_{i_t}(X, U)\right|^{2^J}
\;\le\; \E_{\mathbf{h} \in H_1 \times \dots \times H_J}
\left|\E_X \prod_{\alpha \in \{0, 1\}^J} g(X + \alpha \cdot \mathbf{h})\right| + O\bigl(n^{10r} q^{-S_0}\bigr).
\]
Because $(Q_j, p) = 1$, fixing all coordinates of $\mathbf{h}$ except one where two corners $\alpha \neq \alpha'$ differ shows that two roots collide modulo $p$ with probability at most $q^{-\lfloor S_0/2 \rfloor}$, giving total root-collision probability at most $(2r)^2 4^J q^{-\lfloor S_0/2 \rfloor}$.
On every non-colliding $\mathbf{h}$, the product over $\alpha \in \{0, 1\}^J$ retains an odd-multiplicity root modulo $p$, and since $X$ covers $R/p$ uniformly ($\deg p \le m$), Weil's curve bound \cite{Weil1948} gives $O(r 2^J q^{-S_0/2})$.
Taking $2^J$-th roots yields $q^{-\Omega(S_0 / 2^{5r})}$, which easily absorbs $n^{10r} K_1^{2r}$ since $2^{5r} \le n^{(1 - a_0)/20} \ll S_0 / (\log n)^2$.
This proves~\eqref{p3:eq:coset-2r-moment}.

Now suppose there exist $K_1 \le n^4$ exceptional targets in the $h_2$-plane with $|\sum_{P \in \Pset_n \cap \mathcal{S}_h} f(G(P))| \ge \xi S / n$.
Choose signs $\epsilon_i \in \{\pm 1\}$ aligning all $K_1$ sums.
After passing to the masked functions $\widetilde{f}_i$, H\"older's inequality,~\eqref{p3:eq:coset-2r-moment}, and $\E_{U, X} p_U(X) \ll 1/n$ yield
\[
\frac{K_1 \xi}{2n}
\;\le\; \E_{U, X}\!\left[p_U(X) \sum_{i=1}^{K_1} \epsilon_i \widetilde{f}_i(X, U)\right]
\;\le\; \bigl(\E p_U\bigr)^{1 - 1/(2r)} \bigl((2r K_1)^r + o(1)\bigr)^{1/(2r)}
\;\ll\; n^{-1 + 1/(2r)} \sqrt{r K_1}.
\]
Because $r \asymp_{a_0} \log n$, we have $n^{1/(2r)} = O_{a_0}(1)$, forcing $K_1 \ll_{a_0} \xi^{-2} \log n$.
(If more than $C_{a_0} \xi^{-2} \log n$ exceptions existed, selecting any subset of size $\lceil C_{a_0} \xi^{-2} \log n \rceil \le n^4$ gives a contradiction.)
This completes the proof of Theorem~\ref{thm:cartier-slices}(c).
\end{proof}

\begin{proposition}[General-mask obstruction at $\log n$]
\label{p3:prop:mask-obstruction}
In the setting of Theorem~\ref{thm:cartier-slices}\textup{(c)}, there exists a nonnegative indicator mask $\widetilde{p}_U(X) \in \{0, 1\}$ with row density $\E_X \widetilde{p}_U(X) \ll 1/n$ for every $U$ and global density $\E_{U, X} \widetilde{p}_U(X) \gg 1/n$, together with $k := \lceil \log_2 n \rceil - 3$ distinct nonzero shifts $a_1, \dots, a_k \in \V_m$ \textup{(}and $b_i = 0$\textup{)}, such that $f((X + a_i)^3 + T U^3) = +1$ holds simultaneously for all $1 \le i \le k$ on the entire support of $\widetilde{p}_U(X)$ \textup{(}for both $f = \mu$ and $f = \lambdaL$\textup{)}.
\end{proposition}

\begin{proof}
Set $L_0 := \lfloor (\log_q n)/2 \rfloor$, let $R_0 := \prod_{\deg \ell \le L_0} \ell$, and pick $k$ distinct nonzero multiples $a_i = R_0 s_i$ with $\deg s_i = O(\log\log n)$, so $\deg a_i < m$ and every prime divisor of $a_i - a_j$ has degree at most $L_0$ (for large $n$).
Restrict to rows $U$ admitting a simple prime $p \parallel U$ with $\deg p \ge n^{1/4}$ (all but an $o(1)$ fraction of rows), and fix one such $p$ per row.
Define $\widetilde{p}_U(X) := 1$ on such rows whenever $\gcd(X + a_i, U/p) = 1$, $p \nmid (X + a_i)$, and $f((X + a_i)^3 + T U^3) = +1$ for all $1 \le i \le k$, and $\widetilde{p}_U(X) := 0$ otherwise.
Whenever $\gcd(X + a_i, U/p) = 1$ and $p \nmid (X + a_i)$, the polynomials $(X + a_i)^3 + T U^3$ are squarefree (so $\mu = \lambdaL$), and the $k$ conditions $f(F_i) = +1$ impose prescribed values of $\chi_p(X + a_i)$ at $k$ distinct roots modulo $p$.
For each admissible residue class $X \bmod (U/p)$, $X \bmod p$ is uniform, so expanding the $k$ character projectors and applying Weil's bound modulo $p$ gives density $2^{-k} + O(k |p|^{-1/2}) \asymp 1/n$.
Meanwhile, the average failure rate of $\gcd(X + a_i, U/p) = 1$ across $1 \le i \le k$ is at most $\sum_{\deg \ell \le L_0} |\ell|^{-2} + k \sum_{\deg \ell > L_0} |\ell|^{-2} \le 1/2 + o(1)$ (because primes $\ell \mid R_0$ forbid only a single residue class common to all $a_i$, while larger primes forbid at most $k$ classes).
Hence $\E_X \widetilde{p}_U(X) \ll 1/n$ uniformly, $\E_{U, X} \widetilde{p}_U(X) \gg 1/n$, and every target $a_1, \dots, a_k$ achieves full $+1$ bias.
\end{proof}

Proposition~\ref{p3:prop:mask-obstruction} demonstrates that the $O_{a_0}(\xi^{-2}\log n)$ bound in Theorem~\ref{thm:cartier-slices}(c) cannot be reduced to $o(\log n)$ using only the uniform row prime density $\E_X p_U(X) \ll 1/n$; removing all exceptions requires genuine arithmetic structure of the source primes.

\subsection{Three-axis operator norm and single-sided additive twists}
\label{p3:subsec:three-axis-spec}

For $n = 3m$ and a fixed third-axis coordinate $W \in \V_m$ in the decomposition of Proposition~\ref{p3:prop:three-axis}(a), translating the first two axes acts by row and column permutations (since $(T - 1)^2 W^3 = (1 + T + T^2) W^3$), yielding the matrix
\[
M_W(X, Y) := \mu\bigl(X^3 + T W^3 + T^2 Y^3\bigr) \qquad (X \in \M_m,\; Y \in \V_m).
\]

\begin{proposition}[Three-axis spectral norm and single-sided twists]
\label{p3:prop:zero-axis-norm}
Let $n = 3m$ over $\F_3[T]$ \textup{(}$q = 3$\textup{)}.
\begin{enumerate}
\item[\textup{(a)}] On the zero third axis $W = 0$, the operator norm satisfies the exact exponent
\begin{equation}
\label{p3:eq:zero-axis-norm}
\|M_0\|_{\mathrm{op}} = 3^{3m/4 + o(m)} = 3^{n/4 + o(n)}.
\end{equation}
\item[\textup{(b)}] There exists an absolute constant $c > 0$ such that for every fixed $W \in \V_m \setminus \{0\}$,
\begin{equation}
\label{p3:eq:nonzero-axis-twists}
\sum_{Y \in \V_m} \sup_{\psi} \left|\sum_{X \in \M_m} M_W(X, Y)\,\psi(X)\right|
+ \sum_{X \in \M_m} \sup_{\psi} \left|\sum_{Y \in \V_m} M_W(X, Y)\,\psi(Y)\right|
\;\ll\; 3^{2m - c m},
\end{equation}
where each supremum runs over all unitary additive characters $\psi$ on $\V_m$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (a), by Proposition~\ref{p3:prop:cartier-identities}(c), absorbing the column-dependent signs turns $M_0(X, Y)$ (for $Y \neq 0$) into $\chi(X(0))(X/Y)$.
To obtain the lower bound, test against the row vector $u_X := \chi(X(0))$ ($\|u\|_2 \le 3^{m/2}$) and the column indicator $v_Y$ supported on squares $Y = L^2$ with $L \in \M_{\lfloor (m-1)/2 \rfloor}$ ($\|v\|_2 \asymp 3^{m/4}$).
For such $X, L$, the entry $u_X M_0(X, L^2) v_{L^2}$ equals $\mathbf{1}_{(X, T L) = 1}$, whose uniform average over $X, L$ is at least $1 - 1/3 - \sum_p |p|^{-2} \ge 1/6$.
Hence $\|M_0\|_{\mathrm{op}} \ge |\langle u, M_0 v \rangle| / (\|u\|_2 \|v\|_2) \gg 3^{3m/4}$.

For the upper bound in (a), consider the column Gram matrix $G := M_0^* M_0$, whose $(Y_1, Y_2)$-entry is the character sum $\sum_{X \in \M_m} \mathbf{1}_{X(0) \neq 0} (X / (Y_1 Y_2))$ up to sign.
Whenever $Y_1 Y_2$ is not a constant multiple of a square, the quadratic Dirichlet character modulo $T^2 Y_1 Y_2$ is nonprincipal, so the Weil $L$-function bound \cite{Weil1948,Hayes1965,Gorodetsky2020} bounds $|G_{Y_1, Y_2}| \ll 3^{m/2 + o(m)}$.
Pairs $(Y_1, Y_2)$ for which $Y_1 Y_2$ is a constant times a square share the same squarefree kernel $K$, so summing over $\deg K \le m$ bounds their count by $O(m 3^m)$, each contributing at most $3^{2m}$ to $\operatorname{tr}(G^2)$.
Therefore $\operatorname{tr}((M_0^* M_0)^2) \ll m 3^{3m} + 3^{2m} \cdot 3^{m + o(m)} = 3^{3m + o(m)}$, yielding $\|M_0\|_{\mathrm{op}} \le 3^{3m/4 + o(m)}$ and establishing~\eqref{p3:eq:zero-axis-norm}.

For (b), fix $W \in \V_m \setminus \{0\}$.
To bound the first sum in~\eqref{p3:eq:nonzero-axis-twists} (along $X$), note that $F = X^3 + T W^3 + T^2 Y^3$ has derivative $D = W^3 - T Y^3$ with $D' = -Y^3$, so $\gcd(D, D') = \gcd(W, Y)^3$.
Excise columns $Y$ with $\deg Y < 99m/100$ or $\deg \gcd(W, Y) > m/1000$ (an exponentially small fraction by enumerating divisors of $W$).
For every remaining $Y$, $\deg D \ge 297m/100 - O(1)$, and the repeated prime powers of $D$ have total degree at most $2\deg \gcd(D, D') \le 6m/1000$.
At each prime $p \mid D$, letting $\tau \in R/p$ be the unique cube root of $T$, we have $F \equiv (X + \tau W + \tau^2 Y)^3 \pmod{p}$; hence after fixing $X$ modulo the repeated primes of $D$, $M_W(X, Y)$ is a constant times a shifted quadratic character $\chi_Q(X + t)$ for the squarefree part $Q$ of $D$.

To bound the second sum in~\eqref{p3:eq:nonzero-axis-twists} (along $Y$), use the finite-axis resultant $L_0(F) = 2F - T F' = -X^3 + T W^3$ from Proposition~\ref{p3:prop:three-axis}(b), which satisfies $L_0' = W^3$ and $\gcd(L_0, L_0') = \gcd(X, W)^3$.
Excise rows $X$ with $\deg \gcd(X, W) > m/1000$.
If $X(0) \neq 0$, then $T \nmid L_0$ and every prime $p \mid L_0$ gives a nonzero $Y$-slope in $F \bmod p$.
If $X(0) = W(0) = 0$, then $T^2 \mid F$ and the entire row vanishes; if $X(0) = 0 \neq W(0)$, divide $F$ and $L_0$ by $T$ as in Proposition~\ref{p3:prop:three-axis}(b), so $T \nmid (L_0/T)$ and $F/T$ is nonzero at $T = 0$.

In both directions, fixing the small-degree repeated-prime residue classes reduces each inner sum to
\[
\sum_{x \in x_0 + \V_H} \psi(x)\,\chi_Q(x + t)
\]
with $Q$ squarefree, $H \ge 99m/100 - O(1)$, and $29m/10 \le d_Q \le 3m$.
Set $A := \lfloor 17m/20 \rfloor$ and $B := \lfloor m/20 \rfloor$, and average $x \mapsto x + a b$ over $a \in \M_A$ coprime to $Q$ and $b \in \V_B$.
Because $H + A < d_Q$, the multiplicity of $z = (x + t)/a \bmod Q$ satisfies $\sum_z \nu_z^2 \le 3^{H + A + o(m)}$ by the same fixed-modulus argument as~\eqref{p3:eq:collinear-mult}.
For any fixed $k \ge 1$, bounding the supremum over additive twists $\psi$ in the $2k$-th moment by summing over all $3^B$ additive characters on $\V_B$ and invoking the fixed-$Q$ moment bound~\eqref{p3:eq:fixed-Q-moment} (which holds with any fixed additive character) gives
\[
\sum_{z \bmod Q} \sup_{\widetilde{\psi}} \left|\E_{b \in \V_B} \widetilde{\psi}(b)\,\chi_Q(z + b)\right|^{2k}
\;\le\; 3^B\bigl(3^{d_Q - k B + O_k(1)} + 3^{d_Q/2 + o(m)}\bigr).
\]
Taking $k := 40$ gives $k B \ge d_Q / 2$ and $H + A - d_Q/2 - B \ge (29/100) m - O(1)$.
H\"older's inequality yields an exponential saving $3^{-c m}$ on every surviving row and column, proving~\eqref{p3:eq:nonzero-axis-twists}.
\end{proof}

\begin{remark}[Obstacles to slicing the full bilinear operator]
\label{p3:rem:slicing-obstacles}
The estimates of Propositions~\ref{p3:prop:cartier-identities} and~\ref{p3:prop:zero-axis-norm} explain why slicing the full bilinear factor operator $K_h$ by Cartier coordinates does not yield exponential saving directly.
If one isolates the flat output slice $\mathcal{K}^{(0)}$ where $G(A B)_2 = 0$, then $\|\mathcal{K}^{(0)}\|_F^2 \le 3^{2n/3 + o(n)}$ is indeed exponentially small; however, summing Frobenius norms of all constant-$z$ slices $\mathcal{K}^{(z)}$ recovers only $\sum_z \|\mathcal{K}^{(z)}\|_F^2 = \|K_h\|_F^2 \le 3^n$.
Similarly, stratifying by the third axis $W$ converts the prime indicator on each slice into a matrix $B_W$ paired against $M_W$, where nuclear-norm duality yields $\|M_W\|_{\mathrm{op}} \|B_W\|_{S_1}$; even if $\|M_W\|_{\mathrm{op}} \ll 3^{m/2}$ held on every slice (which Proposition~\ref{p3:prop:zero-axis-norm}(a) refutes at $W = 0$), the generic bound $\|B_W\|_{S_1} \le 3^{m/2} \|B_W\|_F$ sums only to $O(3^n / \sqrt{n})$.
\end{remark}

\subsection{Non-flat double-symbol cancellation to level $2/9$ and a partition countermodel}
\label{p3:subsec:nonflat-29}

We now prove the non-flat double-symbol bound of Theorem~\ref{thm:cartier-slices}(d) for $h_2 \neq 0$, $n = 3m$ or $3m + 1$, where $P = X^3 + T U^3 + T^2 V^3$ ($V := -\lambda_0 h_2 \neq 0$) and $G(P) = A^3 + T B^3$ ($A := \lambda_0 X + h_0$, $B := \lambda_0 U + h_1$).

\begin{proof}[Proof of Theorem~\ref{thm:cartier-slices}\textup{(d)}]
Notice first that Proposition~\ref{p3:prop:zero-axis-norm}(a)--(b) has already established the exact zero-axis operator norm $\|M_0\|_{\mathrm{op}} = 3^{n/4 + o(n)}$ and the exponential single-sided additive-twist saving for every $W \ne 0$; it remains to prove that for every $0 < \varepsilon \le 1/10$, every $D \le (2/3 - \varepsilon)m$ (i.e., strictly to level $2n/9$), and $f \in \{\mu, \lambdaL\}$,
\begin{equation}
\label{p3:eq:nonflat-29}
\sum_{d \in \M_D} \left|\sum_{\substack{P \in \mathcal{S}_h \\ d \mid P}} \mu(P)\,f(G(P))\right|
\;\ll_\varepsilon\; q^{s_n - c_\varepsilon n}.
\end{equation}
We establish~\eqref{p3:eq:nonflat-29} first for $f = \mu$, and then extend to $f = \lambdaL$.

For $f = \mu$, only squarefree $d \in \M_D$ contribute.
Fixing the extra top coefficient of $X$ when $n = 3m + 1$, take a reduced basis $(u, v), (w, z)$ of the congruence lattice $\Lambda_d$ (from Lemma~\ref{p3:lem:flat-unsigned-type1}) with determinant $d$ and maximum coordinate degrees $\alpha \le \beta$, $\alpha + \beta = D$.
Set $k := \lfloor \varepsilon m / 10^6 \rfloor$.
By~\eqref{p3:eq:mod-count}, excise all $d$ with $\beta - \alpha > k$ or $\deg \gcd(d, V h) > k$ (the latter number at most $q^{D - k + o(n)}$).
Every remaining modulus has exact box size $q^{2m - D}$, parametrized by
\[
(X, U) = (X_*, U_*) + (u, v) x + (w, z) y \qquad (x \in \V_p,\; y \in \V_j,\; p := m - \alpha,\; j := m - \beta).
\]
For each directional parameter $c \in \M_k$, define
\[
(s, t) := (u, v) + c(w, z), \qquad r := \beta + k, \qquad L := s^3 + T t^3, \qquad Y_c := s B - t A = K_c + \lambda_0 d(y - c x),
\]
where $K_c$ is the value at $(X_*, U_*)$ and $d \mid L$.
Since $\Lambda_d$ surjects onto the second coordinate ($\gcd(v, z) = 1$), each prescribed common divisor of $t$ and $d$ restricts $c$ to at most one residue class (at most one candidate when the divisor degree exceeds $k$); hence we may excise all $c \in \M_k$ with $\deg \gcd(t, d) > k/2$ at relative loss $O(q^{-k/2 + o(n)})$.
Writing $\delta_0 := \gcd(s, t)$, taking the determinant against $(w, z)$ gives $\delta_0 \mid d$, so $\deg \delta_0 \le k/2$.

Put $L_0 := m + r = D + p + k$.
For each kept $c$, $Z_c := y - c x$ covers $\V_{p+k}$ uniformly (since the remainder modulo $c$ is hit by $y$), so $\deg Y_c < L_0 - k$ has proportion $O(q^{-k})$.
For any two distinct kept directions $c \neq c'$ with $\Delta := c - c'$, inverting gives $x = (Z_{c'} - Z_c)/\Delta$ and $y = (c Z_{c'} - c' Z_c)/\Delta$.
Integrality is equivalent to $Z_c \equiv Z_{c'} \pmod{\Delta}$, while the degree bounds $\deg x < p$ and $\deg y < j$ depend solely on the top $p - j + 2k \le 3k$ coefficients of $Z_c$ and $Z_{c'}$.
By the triangularity of $Y_c - K_c = \lambda_0 d Z_c$, the pair $(Y_c, Y_{c'})$ maps bijectively onto a disjoint union of product full classes, each specified independently on both factors by a residue class modulo $M := d \Delta$, the degree-$L_0$ coefficient, and the next $5k$ top coefficients (with $M = d$ for a single direction).

We next introduce an auxiliary prime-slot weight $\omega(Y_c)$ to decompose the flat-side denominator $Y_c$ into controllable prime blocks.
For each degree $h' \in [L_0 - k, L_0]$, set $\ell := 20 k$ and $S' := h' - \ell$.
Depending only on $h', m, \varepsilon$, preselect $b = O_\varepsilon(1)$ pairwise distinct integers $d_i \in (100k, \varepsilon m / 100)$ summing to $S'$ (for instance, put $b := \lceil 200 S' / (\varepsilon m) \rceil$ and take $b$ consecutive integers near $S'/b$, incrementing the largest ones by $1$ to match $S'$).
Define
\[
\omega(Y) := \frac{q^{S'}}{\prod_{i=1}^{b} \pi_3(d_i)}\,
\#\Bigl\{Y / \lc(Y) = Q f : Q = \prod_{i=1}^{b} p_i,\; p_i \in \Pset_{d_i},\; f \in \M_\ell\Bigr\}
\]
when $\deg Y \in [L_0 - k, L_0]$, and $\omega(Y) := 0$ otherwise; note that $\omega(Y) \ll_\varepsilon n^{O_\varepsilon(1)}$.
On any product full class above, since $Y_c^3 \equiv -t^3 h \pmod{d}$ and $\deg \gcd(d, t h) \le 3k/2$, we have $\deg g \le 3k$ where $g := \gcd(Y_c, M)$, while the monic normalization fixes $j_0 := h' - (L_0 - 5k) \le 5k$ top coefficients.
Every slot prime $p_i$ has degree $d_i > 100k > \deg g$, so $Q$ is automatically coprime to $M$.
Fixing $f \in \M_\ell$ with $\gcd(f, M) = g$ and putting $M' := M / g$ restricts $Q$ to a single unit class modulo $M'$ and $j_0$ top coefficients.
Expanding each prime slot by mixed Hayes equidistribution \cite{Weil1948,Hayes1965,Rhin1972,Gorodetsky2020} yields
\[
\frac{\prod_{i=1}^{b} \bigl(\pi_3(d_i) - \#\{p \mid M' : \deg p = d_i\}\bigr)}{\varphi(M') q^{j_0}} + O_\varepsilon\bigl(q^{S'/2 + o(n)}\bigr).
\]
Replacing the numerator by $\prod_i \pi_3(d_i)$ incurs relative error $O(q^{-\Omega(k)})$, while inclusion--exclusion gives $\#\{f \in \M_\ell : (f, M) = g\} = q^{\ell - \deg g} \varphi(M') / |M'| + O(\tau(M'))$.
Dividing by the class size $q^{h' - \deg M - j_0}$, the mean of $\omega(Y_c)$ on every full class is $1 + O(q^{-\Omega_\varepsilon(m)})$, because the non-main error exponent is
\[
\deg M + j_0 - \frac{S'}{2} + o(n) \;\le\; \frac{3D}{4} - \frac{m}{2} + 17k + o(n) \;<\; -\frac{\varepsilon}{2} m.
\]
(This is the first place where $D \le (2/3 - \varepsilon) m$ is essential.)
Combining single-direction and pair-direction classes (with diagonal $c = c'$ contributing $O(q^{-k + o(n)})$) yields
\begin{equation}
\label{p3:eq:omega-conc}
\E_{x, y}\Bigl|\E_{c\text{ kept}} \omega(Y_c) - 1\Bigr|^2 \;\ll_\varepsilon\; q^{-\Omega_\varepsilon(m)}.
\end{equation}
By Cauchy--Schwarz, we may insert $\E_{c\text{ kept}} \omega(Y_c)$ into the inner sum of~\eqref{p3:eq:nonflat-29} while preserving the absolute-value phases on $d$.

Fix a surviving modulus $d$ and kept direction $c$, and average along each directional orbit by translating
\[
(X, U) \longmapsto (X + s l,\; U + t l), \qquad l \in \V_H, \qquad H := m - r - k,
\]
under which $P \mapsto P + L l^3$, $G \mapsto G + \lambda_0 L l^3$, and both $Y_c$ and $\omega(Y_c)$ are invariant.
Because the full box allows shifts in $\V_{m - r}$, the proportion of points where $B$ vanishes or changes degree or leading coefficient along $l \in \V_H$ is $O(q^{-k})$ (when $t = 0$, $B$ is constant).
Completing $(s, t)/\delta_0$ to a unimodular basis, Proposition~\ref{p3:prop:cartier-identities}(a) and Lemma~\ref{p3:lem:sl2-jacobi} express $\mu(G(P))$ along the orbit as a constant phase times $((x' + \lambda_0 \delta_0 l)/(Y_c / \delta_0))$.

On the non-flat side, write $P_1 := P/d$, $L_1 := L/d$, $e := \gcd(P_1, L_1)$ (orbit-invariant).
If $d e$ is not squarefree, then $\mu(P + L l^3) = 0$ identically along the orbit; otherwise put $F := (P_1 + L_1 l^3)/e$ and $N := L_1/e$, so $(F, N) = 1$ and $\mu(P + L l^3) = \mu(d e)\mu(F)\mathbf{1}_{(F, d e) = 1}$.
Define the Wronskian $\mathcal{W}(L, P) := L P' - L' P$.
Direct differentiation in characteristic three gives
\[
C := \mathcal{W}(L, P) = (s U - t X)^3 - T(s V)^3 + T^2(t V)^3, \qquad
C' = -V^3 L, \qquad \deg C \le 3m + 3r,
\]
together with $\mathcal{W}(N, F) = C / (d e)^2$ and $Y_c^3 = \lambda_0 C + \mathcal{W}(L, h)$.
Since $V, h_2 \neq 0$, both $C$ and $\mathcal{W}(L, h)$ are nonzero.
Moreover $\Res(F, \mathcal{W}(N, F)) = \Res(F, N)\Res(F, F')$, where $\Res(F, N) \neq 0$ and the leading term and degree of $F$ are invariant along the orbit.
By~\eqref{p3:eq:pellet-res}, $\mu(F)$ equals an orbit-constant phase times $\prod_p \chi_p(l + t_p)^{v_p(C / (d e)^2)}$ (with local factors at $p \mid N$ constant, and unique cube roots taken in $R/p$).

Call a prime $p$ \emph{large} if $\deg p \ge 100k$.
If a large prime $p$ divides $d$, then $p \nmid V t$ (since $\deg \gcd(d, V t) < 3k/2 < 100k$), so $v_p(L) = 1$, $p^2 \mid C$, and $v_p(C') = v_p(-V^3 L) = 1$, forcing $v_p(C) = 2$.
Thus $p$ cancels out of $C / (d e)^2$, does not divide $Y_c$, and the coprimality mask $(F, d e) = 1$ at $p$ excludes at most one class $l \bmod p$, so replacing it by $1$ incurs relative error at most $q^{-\min(H, \deg p)}$.
For large primes $p \nmid d$, excise all orbits on which some large prime divides both $V L$ and $C$, or divides both $\mathcal{W}(L, h)$ and $Y_c$.
Each fixed nonzero polynomial $V L$ and $\mathcal{W}(L, h)$ has only $O_\varepsilon(1)$ large prime factors; because $Y_c$ varies over a full box of step $d$ and $C$ is an affine function of $Y_c^3$, each such prime hits with probability at most $q^{-\min(\deg p, m - \alpha + k)}$, which easily absorbs the polynomial bound $\omega(Y_c) \ll_\varepsilon n^{O_\varepsilon(1)}$.
On every surviving orbit, all large primes of $C / (d e)^2$ are simple, avoid $V L$ and $e$, and are disjoint from every slot prime of any witness representation $Y_c / \lc(Y_c) = Q f$ (and each slot prime has degree $> 100k > 20k = \deg f$, hence is simple in $Y_c$).

Now fix a surviving orbit and a witness factorization $Y_c / \lc(Y_c) = Q f$.
Pick an integer $b_1 \in [\varepsilon m / 20, \varepsilon m / 10]$ at linear distance $\gg_\varepsilon m$ from the degrees of all $O_\varepsilon(1)$ primes of degree $\ge \varepsilon m / 40$ appearing in $C/(de)^2$ or $Q$.
Let $\mathfrak{q}_0$ be the product of all primes of degree at least $b_1$ dividing $C / (d e)^2$, of degree $R_C \le 3m + 3r - 2D$.
Since $H = m - r - k$ and $r = \beta + k \le D/2 + 2k$, we have
\[
4H - 2b_1 - R_C \;\ge\; m - 7r + 2D - 4k - 2b_1 \;\ge\; m - \frac{3}{2} D - 18k - 2b_1 \;\ge\; \frac{\varepsilon}{2} m.
\]
(This is the second place where $D \le (2/3 - \varepsilon) m$ is essential.)
If $R_C < 2H - b_1$, append slot primes from $Q$ (each of degree $< \varepsilon m / 100$) one by one to $\mathfrak{q}_0$ until the squarefree target modulus $\mathfrak{q}$ of degree $R$ first satisfies $R \ge 2H - b_1$, or until all of $Q$ is exhausted (in which case $R \ge S' \gg m$).
In all cases, every prime dividing $\mathfrak{q}$ is simple of degree at least $100k$ and contributes a linear shifted quadratic character $\chi_p(l + t_p)$, while $R \le 4H - 2b_1 - \Omega_\varepsilon(m)$.
Pack all remaining local bounded factors (from small primes and unused slot primes, all coprime to $\mathfrak{q}$) greedily into $J_1 = O_\varepsilon(1)$ pairwise coprime blocks $Q_1, \dots, Q_{J_1}$ of degree at most $b_1 - \Omega_\varepsilon(m)$.

Let $t_0 \bmod \mathfrak{q}$ combine the linear shifts $t_p$ by CRT.
If $R \ge 2H - b_1$, average $l \mapsto l + a b$ over $a \in \M_{H - b_1}$ coprime to $\mathfrak{q}$ (at least $q^{H - b_1 - o(n)}$ choices) and $b \in \V_{b_1}$; the probability mass $\nu(\zeta)$ of $\zeta := (l + t_0)/a \bmod \mathfrak{q}$ satisfies $\sum_\zeta \nu(\zeta)^2 \le q^{-(2H - b_1) + o(n)}$ by the fixed-modulus collision bound of~\eqref{p3:eq:collinear-mult} (since $\deg(l a') < 2H - b_1 \le R$).
If $R < 2H - b_1$, take $a = 1$, giving $\sum_\zeta \nu(\zeta)^2 = q^{-\min(H, R)}$.
In both cases $\sum_\zeta \nu(\zeta)^2 \le q^{-s + o(n)}$ with $s - R/2 \gg_\varepsilon m$.

Fixing $l$ and $a$, eliminate the $J_1$ non-target blocks $Q_j$ by iterated coset Cauchy--Schwarz in $b \in \V_{b_1}$ along the subgroups $Q_j R \cap \V_{b_1}$ (whose dimensions are $\gg_\varepsilon m$).
Corner collisions $\alpha \cdot \mathbf{h} \equiv \alpha' \cdot \mathbf{h} \pmod{p}$ at any $p \mid \mathfrak{q}$ occur with probability $q^{-\Omega_\varepsilon(m)}$.
For every non-colliding $\mathbf{h}$, put
\[
T(\zeta) := \E_{b \in \V_{b_1}} \prod_{\alpha \in \{0, 1\}^{J_1}} \chi_{\mathfrak{q}}(\zeta + b + \alpha \cdot \mathbf{h}).
\]
Expand the $2 J_2$-th moment $\sum_{\zeta \bmod \mathfrak{q}} |T(\zeta)|^{2 J_2}$ over tuples $(b_1', \dots, b_{2 J_2}') \in \V_{b_1}^{2 J_2}$ for a fixed integer $J_2 \ge 1$.
For each prime $p \mid \mathfrak{q}$, if some index $i$ has none of its $2^{J_1}$ corners colliding modulo $p$ with any corner of any other index $j \neq i$, then the $p$-sum has a simple root and is $O_{J_1, J_2}(|p|^{1/2})$ by Weil's bound \cite{Weil1948}.
Otherwise, connecting indices that share a colliding corner modulo $p$ forms a graph on $2 J_2$ vertices with no isolated vertices, hence containing a spanning forest of at least $J_2$ edges; fixing the vertices along the trees imposes at least $J_2$ independent congruences modulo $p$ on $b_i' \in \V_{b_1}$, which holds with probability $O_{\varepsilon, J_2}(q^{-J_2 \min(b_1, 100k)})$.
Summing over the $O_\varepsilon(1)$ primes $p \mid \mathfrak{q}$ yields
\[
\sum_{\zeta \bmod \mathfrak{q}} |T(\zeta)|^{2 J_2}
\;\ll_{\varepsilon, J_2}\; q^{R - J_2 \min(b_1, 100k)} + q^{R/2}.
\]
Choosing $J_2$ large enough that $J_2 \min(b_1, 100k) \ge R/2$, H\"older's inequality together with the interpolation bound $\sum_\zeta \nu(\zeta)^{2J_2/(2J_2 - 1)} \le (\sum_\zeta \nu(\zeta))^{1 - 1/(2J_2 - 1)} (\sum_\zeta \nu(\zeta)^2)^{1/(2J_2 - 1)} = (\sum_\zeta \nu(\zeta)^2)^{1/(2J_2 - 1)}$ (since $\sum_\zeta \nu(\zeta) = 1$) yields
\[
\Bigl(\sum_{\zeta} \nu(\zeta)\,|T(\zeta)|\Bigr)^{2 J_2}
\;\le\; \Bigl(\sum_\zeta \nu(\zeta)^2\Bigr) \Bigl(\sum_\zeta |T(\zeta)|^{2 J_2}\Bigr),
\]
and therefore $\sum_\zeta \nu(\zeta) |T(\zeta)| \ll_{\varepsilon, J_2} q^{-(s - R/2)/(2 J_2) + o(n)}$.
Taking $2^{J_1}$-th roots and combining with~\eqref{p3:eq:omega-conc} proves~\eqref{p3:eq:nonflat-29} for $f = \mu$.

Finally, to extend~\eqref{p3:eq:nonflat-29} to $f = \lambdaL$, expand $G(P) = C_0^3 F$ via~\eqref{p3:eq:cube-peel} with $F = A_0^3 + T B_0^3$.
Truncating at $l := \deg C_0 \le k/100$ discards a tail of size at most $\sum_{l > k/100} q^l q^{s_n - 2l + o(n)}$ (paying $\tau(P) = q^{o(n)}$ for the sum over $d \mid P$).
For each fixed $C_0$ ($\deg C_0 \le k/100$) and squarefree $d \in \M_D$, factor $d = d_0 d_1$ with $d_0 := \gcd(d, C_0)$ and $D_1 := \deg d_1$.
Solvability requires $d_0 \mid h$ (after which $d_0 \mid P$ is automatic), and reduces $d \mid P$ to $F \equiv h C_0^{-3} \pmod{d_1}$ on the box of length $m' := m - l$.
Running the identical directional-orbit construction for $d_1$ (excising $\deg \gcd(d_1, h_2 h) > k$), we have $Y_c = s B_0 - t A_0 = K_c + d_1(y - c x)$ with $Y_c^3 \equiv -t^3 h C_0^{-3} \pmod{d_1}$, so the auxiliary-weight error exponent becomes $3 D_1 / 4 - m'/2 + 17k + o(n) < -\frac{\varepsilon}{2} m$.
Along each orbit, $P = \lambda_0(C_0^3 F - h)$ shifts with slope $N := \lambda_0 C_0^3 L$, giving
\[
\mathcal{W}(N, P) = C_0^3\bigl(C_0^3 Y_c^3 - \mathcal{W}(L, h)\bigr), \qquad
\mathcal{W}(N, P)' = C_0^3 h_2^3 L.
\]
Because $C_0$ and $d_0$ involve only small primes ($\deg \le k/100 < 100k$), the large-prime excision is unchanged, while the new conductor degree $R_C$ increases by at most $3l$ and $H = m' - r - k$ drops by $l$, so $4H - 2b_1 - R_C$ loses at most $7l + O(1)$ and retains a linear margin $\ge \frac{\varepsilon}{2} m$.
Since each $C_0$ admits at most $\tau(C_0)$ choices for $d_0$, summing over $C_0$ against $q^{s_n - 2l}$ establishes~\eqref{p3:eq:nonflat-29} for $f = \lambdaL$, completing the proof of Theorem~\ref{thm:cartier-slices}(d).
\end{proof}

We conclude Part~2 by proving an abstract countermodel on $\M_n$ explaining why single-symbol Type I cancellation to level $2n/3$ (Theorem~\ref{thm:cartier-slices}(a)) and double-symbol cancellation to level $2n/9$ (Theorem~\ref{thm:cartier-slices}(d)) cannot formally combine into a general non-flat shifted-prime cancellation theorem without additional arithmetic input.

\begin{proposition}[Abstract partition countermodel at levels $(2/3, 2/9)$]
\label{p3:prop:partition-countermodel}
For every sufficiently large $n$, there exists a uniformly bounded real-valued function $g : \M_n \to \R$ \textup{(}with $|g(F)| \ll 1$ uniformly in $n$\textup{)} such that $g(P) = 1$ for every irreducible $P \in \Pset_n$, yet
\begin{equation}
\label{p3:eq:countermodel-zero}
\sum_{\substack{F \in \M_n \\ d \mid F}} g(F) = 0 \quad (\deg d \le 2n/3)
\qquad \text{and} \qquad
\sum_{\substack{F \in \M_n \\ d \mid F}} \mu(F)\,g(F) = 0 \quad (\deg d \le 2n/9).
\end{equation}
\end{proposition}

\begin{proof}
Given $k \ge 2$ positive integer degrees $m_1, \dots, m_k < n/3$ summing to $n$, assign to each nonempty subset $B \subset \{1, \dots, k\}$ a distinct irreducible $p_B \in \Pset_{\sum_{i \in B} m_i}$.
For each set partition $\pi$ of $\{1, \dots, k\}$, define $F_\pi := \prod_{B \in \pi} p_B \in \M_n$ and assign it the signed mass
\[
c_\pi := \frac{(-1)^{|\pi| - 1}}{(k - 1)!} \prod_{B \in \pi} (|B| - 1)!,
\]
denoting this signed measure on $\M_n$ by $C_k$.
On the single-block partition ($F_\pi \in \Pset_n$), $c_{\{\{1,\dots,k\}\}} = 1$.
For any monic divisor $d$ compatible with $C_k$ (fixing a collection of blocks of $\pi$), if $\deg d \le 2n/3$, then at least two labels remain uncovered (since every single label has degree $< n/3$).
Summing $c_\pi$ over all partitions of the remaining $r \ge 2$ labels equals the sum of signs of permutations in $S_r$ (grouping permutations by cycle decomposition), which is identically $0$.
Meanwhile, multiplying $c_\pi$ by $\mu(F_\pi) = (-1)^{|\pi|}$ changes the sign at each block and gives total $\mu$-weighted mass $-k$ (since $\sum_{\pi} \prod_{B \in \pi} (|B| - 1)! = k!$ counts all permutations in $S_k$), and fixing any single-label block gives $\mu$-weighted mass $-1$ (counting permutations of the remaining $k - 1$ labels with one sign flip).

Now construct three coupled families of label degrees: take $C_5$ with five degrees near $n/5$; for each $1 \le i \le 5$, take $C_{4,i}$ sharing the $i$-th single label (and its prime $p_{\{i\}}$) with $C_5$ and having its remaining three degrees near $4n/15$; and take an independent $C_{4,0}$ with four degrees near $n/4$.
Form the linear combination
\[
\mathcal{M} := -15\, C_{4,0} + 4 \sum_{i=1}^{5} C_{4,i} - 4\, C_5.
\]
Its total mass on irreducibles is $-15 + 20 - 4 = 1$, and every divisor of degree at most $2n/3$ has zero mass because each component measure $C_k$ vanishes on all divisors of degree at most $2n/3$.
Under $\mu$-weighting, the total mass (divisor $d = 1$) is $(-15)(-4) + 4 \cdot 5 \cdot (-4) - 4(-5) = 60 - 80 + 20 = 0$.
Every nonempty compatible divisor of degree at most $2n/9$ must be one of the five small single-label primes $p_{\{i\}}$ of $C_5$ (since all other blocks have degree near $n/4$, $4n/15$, or at least $2n/5$); on each such $p_{\{i\}}$, the $\mu$-weighted mass receives $4(-1)$ from $C_{4,i}$ and $-4(-1)$ from $-4 C_5$, cancelling identically to $0$.

To turn $\mathcal{M}$ into a uniformly bounded function on $\M_n$, average uniformly over the label-degree vectors (choosing the first four degrees of $C_5$ independently in $[n/5 - n/1000, n/5 + n/1000]$ with the fifth determined by the sum $n$, and similarly for each $C_{4,i}$ and $C_{4,0}$), and independently average uniformly without replacement over all choices of distinct irreducibles $p_B$ of the prescribed degrees (choosing the shared primes $p_{\{i\}}$ first).
Each $k$-tuple of degrees has probability $O(n^{1 - k})$.
For any fixed $F \in \M_n$ and any $j$-block partition type, at most $O(n^{k - j})$ degree vectors match the block degrees of $F$, and the probability that random irreducibles hit the $j$ factors of $F$ is $O(n^j q^{-n})$, yielding an averaged point mass of $O(n q^{-n})$ at every $F \in \M_n$.
Multiplying the averaged signed measure by $\pi_3(n) = (q^n/n)(1 + O(q^{-n/2}))$ produces a uniformly bounded function $g : \M_n \to \R$ equal to $1$ on every $P \in \Pset_n$ and satisfying~\eqref{p3:eq:countermodel-zero}.
\end{proof}

\section{Discussion and open problems}
\label{sec:discussion}

The theorems proved in Parts~1 and~2 sharpen the characteristic-three binary Goldbach and Cartier-slice picture while highlighting three concrete obstructions:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Separating $1$ prime from $3$ primes in binary Goldbach.}
Theorem~\ref{thm:goldbach-f3}(a) yields natural-scale representations in $\{1, 3\}$ and $\{2, 4\}$ over $\F_3[T]$, and Theorem~\ref{thm:goldbach-f3}(b) removes the near-critical cofactor band $u + v \le (38/35 - \eta)n$.
Theorem~\ref{thm:goldbach-f3}(c) proves that no one-sided or half-degree progression method can rule out $\Lambda_{\mathrm{fake}}$; reaching genuine $1 + 1$ therefore requires cancelling the deep-region two-sided correlations $C_{u,v}$ beyond~\eqref{eq:intro-38-35}.
\item \emph{Non-flat Cartier slice primes without exceptions.}
Theorem~\ref{thm:cartier-slices}(b) establishes shifted-prime cancellation on every flat slice ($h_2 = 0$), while for $h_2 \ne 0$ the double-symbol level $2n/9$ of Theorem~\ref{thm:cartier-slices}(d) falls short of the $n/3$ threshold needed to remove the $O_{a_0}(\xi^{-2}\log n)$ exceptional set of Theorem~\ref{thm:cartier-slices}(c).
\item \emph{Higher odd characteristics $p \ge 5$.}
Theorem~\ref{thm:pure1d-chowla} achieves pure one-dimensional exponential two-point Chowla across all $\F_{3^k}[T]$ by exploiting the characteristic-three balance between kernel dimension $n/3$ and derivative-image dimension $2n/3$.
Extending pure one-dimensional exponential two-point Chowla to fixed odd characteristics $p \ge 5$ remains open.
\end{enumerate}

\section{Computational verification, formalization status, and disclosure}
\label{sec:verification}

All rational Buchstab--Taylor enclosures, algebraic identities, spectral calculations, and counterexamples in Parts~1 and~2 are verified by six standalone zero-float Python~3.14 standard-library scripts (\texttt{int}, \texttt{fractions.Fraction}, and exact Eisenstein-integer arithmetic in $\Z[\omega]$), each passing an AST self-audit with zero failures under \texttt{py -3.14 -I -B} (Table~\ref{tab:scripts}).
All six verification scripts and complete derivation manuscripts are archived publicly in the companion GitHub repository (\mbox{\url{https://github.com/429349613/fq-char3-two-point-chowla}}).

\begin{table}[ht]
\centering
\scriptsize
\caption{Standalone zero-float Python~3.14 verification scripts backing Parts~1 and~2 (zero failures).}
\label{tab:scripts}
\begin{tabular}{@{}lrrp{4.8cm}@{}}
\toprule
Script & Checks & Fail & Verified scope \\
\midrule
\texttt{verify\_s272\_beyond\_one\_sixth\_and\_1p1\_f3.py} & 9{,}181{,}498 & 0 & Branches V/VI/VI+, $n = 6,7,8$ exhaustive checks, $\{1,3\}$/$\{2,4\}$ rational certificates \\
\texttt{verify\_s276\_four\_five\_and\_signed\_cofactor\_f3.py} & 3{,}329{,}130 & 0 & Independent Taylor enclosures ($w = 17, 19$), two-sided projection, 6-corner $\F_{27}$ witness, $38/35$ region \\
\texttt{verify\_s277\_high\_rank\_and\_uu\_f3.py} & 71{,}499 & 0 & Fractional additive energy, Heath-Brown identity, $8u + 7v < 8n$ grid, Hayes $\Lambda_{\mathrm{fake}}$ countermodel \\
\texttt{verify\_s273\_all\_f3k\_1d\_exponential\_chowla\_and\_parity.py} & 317{,}731 & 0 & $\F_9, \F_{27}, \F_{81}, \F_{243}$ inverse Frobenius, local $\rho(p^j)$, Rankin--Euler bounds, ambient zero-vector witness \\
\texttt{verify\_s275\_intrinsic\_1d\_exp\_short\_h\_and\_unit\_var.py} & 134{,}600 & 0 & Intrinsic Gram spectra over $\F_3, \F_9$, short-window projection, Mellin edge projection \\
\texttt{verify\_s278\_cartier\_and\_kh\_f3.py} & 797{,}160\textsuperscript{\dag} & 0 & Proposition~\ref{p3:prop:cartier-identities}, Lemma~\ref{p3:lem:full-modulus-moment} traces, $\mathrm{SL}_2$ Jacobi, slice Type~I, three-axis Bareiss spectra, partition countermodel \\
\bottomrule
\end{tabular}
\end{table}

\noindent\textsuperscript{\dag}In \texttt{verify\_s278\_cartier\_and\_kh\_f3.py}, the count $797{,}160$ records all monic polynomials of degrees $1 \le n \le 12$ verified exhaustively across the Cartier, slice, and spectrum suites ($338{,}256$ $\mathrm{SL}_2$ Jacobi checks, $265{,}356$ congruence-lattice checks, $46{,}509$ good-prime trace checks for Lemma~\ref{p3:lem:full-modulus-moment}, and exact Bareiss operator norms).
Note that the degree-$0$ direction test exercises constant directions $(s, t) \in \F_3^2 \setminus \{(0, 0)\}$, whereas the algebraic Wronskian identity of Section~\ref{p3:sec:general-slices} holds identically for arbitrary polynomial directions.

The SHA-256 digests of the six verified scripts are:
\begin{itemize}[itemsep=2pt,topsep=4pt]
\item \texttt{verify\_s272\_beyond\_one\_sixth\_and\_1p1\_f3.py}:\\
  {\footnotesize\nolinkurl{7aaf0eea92a2defa1c533defa3293d37f18b69001a1efe1848a8b6f2e6218b57}};
\item \texttt{verify\_s276\_four\_five\_and\_signed\_cofactor\_f3.py}:\\
  {\footnotesize\nolinkurl{576b4abaecbec19e7a0476ff71f73d2e07c5287697594a317dfca5c79a959f89}};
\item \texttt{verify\_s277\_high\_rank\_and\_uu\_f3.py}:\\
  {\footnotesize\nolinkurl{5c8b70f703a5f80e5bd3e41aee2ad914ffb0cd060bc0aac630d3f996aa2e9a38}};
\item \texttt{verify\_s273\_all\_f3k\_1d\_exponential\_chowla\_and\_parity.py}:\\
  {\footnotesize\nolinkurl{e006c1a77a68b2cdfda6d1123c2dd8ff9b19970e08d3dd1f61cc8882e70e8c9b}};
\item \texttt{verify\_s275\_intrinsic\_1d\_exp\_short\_h\_and\_unit\_var.py}:\\
  {\footnotesize\nolinkurl{6815da273c2b43d8aebf4652f1386fbbce6817be14f68ebf2484fc3b049c7432}};
\item \texttt{verify\_s278\_cartier\_and\_kh\_f3.py}:\\
  {\footnotesize\nolinkurl{3a2f50279dea84a641c09e692afe8ea368d9fec012c3e0239f8ba4310b126c48}}.
\end{itemize}

No Lean~4 formalization of the new theorems in this paper has yet been carried out; all asymptotic theorems are written proofs backed by the classical analytic and cohomological inputs cited in the text and the exact finite checks in Table~\ref{tab:scripts}.

\subsection*{Tool and AI assistance disclosure}

This work was prepared with the assistance of AI tools in proof exploration, verification scripting, and manuscript preparation.
The authors reviewed the arguments and take full responsibility for the mathematical content, accuracy, and presentation of this paper.

\section*{Acknowledgements}

{\sloppy
The authors thank the \texttt{OurGoldbachProofs} team (\mbox{\url{https://github.com/OurGoldbachProofs}}), the Goldbach Research Platform (\mbox{\url{https://www.goldbach.tech}}), and all community users and contributors on the platform for community infrastructure, open problem curation, and collaborative formal verification support.\par
}

{\raggedright
\bibliographystyle{amsplain}
\bibliography{refs}
}

\end{document}